\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage[letterpaper,textwidth=455pt,textheight=685pt,centering,headheight=14pt,headsep=17pt,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\usepackage{booktabs,graphicx,enumitem,xcolor,tikz,microtype}
\usetikzlibrary{arrows.meta,calc,decorations.markings,patterns,positioning}
\definecolor{navy}{HTML}{164567}
\definecolor{teal}{HTML}{00726D}
\definecolor{rust}{HTML}{A34716}
\usepackage[colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\supp}{supp}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,leftmargin=*}
\allowdisplaybreaks[1]
\usepackage{fancyhdr}
\newcommand{\sectionheading}{}
\AddToHook{cmd/section/before}{\par\markright{\sectionheading}}
\renewcommand{\sectionmark}[1]{%
  \xdef\sectionheading{\thesection.\noexpand\enspace #1}%
  \markright{\sectionheading}}
\renewcommand{\subsectionmark}[1]{}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\hypersetup{pdftitle={The minimum volume of a body of constant width in three dimensions},
 pdfauthor={Mingchang Liu},pdfsubject={Convex geometry}}
\title{The minimum volume of a body of constant width\\ in three dimensions}
\author{Mingchang Liu}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The minimum volume of a body of constant width\\[3pt]
in three dimensions\par}
\medskip
{\large Mingchang Liu\par}
\end{center}
% sections/introduction.tex
\begin{abstract}
We prove that the two Meissner tetrahedra are the only volume
minimizers, up to congruence, among bodies of constant width one
in three dimensions. This settles the three-dimensional
Blaschke--Lebesgue problem. A measure on diameters and a comparison
of opposite boundary patches force every minimizer to contain a
regular tetrahedron of side one. The same comparison determines all
volume-minimizing completions of a set of \(m\ge4\) points of diameter
one with \(2m-2\) unit distances. They are exactly the Meissner
polyhedra obtained by retaining the edge with the shorter chord in
each dual pair, allowing either choice in a tie.
\end{abstract}

\section{Introduction}\label{sec:intro}

A convex body has constant width \(w\) if the two supporting planes
perpendicular to any given direction are \(w\) apart. In the plane
the Reuleaux triangle has least area for its width
\cite{Blaschke,Lebesgue}. The analogous construction in space
gives a body of variable width. Intersect the four unit balls centered at the
vertices of a regular tetrahedron of side one. The resulting Reuleaux
tetrahedron has width one along each side of the original tetrahedron,
yet the midpoints of opposite circular edges are more than one unit
apart.

Meissner and Schilling \cite{MS} showed how to round one edge from each
opposite pair to obtain a body of constant width one. The three edges left
intact either meet at a vertex or bound a face (Figure~\ref{fig:two}).
The two bodies have the same volume. Bonnesen and Fenchel \cite{BF}
conjectured that this is the least possible volume at width one.
See also Chakerian \cite[Conjecture~1]{Chakerian} and the historical
account of Kawohl and Weber \cite{KW}.

\begin{theorem}\label{thm:main}
Every convex body \(K\subset\R^3\) of constant width \(w>0\) satisfies
\[
 \vol(K)\ \ge\ \frac{\pi}{12}
 \left(8-3\sqrt3\,\arccos\frac13\right)w^3 .
\]
Equality holds precisely when \(w^{-1}K\) is congruent to one of the two
Meissner tetrahedra of width one.
\end{theorem}

\begin{figure}[ht]
\centering
\includegraphics[width=.205\linewidth]{figures/star.pdf}\hspace{.018\linewidth}%
\includegraphics[width=.205\linewidth]{figures/star-spindles.pdf}%
\hspace{.092\linewidth}%
\includegraphics[width=.205\linewidth]{figures/triangle.pdf}\hspace{.018\linewidth}%
\includegraphics[width=.205\linewidth]{figures/triangle-spindles.pdf}
\caption{The two Meissner tetrahedra. The retained edges form a star
in the left pair and a triangle in the right. In each pair the first view
marks these edges and the second highlights the rounded patches.}
\label{fig:two}
\end{figure}

\subsection{Containment and completion}
Normalize the width to one. A minimizing body exists by the Blaschke
selection theorem \cite[\S1.8]{Schneider}. Indeed, after translation each body
contains the origin and lies in the unit ball. Constant width passes to
the limit by uniform convergence of support functions, and volume is
continuous. The limit has interior since every width is positive.

At width one, Blaschke's identity \(A=2V+2\pi/3\) relates surface
area \(A\) to volume \(V\) (Lemma~\ref{lem:width}). We can thus
compare volumes by comparing the areas of the patches we change.

A \emph{completion} of a set of diameter one is a body of constant
width one containing it. Bogosel \cite[pp.~5, 20--21]{BogNote}
separated two questions. Does some minimizer contain the vertices
of a regular unit tetrahedron? Does every completion of those four
points have volume at least that of a Meissner tetrahedron?
We prove containment for every minimizer and classify all cases of
equality in the completion problem.

\begin{theorem}\label{thm:pins}
Every volume minimizer of constant width one in \(\R^3\) contains four
points at pairwise distance one.
\end{theorem}

The two questions share a geometric construction. Suppose
\(p_-,p_+,q_-,q_+\) are four distinct points of the body with
\(|p_i-q_j|=1\) for every \(i,j\). These four contacts determine
a rectangle of normals in a gnomonic chart of the unit sphere and a second
rectangle in the antipodal chart. They fix the support function
and its first derivatives along both boundaries. We vary the
support function inside one rectangle. Constant width prescribes
the change on the other, and the rest of the boundary stays fixed.

Proposition~\ref{prop:rectangle} determines every replacement of
least area. When the chords \(p_-p_+\) and \(q_-q_+\) have different
lengths, there is just one. It joins the ends of the shorter chord
by a circular edge. When the lengths agree, either edge is possible.
For a regular tetrahedron there are three pairs of squares, giving
\(2^3=8\) choices and exactly two congruence classes. This proves
Theorem~\ref{thm:main} once we have containment.

How can the same comparison help us \emph{find} the tetrahedron?
A regular unit tetrahedron requires six unit distances. The comparison
already applies when only the four cross-distances are known.
At a global minimum it turns those four contacts into an entire arc
of contacts (Lemma~\ref{lem:arc}). This is how a finite configuration
constrains the pressure exerted by the rest of the body.

The same rule determines all minimizing completions of any set
\(X\) of \(m\ge4\) points of diameter one with \(2m-2\) unit distances.
To obtain them, construct the Meissner polyhedra based on \(X\)
that retain the edge with the shorter chord in each dual pair,
allowing either choice in a tie (Corollary~\ref{cor:finite}).
For the proof one can go directly from Section~\ref{sec:geometry}
to Section~\ref{sec:clamp} and Appendix~\ref{app:estimates}.
For fixed \(X\), the volume excess is at least a positive constant
times the squared Hausdorff distance to the nearest minimizing completion of \(X\)
(Appendix~\ref{app:fixed}).

\subsection{Finding the four points}
Which points belong to enough diameters to force a rigid
configuration? Counting alone tells us little. Even a single point
on a circular edge can lie on a continuum of diameters.

To first order, an outward displacement at one end of a diameter
requires at least as much inward displacement at the other, measured
along the diameter. The radial estimate \eqref{eq:stress-radial}
for the change in volume weights each displacement by the area at
the opposite end. Testing such motions at a minimum gives a positive
symmetric measure on ordered diameters
(Proposition~\ref{prop:stress}). We call its mass \emph{pressure}.
A dilation gives the total pressure \(T=2\pi-A\).

Assign the surface area at each smooth point to the opposite end of
its diameter. Write \(\nu\) for this \emph{opposite area} and
\(\eta\) for pressure counted at the first end of an ordered diameter.
Their totals are \(A\) and \(T\). A \emph{vertex} is a point whose
normal cone has positive solid angle. Its opposite area equals that angle.

For every Borel set \(E\) of nonvertices, even a set of crease points,
we prove \(\eta(E)\le B_e\nu(E)\). The average pressure per unit of
opposite area is higher. Since \(A\) is at most the area \(A_M\)
of either Meissner tetrahedron \eqref{eq:benchmark}, the threshold
\(B\) of Lemma~\ref{lem:balance} satisfies
\[
 B_e=1.123517
 < B=\frac{\pi\tan(\pi/6)}{12(1-\cos(\pi/6))}
 < 1.1414 < \frac{2\pi-A_M}{A_M}\le\frac{T}{A}.
\]
Call a vertex \(p\) \emph{high} if \(\eta(\{p\})>B\nu(\{p\})\).
The difference \(T-BA\) exceeds \(.03880\). A comparison on one
spherical triangle in the normal cone bounds each vertex's contribution
to this difference by \(.01932\) (Section~\ref{sec:roof}). Thus
at least three vertices are high.

At each high vertex we can choose three diameters whose opposite
ends form a triangle with squared side lengths summing to more than
\(2+.67^2\). At least one vertex has pressure ratio above \(1.1414\),
so there we can replace \(.67\) by \(.82\). Comparing the triangles
shows that any two high vertices are more than \(.74\) apart and
that this vertex is more than \(.85\) from every other high vertex.
A variance estimate using both bounds rules out a fifth high vertex
(Section~\ref{sec:high}).

How much pressure can the high vertices receive from the rest of
the body? Consider a Borel set of crease points each at unit distance
from just one high vertex. At most half the pressure on this set goes
to high vertices. On an open arc backed by two high vertices, all the
pressure goes to those two in equal shares. At each of them the
directions to the arc span a spherical segment of positive area.

If there is no regular unit tetrahedron, these constraints leave
three possibilities (Figure~\ref{fig:graphs}). Each contains a
unit equilateral triangle. Every diameter avoiding its vertices crosses
the plane of the triangle (Lemma~\ref{lem:cut}). On either side, the first
moment of the pressure about this plane is at most the area of the
projection onto it (Lemma~\ref{lem:projection}).
The first configuration demands too large a moment above the plane,
the second too much pressure from the two sides. In the third, the
moment estimates force three circular
arcs (Figure~\ref{fig:arms}). Their combined cost leaves too little
pressure for the three high vertices.

\subsection{Earlier results}
Montejano and Rold\'an-Pensado \cite{MR} extended the two constructions
to Meissner polyhedra. Building on Sallee's approximation argument
\cite{Sallee}, Hynd \cite{Hynd} proved that these polyhedra are dense
among bodies of constant width. Hynd \cite[(12)]{HyndArea} computed
their area from spherical and spindle patches, hence also their
volume by Blaschke's identity. Modulo translations, each is extreme
among bodies of constant width one under Minkowski convex
combinations \cite[Theorem~A]{HyndExtreme}. Z.~He \cite[Theorem~2]{He}
studied approximation by convex hulls of extremal point sets.
His construction for nondegenerate linked spherical partitions
uses the patch \(L\) in \eqref{eq:lenses} and its antipode
\cite[eqs.~(4)--(6)]{He}.

For a fixed extremal generating set, Bogosel \cite[Corollary~3.8]{BogVol}
used the chord lengths of dual edges to compare the finitely many
choices of edges to round. He also proved
minimality of the Meissner tetrahedra among Meissner pyramids
\cite[Theorem~4.1]{BogVol}.

Bogosel \cite[Theorem~15]{BogGraph} expressed the supremum
of \(2\pi-A\) in terms of products of spherical edge lengths of
finite extremal diameter configurations. He asked whether, with
the number of points bounded by \(m\ge4\), one may restrict the
optimization to configurations containing a regular unit tetrahedron
\cite[Conjecture~16]{BogGraph}. The proof of \cite[Theorem~15]{BogGraph}
uses a subdivision that can increase the number of points.
Theorem~\ref{thm:pins} concerns volume minimizers and leaves the
spherical product question for fixed \(m\) open.

For a prescribed regular tetrahedron, Bogosel
\cite[\S18, (20)]{BogNote} reduced the completion problem to an
area inequality on a single square. He also gave the boundary data
and the two pointwise extremal fillings for a rectangle
\cite[\S19]{BogNote}, and proved a cubic Hausdorff stability estimate
for tetrahedron completions obtained by subdividing the retained
arcs and mixing the two fillings
\cite[\S\S22--24]{BogNote}. Pointwise order alone does not compare
areas. Proposition~\ref{prop:rectangle} gives the sharp area inequality
for every admissible filling of the rectangle and determines all
equality cases. Corollary~\ref{cor:finite} applies it to arbitrary
completions of finite extremal sets.

Among bodies of revolution of a given constant width, rotating
a Reuleaux triangle about a symmetry axis gives the least volume
\cite{AnGe,CCG}. Arman, Bondarenko, Prymak and Radchenko
\cite{ABPR} constructed a body with tetrahedral symmetry whose volume
exceeds that of a Meissner tetrahedron of the same width by less than
\(0.137\%\). Mercado-Flores, Raggi and Rold\'an-Pensado
\cite[\S1.3]{MRR} described its six elliptic edges.
Mercado-Flores and Rold\'an-Pensado \cite[\S6.1]{MRP} recover the
same body by replacing both edges of each dual pair by elliptic arcs.

Bayen, Lachand-Robert and Oudet \cite{BLO} derived weak optimality
conditions using a parametrization by the median surface.
Anciaux and Guilfoyle \cite{AG} obtained a necessary curvature condition
on smooth parts of a local minimizer. Duan and Zhang \cite{DZ} studied
necessary conditions in arbitrary dimension. A note
\cite[Theorem~1.1]{Local} claims that, near either Meissner tetrahedron,
the volume excess at width one is bounded below by a positive constant
times the Hausdorff distance modulo rigid motions to the power \(3/2\).
Its curator has not verified the proof.

For width one, Nishioka \cite{Nishioka} obtained \(V\ge4\pi/33\)
by spectral estimates. Hyra \cite{Hyra} and Jiang
\cite[Theorem~1.1]{Jiang} used contacts with a smallest enclosing
ball, the latter obtaining \(V\ge0.41275\) analytically.
A computer-assisted preprint \cite[Theorem~1.1]{Lowrank} reports
\(V>0.4144\). Our argument starts from the upper bound
\(0.4198600459\ldots\) supplied by the Meissner tetrahedra.

\paragraph{Numerical inequalities.}
Finite decimals in inequalities denote rational numbers. To specify the
precision of the scalar comparisons, one may enclose positive square roots
by squaring, use \(3.14159265358979<\pi<3.14159265358980\), and write
\(\arcsin x=\arctan(x/\sqrt{1-x^2})\). For \(0\le t<1\) successive
partial sums of the alternating series bound \(\arctan t\) from
both sides. For \(t\ge1\) use \(\pi/4+\arctan((t-1)/(t+1))\).
The same series
gives the stated bounds on \(\pi\) from
\(16\arctan(1/5)-4\arctan(1/239)\).
After the term \(x^{2j+1}/(2j+1)\) in the series for
\(\operatorname{atanh}x\), the tail is at most
\(x^{2j+3}/((2j+3)(1-x^2))\). The estimates below reduce intervals
to endpoint evaluations or to polynomial inequalities.
Appendix~\ref{app:rounding} gives explicit bounds for several close
comparisons. The Python scripts in
\href{https://github.com/michaeliu4/meissner-verification/tree/1193c601a1f59de156241bd50dab10dcbd6b9c3b}{Supplement~S1}
reproduce selected scalar and polynomial estimates in
Sections~2--11 and Appendices~A--C by rational arithmetic.
See \url{https://github.com/michaeliu4/meissner-verification},
revision \texttt{1193c601a1f5}.

% sections/geometry.tex
\section{Four contacts and two possible roundings}\label{sec:geometry}

We describe the two patches determined by four unit distances.
For a regular tetrahedron three such pairs account for all freedom
in the completion. Even a single pair forces a circular arc on the
boundary of a minimizer.

\subsection{Diameters and normals}
For a convex body \(K\) of width one, write \(h_K\) for its positively
homogeneous support function, \(h_K(v)=\max_{x\in K}x\cdot v\). Then
\[
 h_K(v)+h_K(-v)=|v|,\qquad v\in\R^3.
\]
A \emph{site} is a point of \(\partial K\). We call two sites \emph{mates}
if they are at distance one. Write \(x_K(n)\) for the support point in
direction \(n\in\Sph\), \(N(p)\) for the set of unit outer normals at
\(p\), and \(D_p=-N(p)\). Thus \(D_p\) consists of directions pointing
from \(p\) to its mates. We write \(\sigma\) for spherical area,
\(S_K\) for surface area measure on the sphere, and \(A,V\) for the
surface area and volume of \(K\).

\begin{lemma}\label{lem:width}
Each \(x_K(n)\) is unique, \(x_K(n)-x_K(-n)=n\), and \(x_K\) is
\(1\)-Lipschitz. Almost everywhere, \(Q(n)=dx_K(n)\) on \(n^\perp\)
is symmetric and
\[
 0\le Q(n)\le I,\qquad Q(-n)=I-Q(n),\qquad
 dS_K(n)=\det Q(n)\,d\sigma(n).
\]
Moreover
\begin{equation}\label{eq:width}
 A=2V+2\pi/3 .
\end{equation}
If \(n\) lies in the relative interior of a nonconstant short
great-circle arc in \(N(p)\), then \(p-n\) has a unique mate.
\end{lemma}

\begin{proof}
A chord projects to its length in its own direction, so no chord is
longer than one. The difference of opposite support points projects to
one on \(n\), hence equals \(n\). Fixing one point determines
the other, proving uniqueness. Every unit chord therefore joins
opposite support points.
For \(b=x_K(n)-x_K(m)\), the vectors \(b+m=x_K(n)-x_K(-m)\)
and \(n-b=x_K(m)-x_K(-n)\) have length at most one. Adding the squared
inequalities gives \(|b|^2\le(n-m)\cdot b\). In particular \(x_K\) is \(1\)-Lipschitz.

On the sphere \(x_K\) is the restriction of the Euclidean gradient of
\(h_K\). Its tangential differential is symmetric and
nonnegative almost everywhere. Differentiating the difference identity
gives \(Q(n)+Q(-n)=I\), whence \(Q(n)\le I\).
The area formula \cite[3.2.3]{Federer}, applied to \(x_K\) in local
charts, counts smooth sites once.
The other sites have surface area zero, by differentiability almost
everywhere of local convex graphs. Their normal preimage has zero
\(S_K\)-measure, giving the formula even when \(x_K\) collapses a region.

For Blaschke's identity \eqref{eq:width}, the body
\((1-t)K+t(-K)\) has support \(h_t=h_K+t(1-2h_K)\) on \(\Sph\)
and differential \(Q_t=(1-t)Q+t(I-Q)\). The divergence theorem
on this convex body gives \(V(t)=\frac13\int h_t\det Q_t\,d\sigma\).
This polynomial of degree at most three is symmetric about \(1/2\),
so its degree is at most two. The first variation
of volume \cite[\S5.1]{Schneider} gives
\(V'(0)=\int(1-2h_K)\,dS_K=A-6V\).
At \(t=1/2\) we obtain a ball of radius \(1/2\). Hence
\(\pi/6=V+(A-6V)/4\).

Finally write \(n=a n_1+b n_2\), where \(n_1,n_2\) are distinct
normals at \(p\), \(a,b>0\) and \(a+b>1\). The inequalities
\(|x-(p-n_i)|\le1\) for \(x\in K\) imply
\[
 |x-(p-n)|^2\le 1-(a+b-1)|x-p|^2.
\]
Thus \(p-n\) has only one mate, \(p\), and \(N(p-n)=\{-n\}\).
\end{proof}

The last assertion is the \emph{wedge observation}. Each \(N(p)\) is
spherically convex, with angular diameter at most \(\pi/3\) since
the mates lie in \(K\). It is a singleton at a smooth site, a nontrivial
great-circle interval at a \emph{crease point}, and a disk of positive
spherical area \(\Omega_p\) at a \emph{vertex}, also called a solid site.
The disks need not be round. Put \(\Omega_p=0\) elsewhere.
The disks are disjoint, so the vertices are countable. The nonsmooth
sites form a countable union of compact sets, defined by the existence
of two normals at distance at least \(1/j\), \(j=1,2,\ldots\).
Thus all three classes are Borel.

\subsection{The rectangle of normals}
Suppose \(K\) contains four distinct points \(p_\pm,q_\pm\)
with all four distances \(|p_i-q_j|=1\). Subtracting squared distances
shows that the two chords and the line joining their midpoints are
mutually perpendicular. Choose coordinates
\begin{equation}\label{eq:fourpoints}
 p_\pm=(\pm d,0,h),\qquad q_\pm=(0,\pm e,0),\qquad
 h=\sqrt{1-d^2-e^2},\qquad 0<d,e\le\tfrac12 .
\end{equation}
Project the upper hemisphere from the origin onto the plane of height
one. In this gnomonic chart \(n=(X,Y,1)/g\), where
\(g=\sqrt{1+X^2+Y^2}\). Great-circle arcs become line segments. The four
directions \(p_i-q_j\) are the corners of
\[
 \mathcal R=\{(X,Y): |X|\le d/h,\ |Y|\le e/h\}.
\]
Set \(F=h_K(X,Y,1)\) and \(G=h_K(-X,-Y,-1)=g-F\).
The point \(p_\pm\) realizes \(F\) at both ends of the side
\(X=\pm d/h\), hence along the whole side by positive combinations
of the normals. Similarly \(q_\mp\) realizes \(G\) along the side
\(Y=\pm e/h\). Thus
\begin{equation}\label{eq:jets}
 \begin{array}{lll}
 X=\pm d/h:& F=h+d|X|,& \nabla F=(\pm d,0),\\
 Y=\pm e/h:& G=e|Y|,& \nabla G=(0,\pm e).
 \end{array}
\end{equation}
Call \(F\) admissible when \(F,G=g-F\) are convex and
\eqref{eq:jets} holds. The first derivatives in these conditions have
continuous traces. Indeed, \(0\le D^2F,D^2G\le D^2g\) as matrix-valued
distributional measures. Since \(D^2g\) is bounded, convolution on
interior rectangles and integration along segments give uniformly
Lipschitz gradients. Both functions agree with their interior limits
at the boundary, since by convexity the radial limits cannot exceed
the prescribed values and the two limits sum to \(g\).
Thus \(F,G\in C^{1,1}(\overline{\mathcal R})\).

We may replace both patches at once. Extend \(F,G\) homogeneously
to the opposite cones over \(\mathcal R\), keeping the old support
function elsewhere. Each extension is convex by the perspective
construction. By Lemma~\ref{lem:width} the old support function is
continuously differentiable away from the origin. On each side,
\eqref{eq:jets} fixes the value and first derivatives of one of
\(F,G\). Since \(F+G=g\), it fixes those of the other as well.
Euler's identity supplies the third component of each homogeneous
gradient. Thus on lines avoiding the origin the convex pieces join
with matching derivatives. Lines in a
seam follow by continuity. At the origin the slope jump on a unit-speed
line is one. The resulting convex homogeneous function is a support
function and preserves the width.

The paired contribution to area is
\begin{equation}\label{eq:paired}
 \mathscr A(F)=\int_{\mathcal R}g(\det D^2F+\det D^2G)\,dX\,dY.
\end{equation}
Indeed the supporting site on the positive patch is
\((F_X,F_Y,F-XF_X-YF_Y)\). Its differential is the Hessian followed
by \((u,v)\mapsto(u,v,-Xu-Yv)\), with area factor \(g\).
The opposite patch has the same formula up to sign. The seams have
area-null images by Lipschitz continuity.

\begin{proposition}[Rectangular comparison]\label{prop:rectangle}
Put \(k=\sqrt{1+X^2}\), \(R=\sqrt{1-e^2}\), and define
\begin{equation}\label{eq:lenses}
 U=U_{d,e}(X,Y)=
 \begin{cases}
 Rk & (|Y|\le ek/R),\\
 g-e|Y| & (|Y|\ge ek/R),
 \end{cases}
 \quad L=g+h-U_{e,d}(Y,X).
\end{equation}
Among all admissible \(F\), the unique minimizer of
\(\mathscr A\) is \(U\) if \(d<e\) and \(L\) if \(d>e\).
If \(d=e\), the only minimizers are \(U,L\).
\end{proposition}

The two fields in \eqref{eq:lenses} will be called the \emph{ordinary
fillings}. We check their geometry here. The comparison with arbitrary
fillings is proved in Section~\ref{sec:clamp}. Bogosel
\cite[\S\S4--5]{BogCritical} gives two other proofs of the comparison,
one using section volumes and interval estimates, the other a
diameter test and centered slopes.

On the interface \(|Y|=ek/R\) one has \(g=k/R\), so the values and
first derivatives of the two pieces of \(U\) agree. At a vertical end
\(k=R/h\), giving \eqref{eq:jets}. In the central band
\(D^2U=\operatorname{diag}(R/k^3,0)\), and \(D^2(g-U)\) has positive
\(YY\) entry and determinant \(g^{-4}(1-Rg/k)\ge0\). On each outer
cap \(g-U\) is affine. This proves admissibility, and exchanging the
two pairs proves it for \(L\).

\begin{figure}[tb]
\centering
% figures/rectangle.tex
\begin{tikzpicture}[font=\small,line join=round,line cap=round]
 % Orthographic view, d=.46, e=.5. The two chords are dashed.
 \def\vphi{220}\def\vtheta{12}
 \begin{scope}[shift={(-2.98,-1.52)},scale=3.82,
   x={({-sin(\vphi)*1cm},{-sin(\vtheta)*cos(\vphi)*1cm})},
   y={({cos(\vphi)*1cm},{-sin(\vtheta)*sin(\vphi)*1cm})},
   z={(0cm,{cos(\vtheta)*1cm})}]
  \pgfmathsetmacro{\pdist}{.46}\pgfmathsetmacro{\qdist}{.5}
  \pgfmathsetmacro{\hh}{sqrt(1-\pdist*\pdist-\qdist*\qdist)}% h in (2.2)
  \pgfmathsetmacro{\RR}{sqrt(1-\qdist*\qdist)}% R in (2.5)
  \pgfmathsetmacro{\ang}{asin(\pdist/\RR)}% endpoint angle in (2.6)
  \coordinate (pm) at (-\pdist,0,\hh);  \coordinate (pp) at (\pdist,0,\hh);
  \coordinate (qm) at (0,-\qdist,0);    \coordinate (qp) at (0,\qdist,0);
  \coordinate (p0) at (0,0,\RR);
  \draw[navy,densely dashed,thin] (pm)--(pp) node[pos=.5,below=.8pt] {$2d$}
                                  (qm)--(qp) node[pos=.5,below=.8pt] {$2e$};
  \draw[navy!88!black,semithick] (qm)--(pp)--(qp)--(pm);
  \draw[white,line width=2.3pt] (pm)--(qm);
  \draw[navy!88!black,semithick] (pm)--(qm);
  \draw[teal,line width=1.32pt] plot[domain=-\ang:\ang,samples=61]
     ({\RR*sin(\x)},0,{\RR*cos(\x)});
  \foreach \v in {pm,pp,qm,qp}{\fill[navy!75!black] (\v) circle (.52pt);}
  \fill[teal] (p0) circle (.62pt) node[above=1pt] {$p(0)$};
  \path (pm) node[left=1pt] {$p_-$} (pp) node[right=1pt] {$p_+$}
        (qm) node[below=1pt] {$q_-$} (qp) node[below left=0pt] {$q_+$};
 \end{scope}
  % Chart coordinates are normalized to [-1,1] on each axis.
  % Printed scales restore the ratio d/e, so lengths have a common scale.
  \begin{scope}[shift={(2.58,0)},x=1.5824cm,y=1.72cm]
  \pgfmathsetmacro{\ratio}{.46*.46/.75}
  \fill[navy!17] (-1,-1) rectangle (1,1);
  \fill[teal!5] plot[domain=-1:1,samples=61] (\x,{sqrt(1-\ratio*(1-\x*\x))})
   -- plot[domain=1:-1,samples=61] (\x,{-sqrt(1-\ratio*(1-\x*\x))}) --cycle;
  \foreach \sgn in {1,-1}{
    \draw[navy!85!black,semithick] plot[domain=-1:1,samples=61]
       (\x,{\sgn*sqrt(1-\ratio*(1-\x*\x))});}
  \draw[navy!85!black,thick] (-1,-1) rectangle (1,1);
  \draw[teal,line width=1.25pt] (0,{sqrt(1-\ratio)})--(0,{-sqrt(1-\ratio)});
  \foreach \sgn in {1,-1}{\fill[teal] (0,{\sgn*sqrt(1-\ratio)}) circle (1.55pt);}
  \node at (-.51,0) {$U=Rk$};
  \node[teal!84!black,right=1pt] at (0,0) {$X=0$};
  \draw[navy,thin] (.24,.934)--(.39,1.24) node[above] {$q_-$};
  \draw[navy,thin] (.24,-.934)--(.39,-1.24) node[below] {$q_+$};
  \node[left] at (-1,0) {$p_-$};
  \node[right] at (1,0) {$p_+$};
  \draw[navy,thin,-{Latex[length=3pt]}] (-1.14,-1.33)--(-.66,-1.33)
       node[right,inner sep=1.5pt] {$X$};
  \draw[navy,thin,-{Latex[length=3pt]}] (-1.14,-1.33)--(-1.14,-.92)
       node[left,inner sep=1.5pt] {$Y$};
 \end{scope}
\end{tikzpicture}\par

\caption{The filling \(U\) for \(d=.46\), \(e=.5\).
The arc joins the ends of the shorter dashed chord.
In the chart on the right, centered at the origin,
\(|Y|=ek/R\) separates the central band from the caps.
On each cap \(G=e|Y|\) is affine. Each vertical segment
in the band maps to one point of the arc. The marked segment at \(X=0\)
maps to \(p(0)\). The opposite site is \(q_-\) above the band
and \(q_+\) below it.}
\label{fig:rectangle}
\end{figure}

On the central band in Figure~\ref{fig:rectangle} the positive site
depends only on \(X=\tan\phi\). It traces the arc
\begin{equation}\label{eq:circle}
 p(\phi)=(R\sin\phi,0,R\cos\phi),\qquad
 |\phi|\le\arcsin(d/R).
\end{equation}
This is precisely the minor arc on the common unit sphere intersection
of \(q_-\) and \(q_+\) joining \(p_-\) to \(p_+\).
We say that the two \(q\)'s \emph{back} the arc. The field \(L\) interchanges
the pairs.

\paragraph{Two facts about the arcs.}
Neither fact requires minimality. Interior points of the two
candidate arcs have the forms \((X,0,h+u)\) and \((0,Y,-v)\)
with \(u,v>0\). Since \(X^2=d^2-2hu-u^2\) and
\(Y^2=e^2-2hv-v^2\), their squared distance is \(1+2uv>1\).
Thus a body of width one cannot meet both open arcs.

Now suppose a body of width one contains the arc \eqref{eq:circle}
and its backers \(q_\pm\). At an interior point \(p(\phi)\) any unit
outer normal is perpendicular to the arc tangent, so it has the form
\(n=(r\sin\phi,y,r\cos\phi)\), \(r^2+y^2=1\). Testing the mate
\(p(\phi)-n\) against any other point \(p(\phi')\) gives
\[
 1+2R(R-r)(1-\cos(\phi'-\phi))\le1,
\]
hence \(r\ge R\). Conversely, the two normals \(p(\phi)-q_\pm\)
and their normalized positive combinations fill this interval.
Thus \(p(\phi)\) is a crease point. Every intermediate normal
gives a smooth mate by Lemma~\ref{lem:width}.

\paragraph{Area of the two patches.}
For \(U\) the integrand in \eqref{eq:paired} is
\[
 g^{-3}-\mathbf 1_{\{|Y|\le ek/R\}}\frac{R}{kg^2}.
\]
The first term gives the spherical area of the positive rectangle.
The second subtracts
\begin{equation}\label{eq:reduction}
 \int_{-d/h}^{d/h}\frac Rk
       \int_{-ek/R}^{ek/R}\frac{dY}{k^2+Y^2}\,dX
 =4R\arcsin(e)\arcsin(d/R).
\end{equation}

\subsection{The regular tetrahedron}
We can now deduce Theorem~\ref{thm:main} from
Theorem~\ref{thm:pins} and Proposition~\ref{prop:rectangle}.
Take the four points \(x_i=(\pm1,\pm1,\pm1)/(2\sqrt2)\) with positive
sign product. The twelve ordered unit differences are the permutations
of \((\pm1,\pm1,0)/\sqrt2\). Their convex hull is the cuboctahedron
\[
 \{y:\sqrt2\|y\|_\infty\le1,\ \sqrt2\|y\|_1\le2\}.
\]
Indeed the six coordinate facets are squares and the eight signed-sum
facets are triangles with exactly the indicated vertices. Project the
facets radially onto \(\Sph\). Each triangle on the three directions
\(x_i-x_j\) with \(i\) fixed has supporting site \(x_i\) throughout.
Its antipode has the spherical patch \(x_i-n\) at direction \(-n\).
This fixes the fields on all eight triangles. The six squares form
three antipodal pairs, one for each partition of the four points into
two pairs. In each case \(d=e=1/2\) in \eqref{eq:fourpoints}.

Conversely, choose either ordinary filling on each antipodal pair of
squares. By \eqref{eq:jets} the first derivatives match those of the
triangular fields, even at the corners. The line argument of
Section~2.2 glues all fourteen pieces into the support function of a
body of width one containing the four points. On a square, \eqref{eq:circle} is the retained edge.
The opposite band gives its spindle surface, since the opposite site
is obtained by subtracting the unit normal along that arc. More
explicitly, with \(X=\tan\phi\) and \(y=Y/g\), it is
\[
 \big((R-\sqrt{1-y^2})\sin\phi,-y,(R-\sqrt{1-y^2})\cos\phi\big),
 \qquad |y|\le e .
\]
The remaining patches are spherical. These are the usual Meissner
roundings \cite{MS,Hynd}.

Each triangular pair contributes the area of one spherical triangle.
Before the reductions each square pair likewise counts once.
The total is therefore half the area of the sphere.
The three reductions in \eqref{eq:reduction}, with
\(2\arcsin(d/R)=\theta_0:=\arccos(1/3)\), give
\begin{equation}\label{eq:benchmark}
 A_M=2\pi-\frac{\pi\sqrt3}{2}\theta_0,\qquad
 V_M=\frac{A_M}{2}-\frac{\pi}{3},\qquad T_M=2\pi-A_M.
\end{equation}
Here \(T_M\) is the total pressure defined in Section~\ref{sec:stress}
at the Meissner area. Thus these bodies realize the bound in Theorem~\ref{thm:main}.
Conversely, by Theorem~\ref{thm:pins} any minimizer has these four points
after an isometry. Since \(V=A/2-\pi/3\) and the three pairs of squares contribute
independently, each pair must minimize its own area. Proposition~\ref{prop:rectangle} leaves just the
eight choices above.

Choosing one edge from each opposite pair gives three pairwise incident
edges. They form a star or a triangle, and the symmetries of the tetrahedron
are transitive on choices of each kind. To see that the two bodies are
distinct even with the four vertices unmarked, a normal disk with interior
must contain an open piece of a patch. The four \(x_i\) are the only
sites supported on such pieces, by \eqref{eq:lenses} and the triangular
fields. Further, the two candidate arc midpoints in the coordinates of \eqref{eq:fourpoints}
are \((0,0,R)\) and \((0,0,h-R)\), at distance
\(\sqrt3-1/\sqrt2>1\). Exactly one belongs to the body. Thus any
congruence permutes the four points and preserves the choice of edges.
A star cannot be taken to a triangle. Rescaling proves the theorem
subject to the two stated results.

\subsection{Completions of finite extremal sets}\label{sec:finite}

The rectangular comparison also answers the constrained questions
in \cite[Conjectures~3.1--3.3]{BogDang}. This application is independent
of the containment argument below.

A set \(X=\{x_1,\ldots,x_m\}\subset\R^3\) of \(m\) distinct points
of diameter one is
\emph{extremal} if \(m\ge4\) and \(2m-2\) pairs are at distance one.
This is the maximum by the theorem of Gr\"unbaum, Heppes and
Straszewicz on V\'azsonyi's problem \cite[\S3.2]{Hynd}.
Write \(\mathcal B(Y)=\bigcap_{y\in Y}\overline B(y,1)\).
We use the vertex and edge description of Kupitz, Martini and Perles
\cite[Theorems~7.1 and~8.1]{KMP}, following the notation of
Hynd \cite[\S3]{Hynd}. Mark the
points of \(X\) on \(\partial\mathcal B(X)\). These are the corners
and any points of \(X\) with just two diametric neighbors. Each such
\emph{dangling point} subdivides a circular edge of \(\mathcal B(X)\)
and has a normal cone there of spherical area zero.
With these subdivisions the edges form \(m-1\) dual pairs. Each
edge joins the centers of the two balls defining its dual. For
example, if \(a,r,b\) are consecutive marks on a circular edge,
the arcs dual to \(ar\) and \(rb\) lie on distinct circles, centered
at \((a+r)/2\) and \((r+b)/2\).

Choose one edge from each pair and let \(Y\) be the union of these
edges and \(X\). The body \(\mathcal B(Y)\) has constant width one
and contains \(X\) \cite[Theorem~4.1 and Corollary~4.3]{Hynd}.
These are the \emph{Meissner polyhedra based on \(X\)}.
We call the chosen edges \emph{retained}. Indeed
\(Y\subset\mathcal B(Y)\), since every point of \(Y\) is at distance
at most one from the entire body. A point beyond a supporting plane
would be farther than one from the opposite support point.

\begin{corollary}\label{cor:finite}
Among bodies of constant width one containing an extremal set \(X\),
the volume minimizers are exactly the Meissner polyhedra based on
\(X\) obtained by retaining the edge with shorter endpoint chord in
each dual pair. Either choice is allowed in a tie. The minimum surface
area among Meissner polyhedra based on \(X\) is nondecreasing under
inclusion of extremal sets.
\end{corollary}

\begin{proof}
The dissection of the normal sphere in
\cite[Proposition~3.3]{BogVol} and \cite[\S2.3]{BogGraph}
suggests minimizing one pair of patches at a time. We need only
disjoint interiors and preservation of \(X\). Both follow by switching
one edge of a Meissner polyhedron.

\emph{One edge fixes both patches.}
For a dual pair write \(s,t\) for the chart coordinates of
\eqref{eq:fourpoints}, reserving \(X,Y\) for sets.
If we retain the edge joining \(p_-\) to \(p_+\), it is the minor
arc \eqref{eq:circle}, since the major arc would contain points farther
than one from an endpoint. At \(p(\phi)\) the two normals \(p(\phi)-q_\pm\)
and all their nonnegative combinations support the body. Their unit
directions give \(s=\tan\phi\), \(|t|\le ek/R\),
where \(k=\sqrt{1+s^2}\). Thus \(F=Rk\) in the central band.
On each remaining vertical interval, \(G\ge e|t|\), with equality on
the band boundary and the horizontal side. Convexity forces equality
on the interval. Hence the retained edge forces \(U\) on the whole
rectangle. The other choice forces \(L\).

\emph{The choices differ throughout the interior.}
There \(n_3>h\), so \(|n_2|\ge e\) implies \(|n_1|<d\). On these
outer caps, including their interfaces with the band, \eqref{eq:lenses}
gives
\[
 U-L=\sqrt{1-d^2}\sqrt{1+t^2}-(h+e|t|)>0.
\]
The difference of the squares is \((e-h|t|)^2\).
For fixed \(|s|<d/h\) both interfaces are interior. Between them
\(U\) is constant in \(t\) and \(L\) is convex, so strict inequality
persists.

\emph{Switch one edge.}
Switch the chosen edge of a single pair. By Hynd's construction
we again have a body of width one containing \(X\) and the
retained edge of every other pair. Its support function is
therefore unchanged on those closed patches. On the switched pair it
changes throughout both open patches, by strictness and constant
width. Thus interiors of distinct pairs are disjoint. Nor can an open
patch contain a direction of a unit chord of \(X\), since the chord
fixes the support in that direction.

Every \(x_i\) has a unit neighbor. More explicitly, for
\[
 P_{x_i}=\Sph\cap\operatorname{cone}\{x_j-x_i:|x_j-x_i|=1\}
\]
we have \(x_K(-n)=x_i\) for \(n\in P_{x_i}\) in every completion.
At a dangling point the polygon reduces to an arc
(Figure~\ref{fig:subdivision}). Even there the generating directions
suffice. They lie outside every open patch, and gluing preserves
the full first derivatives on the seams. Thus it preserves
\(x_K(-n)=x_i\) at each of these directions.

\begin{figure}[htb]
\centering
% figures/subdivision.tex
% The original chart has half-side a=1/sqrt(2).
% The new central seam has half-length b=1/sqrt(3).
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \begin{scope}[shift={(-3.22,-1.20)},scale=3.0,
     x={(.707107cm,.14cm)},y={(-.707107cm,.14cm)},z={(0cm,.980204cm)}]
   \pgfmathsetmacro{\htet}{sqrt(.5)}
   \pgfmathsetmacro{\radarc}{sqrt(.75)}
   \pgfmathsetmacro{\stopangle}{asin(1/sqrt(3))}
   \coordinate (pl) at (-.5,0,\htet);
   \coordinate (pr) at (.5,0,\htet);
   \coordinate (ql) at (0,.5,0);
   \coordinate (qr) at (0,-.5,0);
   \coordinate (r) at (0,0,\radarc);
   % The rear contact rq_+ passes behind the upper chord; rq_- is in front.
   \draw[navy!80,semithick] (pl)--(ql)--(pr)--(qr) (ql)--(qr);
   \draw[rust,line width=.99pt] (ql)--(r);
   \draw[white,line width=2.4pt] (pr)--(pl)--(qr);
   \draw[navy!80,semithick] (pr)--(pl)--(qr);
   \draw[white,line width=2.55pt] (qr)--(r);
   \draw[rust,line width=.99pt] (qr)--(r);
   \draw[teal,very thick] plot[domain=-\stopangle:\stopangle,samples=61]
                       ({\radarc*sin(\x)},0,{\radarc*cos(\x)});
   \foreach \v/\lab/\side in {pl/p_-/left,pr/p_+/right,ql/q_+/below left,qr/q_-/below right}
       \fill[navy] (\v) circle (.60pt) node[\side] {$\lab$};
   \fill[rust] (r) circle(.74pt) node[above=1pt] {$r$};
 \end{scope}
 \begin{scope}[shift={(2.45,.03)},x=1.49cm,y=1.49cm]
   \pgfmathsetmacro{\cutheight}{sqrt(2/3)}
   \coordinate (rt) at (0,\cutheight);
   \coordinate (rb) at (0,-\cutheight);
   \fill[navy!5] (-1,-1) rectangle (1,1);
   \foreach \j in {-1,1}{
       \filldraw[draw=navy,fill=teal!27,semithick]
       (-1,\j)--(0,{\j*\cutheight})--(1,\j)--cycle;}
   \draw[navy,thick] (-1,-1) rectangle (1,1);
   \draw[rust,line width=1.22pt] (rt)--(rb);
   \draw[rust!90!black,thin] (rt)--(.44,.58)--(1.17,.58) node[right] {$r-q_-$};
   \draw[rust!90!black,thin] (rb)--(.44,-.58)--(1.17,-.58) node[right] {$r-q_+$};
   \fill[rust] (rt) circle(1.7pt) (rb) circle(1.7pt);
   \foreach \j in {-1,1} {
      \fill[navy] (-1,\j) circle(1.55pt) (1,\j) circle(1.55pt);}
   \node[rust!88!black,inner sep=1pt] (seam) at (-.63,.04) {$-P_r$};
   \draw[rust!88!black,thin,-{Latex[length=3.2pt,width=2.65pt]}]
      (seam.east)--(-.045,0);
   \node[above] at (0,1) {$P_{q_-}$};
   \node[below] at (0,-1) {$P_{q_+}$};
   \draw[navy,thin,-{Latex[length=3pt]}] (-1.14,-1.26)--(-.65,-1.26)
      node[right,inner sep=1.5pt] {$X$};
   \draw[navy,thin,-{Latex[length=3pt]}] (-1.14,-1.26)--(-1.14,-.83)
      node[left,inner sep=1.5pt] {$Y$};
 \end{scope}
\end{tikzpicture}\par

\caption{Adding the arc midpoint \(r=p(0)\) to the regular
tetrahedron gives two new unit distances \(|r-q_\pm|=1\).
In the original gnomonic chart (right), the square has half-side
\(1/\sqrt2\) and \(r-q_\pm\) lie at \((0,\mp1/\sqrt3)\).
The shaded triangles enlarge \(P_{q_\pm}\), where \(x_K(-n)=q_\pm\).
On the seam \(-P_r\) we have \(x_K(n)=r\). This seam has zero
spherical area and separates the two pale trapezoids, each
rectangular in its own chart.}
\label{fig:subdivision}
\end{figure}

\emph{Minimize the patches.}
Start from any completion \(K\) of \(X\). Choose a shorter chord
in each pair, breaking ties arbitrarily. Make the corresponding
replacements one pair at a time. Each leaves the other patches and
every \(x_i\) fixed. By \eqref{eq:circle} the resulting body contains
the chosen edges, hence all of \(Y\). Its diameter is one, so it is
contained in \(\mathcal B(Y)\). Nested bodies of equal constant width
coincide by their support functions.

Consequently the difference in area between \(K\) and \(\mathcal B(Y)\)
is the sum of the savings on the individual pairs. Each saving is
nonnegative by Proposition~\ref{prop:rectangle}. Equality requires
an optimal ordinary filling on every pair. In a tie use the filling
of \(K\) itself. For the resulting union \(Y'\) we then have
\(Y'\subset K\subset\mathcal B(Y')\), so \(K=\mathcal B(Y')\).
Every optimal choice attains the same minimum. Now apply
\eqref{eq:width}. Enlarging \(X\) restricts the class of completions,
giving monotonicity.
\end{proof}

\paragraph{When does the minimum stay the same?}
Bogosel \cite[Propositions~2.1 and~2.3]{BogDang} treated the
addition of a single dangling point. He also proved the following
criterion for arbitrary inclusions and applied it to the midpoint
in Figure~\ref{fig:subdivision} \cite[\S\S1--2]{BogCritical}.
We give a proof using the active ball centers.
Let \(X_0\subsetneq X\) be extremal sets. Their minimum areas agree
if and only if there is \emph{one} optimal choice for \(X_0\) such
that each point of \(X\setminus X_0\) lies in the interior of a
retained arc of that choice.
Each added point then has exactly two unit neighbors in \(X\), both
in \(X_0\). For example, the midpoint in Figure~\ref{fig:subdivision}
can be added at no cost, although some optimal choices for the
tetrahedron exclude it.

Indeed, equality means that some minimizing completion for
\(X_0\) contains \(X\). Write it as \(\mathcal B(Z)\), with \(Z\)
the union of \(X_0\) and the chosen arcs. Every point of \(X\)
has at least two unit neighbors, since deleting a point of smaller
degree would violate the unit-distance bound. Thus every point of
\(X\) is nonsmooth in this body.
At an interior point of any chosen arc the only nonsmooth mates
are its two backers, by the tangent test following \eqref{eq:circle}.
Both backers belong to \(X_0\) and hence are nonsmooth.

A new point \(x\) must have at least two active ball centers in \(Z\).
Indeed, the active normals generate the normal cone. Their positive
hull is closed, since they form a compact set in an open hemisphere
as seen by testing against an interior point. Separate any vector
outside this hull and tilt the separating direction slightly toward
the interior point. This gives strict inward motion at
all active constraints and hence a feasible small step by compactness
of \(Z\). No active center can be interior to a chosen arc, since then
\(x\) would be one of its backers in \(X_0\).

Thus each new point lies on at least two generating spheres of
\(\mathcal B(X_0)\). These incidences account for all
\(2(|X|-|X_0|)\) new unit distances. Exactly two spheres pass
through each new point, and no two new points are unit neighbors.
The two spheres meet transversely since their centers are distinct
and at distance at most one. All other constraints are strict there.
As \(x\notin X_0\), it lies in the interior of an edge.
That edge must be retained, since interior points of opposite edges
are more than one unit apart by the calculation following
\eqref{eq:circle}.
Conversely, a single minimizing choice containing all added points
proves equality by inclusion.

\subsection{Common mates}
Fix an arbitrary global minimizer \(K\) of width one for the rest of
the containment proof. In particular \(A\le A_M\).
We can already use the rectangular comparison, even though the four
points in Theorem~\ref{thm:pins} have yet to be found.

\begin{lemma}\label{lem:arc}
In any configuration \eqref{eq:fourpoints} in a minimizer \(K\), exactly one of
the two chords is joined by its circular arc. If the chords have
different lengths, this is the shorter one.

The common mates of two distinct sites form the empty set, a singleton,
a pair, or a full closed minor circular arc of angle at most \(\theta_0\).
For a retained arc as in \eqref{eq:circle} the two backers are vertices.
Every interior point is a crease point whose only nonsmooth mates are
the two backers. The common mates of the two endpoints of this retained
arc are precisely the two backers.
\end{lemma}

\begin{proof}
By \eqref{eq:width}, replacement and Proposition~\ref{prop:rectangle}
force an ordinary filling with the stated choice of arc. By the
distance calculation following \eqref{eq:circle}, the other open
arc is disjoint from \(K\).

Take \(U\) in \eqref{eq:lenses}. Its two open caps fix the opposite sites
\(q_\pm\), making them vertices. In the open central band the opposite
site is smooth, since the Hessian of \(g-U\) is positive definite there.
A second normal would give a nonconstant segment on which the support
is affine. Similarly the positive site is smooth on the open caps.
Thus the only contacts inside the rectangle with both sites nonsmooth
occur on the two interfaces, between the arc and its backers.

The tangent test following \eqref{eq:circle} shows that these
interfaces give the entire list of nonsmooth mates at each
interior point of the arc.

All common mates of any two distinct sites lie on a circle of radius at least
\(\sqrt3/2\). Measuring angles from any one member, then comparing
the two extremes, puts the entire compact set on a shortest arc
of angle at most \(\theta_0<\pi/2\). If there is a third member,
use the extremes as \(p_\pm\) and the original sites as \(q_\pm\).
The middle member rules out the reciprocal arc by the same distance
calculation. Thus the arc between the extremes is filled. Finally, if
the endpoints of a retained arc had a third common mate, their common
arc would have \(q_\pm\) as its extremes, since both are vertices.
This would give the two incompatible arcs.
\end{proof}

\begin{lemma}[Cut by a unit triangle]\label{lem:cut}
Let three sites of a body of width one, called pins, form a unit
equilateral triangle. The section by its plane and the projection onto it are
both the planar Reuleaux triangle on the pins. Every diameter avoiding
the pins has its ends strictly on opposite sides. In particular two
unit triangles have a common vertex.

Suppose also that \(K\) is a minimizer, the pins are solid and \(K\)
contains no regular unit tetrahedron. On any pair of pins the common mates other than the
third pin, if present, form with that pin a single circular arc, called
an \emph{arm}. It issues from the third pin and is backed by the
other two. All arms lie on the same side of the plane. Every mate
of a pin from which an arm issues lies in the corresponding closed
half-space.
\end{lemma}

\begin{proof}
The three unit balls bound the projection. The section contains the
three circular edges, since the normals at a pin include the entire
short arc between its two normals pointing away from the other pins.
A point on an open edge has only its center as mate, by
Lemma~\ref{lem:width}. Over the boundary of the projection the
height is zero by the unit-ball constraints. A point in the interior
of the section cannot have a mate, since it lies in the interior
of a segment in \(K\) and a Euclidean ball is strictly convex.
Two strictly positive heights cannot give a diameter, for projecting
the lower point to the plane increases the distance. The negative
case is identical. A disjoint unit triangle would therefore have to
be bipartite. This proves the triangle case of Dol'nikov's intersection
theorem \cite{Dol} directly.

The chord from the third pin to any further common mate is less than
one, so the strict orientation in Proposition~\ref{prop:rectangle}
retains the joining arc. A solid pin cannot be interior to it.
For arms on different pairs, place their common backer at zero and
the other two pins at \(b,c\), where \(b\cdot c=1/2\). Points at
positive angles \(t,s\) from \(c,b\) have the form
\[
 c-(1-\cos t)(c-b/2)+\epsilon R\sin t\,n,\qquad
 b-(1-\cos s)(b-c/2)+\epsilon'R\sin s\,n
\]
with \(R=\sqrt3/2\), \(n\) a plane normal and \(\epsilon,\epsilon'=\pm1\).
Their squared distance is
\(1+\tfrac34(1-\cos t)(1-\cos s)-\tfrac32\epsilon\epsilon'\sin t\sin s\).
Opposite signs are impossible. Finally, for an arm \(P(t)\) and any
mate \(Z\) of \(P(0)\), differentiate
\(|P(t)-Z|^2\le |P(0)-Z|^2\) at \(0+\). The initial tangent is normal
to the plane, giving the last assertion.
\end{proof}

% sections/stress.tex
\section{A measure on the diameters}\label{sec:stress}

Suppose that \(K\) minimizes volume among bodies of width one.
A local minimum in the Hausdorff metric suffices in this section.
If we move one end of a diameter outwards, the other end must move
inwards. The change in volume therefore depends on the area at the
\emph{opposite} end. A measure on ordered diameters will relate this
area to the pressure at each site.

Moving each boundary point by a single vector gives a balance of
forces. To bound the pressure sent to particular mates we also need
one-sided tests. We replace \(p\) by \(p+\eps W(p)\), allowing all
displacements in a compact convex set \(W(p)\) at once. The largest
displacement in direction \(n\), in units of \(\eps\), is the support
function \(h_{W(p)}(n)\). A segment \([0,w]\) gives the positive part
of \(w\cdot n\), as needed in Lemma~\ref{lem:marks}. The same measure
must work for all these tests.

Write $\Gamma=\partial K$, let $\sigma$ be spherical area, and put
\[
 E=\{(p,q)\in\Gamma^2:|p-q|=1\},\qquad
 \omega(\dd n)=\det(I-Q(n))\,\sigma(\dd n).
\]
Thus \(\omega\) is the reflection of \(S_K\) under \(n\mapsto-n\).
For a measure \(\Lambda\) on \(E\) write
\(\Lambda(P,Q)=\Lambda(E\cap(P\times Q))\) for Borel sets of sites
\(P,Q\), omitting braces around singletons when convenient.
At \((p,q)\in E\) the outer normal at \(p\) is \(p-q\) along this
diameter. The direction from \(p\) to its mate is \(q-p\in D_p\).

\begin{proposition}[Equilibrium on diameters]\label{prop:stress}
There is a positive symmetric Borel measure $\Lambda$ on $E$, of total mass
$T=2\pi-A$, such that, simultaneously for every Hausdorff-continuous
field $p\mapsto W(p)$ of nonempty compact convex subsets of $\R^3$,
\begin{equation}\label{eq:stress-cloud}
 \int_E h_{W(p)}(p-q)\,\Lambda(\dd p,\dd q)
 \ge \int_{\Sph}h_{W(x_K(n))}(n)\,\omega(\dd n).
\end{equation}
Every bounded Borel vector field $w$ on $\Gamma$ satisfies
\begin{equation}\label{eq:stress-equilibrium}
 \int_E w(p)\cdot(p-q)\,\Lambda(\dd p,\dd q)
 =\int_{\Sph}w(x_K(n))\cdot n\,\omega(\dd n).
\end{equation}
The first marginal $\eta$ of $\Lambda$ and the opposite area measure
\begin{equation}\label{eq:stress-marginals}
 \nu=(x_K)_\#\omega=(x_K(-\cdot))_\#S_K
\end{equation}
are mutually absolutely continuous.  They agree on the smooth sites,
and contacts between a smooth and a nonsmooth site carry no $\Lambda$-mass.

For any sites \(p,q\) put \(\eta_p=\eta(\{p\})\) and
\(\lambda_{pq}=\Lambda(\{p\},\{q\})\). Then
\(\nu(\{p\})=\Omega_p=|N(p)|\), so only vertices can carry atoms.
At a vertex \(p\) let \(\mu_p\) be the pushforward of
\(\Lambda|_{\{p\}\times\Gamma}\) under \((p,q)\mapsto q-p\).
It is supported on $D_p=-N(p)$ and, for every continuous sublinear
function $g:\R^3\to\R$,
\begin{equation}\label{eq:stress-vertex}
 \int_{D_p}g\,\dd\mu_p\ge\int_{D_p}g\,\dd\sigma,
 \qquad \mu_p(D_p)=\eta_p.
\end{equation}
Equality holds for linear $g$.
\end{proposition}

\begin{proof}
\emph{Completion.}
We first explain how to turn displacements that respect the
diameter constraint into competitors. We use Meissner's theorem on complete sets \cite[p.~43]{Meissner}.
A bounded full-dimensional set of diameter at most one is contained
in a body of width one.  A maximal such superset
$C$ exists by taking unions of chains, and maximality gives
$C=\bigcap_{q\in C}\overline B(q,1)$. In particular \(C\) is compact and convex.

At a supporting point $p$ in unit direction $n$, the vector $n$
belongs to the cone generated by the active vectors
$p-q$, $|p-q|=1$. There is at least one such vector, since otherwise
compactness would put a ball about $p$ inside $C$.
An interior point $o$ satisfies
$(p-q)\cdot(o-p)\le-|o-p|^2/2$ for every active $q$, so that cone is closed.
If it did not contain $n$, separation, followed by addition of a small
positive multiple of $o-p$, would give a direction positive against $n$
and uniformly negative against the active vectors.  A small step in this
direction stays in all the balls, since the strict inward inequality
persists near the active set and the remaining centers have uniform slack
by compactness.  This contradicts support.
Consequently $n=\sum_i a_i(p-q_i)$ with $a_i\ge0$ and
$\sum_i a_i\ge1$.  The diameter inequalities imply, for $z\in C$,
$2(p-q_i)\cdot(p-z)\ge|p-z|^2$, whence
\[
 |p-n-z|^2\le1+\bigl(1-\textstyle\sum_i a_i\bigr)|p-z|^2\le1.
\]
Thus $p-n\in C$.  Every supporting direction has width one.

\emph{The volume test.}
Choose the origin so that \(B(0,r)\subset K\subset B(0,R)\)
with \(r>0\). For an allowed field set $f(p,m)=h_{W(p)}(m)$ and define
\[
 Df(p,q)=f(p,p-q)+f(q,q-p),\qquad
 L(f)=\int_{\Sph}f(x_K(-n),-n)\,S_K(\dd n).
\]
Thus \(Df\) measures the greatest first-order increase of each
diameter and \(L(f)\) integrates the displacement against opposite
area. We claim that \(Df\le0\) on \(E\) implies \(L(f)\le0\).
Let $S_\eps=\bigcup_{p\in\Gamma}(p+\eps W(p))$.  The graph of \(W\)
is compact, so \(S_\eps\) is compact and the displacements are uniformly
bounded by a constant times \(\eps\).  If $d_\eps=\diam S_\eps$,
expansion of a maximizing squared distance gives
\[
 \limsup_{\eps\downarrow0}\frac{d_\eps-1}{\eps}
 \le\max_E Df\le0.
\]
Indeed \(d_\eps\to1\), and along a convergent subsequence the old
sites of a maximizing pair tend to some \((p,q)\in E\). The old squared
distance is at most one. If the displacements in units of \(\eps\)
tend to \(v\in W(p)\) and \(w\in W(q)\), the linear coefficient tends to
\(2(p-q)\cdot(v-w)\le2Df(p,q)\). Divide by \(d_\eps+1\to2\).

Scaling by \(1/\max(1,d_\eps)\) therefore sends each displaced point to
\[
 p+\eps v+e_\eps(p,v),\qquad
 \sup_{p,\ v\in W(p)}|e_\eps(p,v)|=o(\eps).
\]
Four affinely independent old sites remain independent for small $\eps$,
so complete this normalized set to a width-one body $C_\eps$.
Inclusion gives $h_{C_\eps}\ge h_K-O(\eps)$, and the opposite
direction gives \(h_{C_\eps}\le h_K+O(\eps)\) by constant width.

For \(\delta=\|h_{C_\eps}-h_K\|_\infty\) on \(\Sph\) we have
\((1-\delta/r)K\subset C_\eps\subset(1+\delta/r)K\), since \(h_K\ge r\).
Hence the radial functions satisfy
\(\|\rho_\eps-\rho\|_\infty=O(\eps)\).
The radial map \(u\mapsto \rho(u)u\) is bi-Lipschitz since \(1/\rho\)
is the gauge of \(K\) on \(\Sph\), Lipschitz with constant \(1/r\),
and the inverse is radial projection. For almost every \(u\) the site
\(p=\rho(u)u\) has a unique normal \(n\), with \(n\cdot u\ge r/R\).
Its mate is \(a=p-n=x_K(-n)\). For every \(v\in W(a)\) the normalized
point over \(a\) lies in \(C_\eps\), so
\(\left|n+(\rho_\eps-\rho)(u)u-\eps v-e_\eps(a,v)\right|\le1\).
Project onto \(n\) and minimize over \(v\) to obtain
\begin{equation}\label{eq:stress-radial}
 (\rho_\eps-\rho)(u)\,n\cdot u
 \le-\eps f(x_K(-n),-n)+o(\eps).
\end{equation}
The error is uniform. Radial projection has area Jacobian
\((n\cdot u)/\rho^2\) on \(\Gamma\). Expanding the radial volume
integrand \(\rho_\eps^3/3\) and using \eqref{eq:stress-radial} gives
\[
 0\le\limsup_{\eps\downarrow0}
       \frac{\vol(C_\eps)-\vol(K)}{\eps}
 \le-\int_{\Sph} f(x_K(-n),-n)\,\frac{\rho^2}{n\cdot u}\,\dd\sigma(u)
 =-L(f).
\]
The first inequality follows from local minimality. For the last
equality, the outer normal sends surface area on the smooth sites to
\(S_K\). Only the displacements of the old mates enter the upper bound.
We need no differentiable choice of completion.

\emph{One measure for all tests.}
For the dilation field $f_0(p,m)=p\cdot m$, one has
$Df_0=1$ and
$L(f_0)=A-3V=T/2>0$, by Lemma~\ref{lem:width}.
Positivity also follows by writing $L(f_0)=\int h_K(-n)\,\dd S_K$ about
the interior origin.  Translate \(W(p)\) by
$-(\max_E Df)p$. The claim for the translated sets gives
$L(f)\le(T/2)\max_E Df$.

For any finite list $f_1,\ldots,f_j$ there is a probability $P$ on $E$
with
\[
 \int_E Df_i\,\dd P\ge 2L(f_i)/T\qquad(1\le i\le j).
\]
Otherwise the compact convex set of attainable integral vectors could
be strictly separated from
$(2L(f_i)/T)_i+[0,\infty)^j$.  The separating coefficients must be
nonnegative, contradicting the preceding maximum inequality for their
nonnegative linear combination of the \(f_i\), which is admissible
by Minkowski addition. Each constraint is weakly closed since \(Df_i\)
is continuous. Weak compactness of the probabilities on \(E\) now
supplies one \(P\) for all tests.
Symmetrize \(P\), which preserves the integrals of \(Df_i\), and put
\(\Lambda=TP\). Then
\(\int_E f(p,p-q)\,\dd\Lambda=(T/2)\int_E Df\,\dd P\ge L(f)\),
as required in \eqref{eq:stress-cloud}. Taking the singleton fields
\(\{w(p)\}\) and \(\{-w(p)\}\) gives \eqref{eq:stress-equilibrium}
for continuous \(w\).
Equality of the corresponding finite vector measures then gives it
for every bounded Borel $w$.

\emph{Pressure and opposite area.}
The antipodal identity for \(Q\) proves \eqref{eq:stress-marginals}.
Testing \eqref{eq:stress-cloud} with the unit ball scaled by an
arbitrary nonnegative continuous function of \(p\) gives
\(\eta\ge\nu\). Conversely, put \(w(p)=p\mathbf 1_B(p)\) in
\eqref{eq:stress-equilibrium}. Since \(r\le p\cdot n\le R\)
for \(n\in N(p)\), we obtain \(r\eta(B)\le R\nu(B)\).
On the Borel set of smooth sites the unique normal is relatively
continuous. Testing it times an indicator gives $\eta=\nu$ there.
If a smooth \(x_K(-n)\) has a nonsmooth mate, then \(x_K(n)\)
is nonsmooth. The set of such \(n\) is \(S_K\)-null by
Lemma~\ref{lem:width}. Thus those smooth sites have zero
\(\nu\)-mass and hence zero pressure. Symmetry excludes the reverse
orientation as well.

Fix a vertex $p_0$. The matrix $Q$ vanishes almost everywhere
in the interior of $N(p_0)$, and its boundary has spherical area zero.
Thus $\nu(\{p_0\})=|N(p_0)|$. A continuous sublinear $g$ is a support
function. Use the support function
$\max(0,1-j|p-p_0|)g(-n)$ at $p$ in \eqref{eq:stress-cloud}
and let $j\to\infty$. Bounded convergence restricts both integrals to
$p=p_0$.
Writing the result in mate directions gives \eqref{eq:stress-vertex},
with equality for linear tests by equilibrium. The normal fiber at a
nonvertex has spherical area zero. Thus every nonvertex singleton has
zero $\nu$-mass and hence zero $\eta$-mass.
\end{proof}

\subsection{Pressure along creases}
Write $\mathcal V$ for the vertices and $\mathcal E$ for the crease
points. A point \(x\in\mathcal E\) has a whole interval of normals, of
angular length \(\theta(x)\le\pi/3\). Only its two endpoints can lead
to nonsmooth mates. Call these two mates its \emph{endpoint mates}.

The retained arc \(p(\phi)\) of \eqref{eq:circle} illustrates how
the pressure reaches these mates. Put \(a=\arcsin e\), so \(R=\cos a\).
At an interior point the outward normals are
\[
 n(\phi,t)=(\cos t\sin\phi,\sin t,\cos t\cos\phi),\qquad -a\le t\le a .
\]
The normal sweeps out spherical area \(\cos t\,\dd t\,\dd\phi\).
The opposite site \(p(\phi)-n(\phi,t)\) sweeps out area
\((\cos t-R)\,\dd t\,\dd\phi\). The difference of the two densities
is exactly the speed \(R\) of \(p(\phi)\). The opposite area density
is symmetric and vanishes at both ends because the endpoint mates
are fixed.

For a general crease we will index the normal intervals by a
transverse coordinate \(y\). If the site moves at speed \(v\) in
\(y\) and its normals sweep out area with density \(J\) in angle and
\(y\), the opposite density is again \(J-v\). There are two steps
to computing the pressure. First resolve every normal into the two
endpoint normals. Equilibrium then determines the two endpoint loads
from the opposite area of the \emph{whole} interval. Next use the
fact that \(J\) varies sinusoidally with angle. This splits \(J-v\)
into a symmetric part due to motion and a nonnegative remainder
determined by its endpoint values (Figure~\ref{fig:crease}).
We mark the two parts by \(\mathrm s,\mathrm r\), respectively.
A fixed endpoint mate receives at most half the pressure. With two
fixed mates the remainder vanishes.

We will need two bounds for the pressure per unit area, \(B_1\) for
the remainder and \(B_e\) for the speed part. The constant \(C_1\)
bounds the return from the remainder to one fixed vertex. Each unit of
speed pressure returns half a unit to a fixed endpoint mate, while
the area estimate guarantees only \(1/B_e\) units of opposite area.
Since \(1/2>C_1/B_e\), the return estimate \eqref{eq:returns} will
also need a bound on the total speed pressure \(\Pi\). Put
\begin{equation}\label{eq:stress-constants}
 \begin{gathered}
 B_1=\frac12+\frac{\pi}{3\sqrt3},\qquad B_e=1.123517,\qquad
 C_1=1-\frac{\pi}{3\sqrt3},\\
 \psi(\theta)=\frac{\theta-\sin\theta}{2(1+\cos\theta)},\qquad
 \kappa=\frac23-\frac{\sqrt3}{\pi},\qquad
 h_*=\psi(\pi/3)=\frac{\pi/3-\sqrt3/2}{3}.
 \end{gathered}
\end{equation}

\begin{lemma}[Crease measures]\label{lem:creases}
On $\Gamma\setminus\mathcal V$ there are decompositions into nonnegative
Borel measures
$\nu=\nu^{\mathrm s}+\nu^{\mathrm r}$ and
$\eta=\eta^{\mathrm s}+\eta^{\mathrm r}$.
Extend each component by zero at vertices. The speed components
vanish off \(\mathcal E\) and satisfy there
\begin{equation}\label{eq:stress-speed}
 \begin{aligned}
 \dd\nu^{\mathrm s}(x)
   &=\bigl(2\tan(\theta(x)/2)-\theta(x)\bigr)\,\dd\mathcal H^1(x),\\
 \dd\eta^{\mathrm s}(x)&=2\psi(\theta(x))\,\dd\mathcal H^1(x),\\
 \eta^{\mathrm s}&\le B_e\nu^{\mathrm s},\qquad
 \Pi:=\eta^{\mathrm s}(\mathcal E)\le\kappa T .
 \end{aligned}
\end{equation}
On the entire nonvertex set \(\eta^{\mathrm r}\le B_1\nu^{\mathrm r}\).
In particular $\eta\le B_e\nu$ off the vertices.

Fix a vertex \(p\) and a Borel set \(B\subset\mathcal E\) whose sites
all have \(p\) as an endpoint mate. Then
\begin{equation}\label{eq:stress-fixed}
 \tfrac12\eta^{\mathrm s}(B)\le\Lambda(B,\{p\})
 \le\tfrac12\eta^{\mathrm s}(B)+C_1\nu^{\mathrm r}(B),
 \qquad
 \Lambda(B,\{p\})\le\tfrac12\eta(B).
\end{equation}
If both endpoint mates of every site of $B$ are fixed vertices $p,q$,
then $\nu^{\mathrm r}(B)=\eta^{\mathrm r}(B)=0$ and
\begin{equation}\label{eq:stress-two-fixed}
 \Lambda(B,\{p\})=\Lambda(B,\{q\})
   =\int_B\psi(\theta(x))\,\dd\mathcal H^1(x).
\end{equation}
Thus on the interior of the retained arc \eqref{eq:circle} each
backer receives \(R\psi(2\arcsin e)\,\dd\phi\), since the arclength
element is \(R\,\dd\phi\). For backers at distance one this is \(h_*\)
per unit arclength. Any atoms at the ends of the arc are counted
separately.

The identities and inequalities between measures on sites hold
after integration against a common nonnegative Borel function \(w\)
of the site. The bound \(\Pi\le\kappa T\) concerns total masses.
Indeed, on the open arc just described \(\eta^{\mathrm s}=\eta\),
so the local comparison \(\eta^{\mathrm s}\le\kappa\eta\) would fail.

For the weighted form of the total bound let \(G\) be the union of
the relative interiors of \(N(x)\) for \(x\in\mathcal E\), and set
\(b(n)=1-\det Q(n)-\det Q(-n)\) almost everywhere.
If \(F\) is a nonnegative even Borel function on \(\Sph\) with
\(F(n)\ge w(x_K(n))\) on \(G\), then
\[
 \int_{\mathcal E} w\,\dd\eta^{\mathrm s}
 \le\kappa\int_G w(x_K(n))\,b(n)\,\dd\sigma(n)
 \le\frac{\kappa}{2}\int_{\Sph}F(n)b(n)\,\dd\sigma(n).
\]
\end{lemma}

\begin{proof}
We first use equilibrium to recover the two endpoint loads.
We then group the normal intervals into measurable families
and compute the area on each family. The split into motion
and remainder gives the local bounds. To estimate the total
we pair antipodal directions on the sphere.

\emph{Endpoint pressures.}
Choose Borel labels \(n_0(x),n_1(x)\) for the two endpoints of
\(N(x)\). Indeed the normal graph is closed with compact fibers, so
their chordal diameter is upper semicontinuous. The triples
\((x,n_0,n_1)\) with \(x\in\mathcal E\), \(n_0,n_1\in N(x)\) in
lexicographic order and distance equal to that diameter form a Borel
set. Each short interval has a unique ordered farthest pair. The
projection onto \(x\) therefore has a Borel inverse
\cite[Corollary~15.2]{Kechris}.

The wedge observation and the exclusion of mixed contacts concentrate
\(\Lambda\) over \(\mathcal E\) on the graphs \(q=x-n_i(x)\).
Denote the first marginals of these restrictions by \(\eta_i\), so
\(\eta=\eta_0+\eta_1\) on \(\mathcal E\).
Put $c=\cos\theta$ and use the Borel dual vectors
\[
 d_0=\frac{n_0-cn_1}{\sin^2\theta},\qquad
 d_1=\frac{n_1-cn_0}{\sin^2\theta}.
\]
They satisfy \(d_i\cdot n_j=\mathbf 1_{\{i=j\}}\) and have norm
\(1/\sin\theta\). Measure the angle \(t\) from \(n_0\) along the
interval. For Borel \(B\subset\mathcal E\) we get
\begin{equation}\label{eq:stress-endpoint}
 \eta_0(B)=\int_{x_K^{-1}(B)}U\,\dd\omega,\qquad
 \eta_1(B)=\int_{x_K^{-1}(B)}W\,\dd\omega,\qquad
 U=\frac{\sin(\theta-t)}{\sin\theta},\quad
 W=\frac{\sin t}{\sin\theta}.
\end{equation}
Indeed \(n=Un_0+Wn_1\), so the test
\(d_i\mathbf 1_{B\cap\{\theta\ge1/j\}}\), extended by zero, picks out
the \(i\)-th load on the left of \eqref{eq:stress-equilibrium} and
the corresponding coefficient on the right. Both coefficients are
nonnegative, so monotone convergence removes the cutoff.

\emph{A measurable family of intervals.}
We need coordinates in which we can differentiate across intervals
even when their endpoints vary irregularly. Use gnomonic charts
\(\phi(s,z)=(s,z,1)/\sqrt{1+s^2+z^2}\) in a countable dense set of
orthonormal frames. In the upper hemisphere of each frame the
intervals become straight segments. Enumerate the choices of frame,
integer bound \(m>0\) and rationals \(s_0,\delta\) with \(\delta>0\).
A site qualifies if both endpoint normals have positive third
coordinate, their chart coordinates lie in \((-m,m)^2\), and
the ordered abscissae satisfy
\[
 s_-<s_0-\delta<s_0+\delta<s_+ .
\]
These are Borel tests. A frame with pole at the midpoint of the
interval and first axis tangent there gives strict inequalities for
some choice of the bounds. Nearby frames do too. Assign each site
to the first qualifying class.

In one class \(\mathcal C\) let \(y\) be the height of the segment at
\(s=s_0\). Put
\[
 P(y)=x_K(\phi(s_0,y)),\qquad
 Y=\{y\in(-m,m):P(y)\in\mathcal C\}.
\]
This Borel set gives precisely the required heights. Each interval
of the class crosses the transversal once and
\(\phi(s_0,y)\in N(P(y))\). Thus \(P\) is Lipschitz on \((-m,m)\)
and maps \(Y\) bijectively onto \(\mathcal C\).
Write the segments as \(z=y+(s-s_0)k(y)\) with Borel endpoint
abscissae \(s_\pm(y)\). Distinct segments cannot meet even at an
endpoint, since \(x_K\) is single-valued. Comparing the heights at
both edges of the slab gives
\(\delta|k(y)-k(y')|\le|y-y'|\).
Extend \(k\) Lipschitzly to \((-m,m)\).

\emph{The two areas.}
On the Borel set
\(\mathcal D=\{(s,y):y\in Y,\ s_-(y)\le s\le s_+(y)\}\)
write
\[
 a=(s,y+(s-s_0)k(y),1),\quad D=|a|,\quad n=a/D,\quad
 C=|a\times(1,k,0)|,\quad M=1+(s-s_0)k'(y).
\]
Here \(n\) is Lipschitz on the bounding rectangle and maps
\(\mathcal D\) bijectively onto \(x_K^{-1}(\mathcal C)\).
Since \(a_s=(1,k,0)\) and \(a_y=(0,M,0)\), we have
\[
 |n_s|=C/D^2,\qquad
 n\cdot(n_s\times n_y)=\det(a,a_s,a_y)/D^3=M/D^3 .
\]
Fix \(s\). The function \(y+(s-s_0)k(y)\) is increasing on the
slice \(Y_s=\{y:(s,y)\in\mathcal D\}\), since a reversal would force
an intersection between \(s_0\) and \(s\). At density points of
\(Y_s\) where \(k\) is differentiable, difference quotients along
the slice give
\[
 M(s,y)=\lim_{\substack{z\to y\\z\in Y_s}}
 \frac{z+(s-s_0)k(z)-y-(s-s_0)k(y)}{z-y}\ge0 .
\]
By Fubini, for almost every \(y\in Y\)
this holds for almost every \(s\) on its segment. As \(M\) is affine
in \(s\) and equals one at \(s_0\), it is positive throughout the
open segment and nonnegative at the ends.

We take Borel representatives of derivatives, setting them to zero
where undefined. We may discard the exceptional null set of heights
when defining the component densities.

The area Jacobian is positive almost everywhere on
\(\mathcal D\). By the area formula the preimage there of a spherical
null set has zero integral of this Jacobian, hence zero planar area.
Thus \(Q(n)\) exists for almost every \((s,y)\in\mathcal D\).
At density points of \(\mathcal D\) where the derivatives exist,
the identity \(x_K(n(s,y))=P(y)\) gives
\[
 Qn_s=0,\qquad Qn_y=P'(y).
\]
Indeed if the differentials of the two extended maps differed, a cone
of directions would be missing from \(\mathcal D\) near that point.
By symmetry \(Q\) acts by some \(\lambda\in[0,1]\) on the transverse
tangent line spanned by \(e_\perp=a\times(1,k,0)/C\). Since
\(e_\perp\cdot n_y=M/(CD)\), we have \(v=|P'|=\lambda M/(CD)\).

Now change from \(s\) to angular distance \(t\) from \(n_0\)
separately on each interval. The substitution is Borel with Borel
inverse by injectivity \cite[Corollary~15.2]{Kechris}. It uses only
\(|dt/ds|=C/D^2\), irrespective of orientation.
The spherical area formula and \(\det(I-Q)=1-\lambda\) give
\begin{equation}\label{eq:stress-disintegration}
 \dd\sigma=J(t,y)\,\dd t\,\dd y,\qquad
 J=\frac{M}{CD},\qquad
 \dd\omega=(J-v)\,\dd t\,\dd y,\qquad v=|P'(y)|.
\end{equation}
In particular for any nonnegative Borel weight \(w\) on sites,
\[
 \int_{\mathcal C}w\,\dd\nu
 =\int_Y w(P(y))\int_0^{\theta(P(y))}(J(t,y)-v(y))\,\dd t\,\dd y .
\]
The area belongs to the opposite sites \(P(y)-n\), but the weight
is evaluated at \(P(y)\). Inserting \(U\) or \(W\) in the inner
integral gives \(\eta_0\) or \(\eta_1\) by \eqref{eq:stress-endpoint}.
The two endpoint graphs in \(\mathcal D\) are planar-null by Fubini,
so their Lipschitz images have zero spherical area. Since \(U,W\)
are positive in the interior, both marginals are equivalent to
\(\nu\) on \(\mathcal E\).

For almost every \(y\), \(J\) is a sinusoid in \(t\).
Indeed \(C=|(-k,1,s_0 k-y)|\) is independent of \(s\), and
\(M/D=(k',0,1-s_0k')\cdot n\) is linear in \(n\) on the great circle. By Fubini,
\(J\ge v\) almost everywhere on almost every interval. Continuity
extends this inequality to the whole closed interval for each such
\(y\), without differentiating the endpoint functions.

\begin{figure}[htb]
\centering
% figures/crease.tex
% Left: schematic gnomonic chart, one drawing unit represents 1/4
% of a chart unit. All intervals are shorter than pi/3 in angular length.
% Right: (3.12) per unit speed, theta=pi/3, J(0)/v=1 and J(theta)/v=1+.4 sin(theta).
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \begin{scope}[shift={(-3.7,-1.2)}]
  \fill[navy!6] (-.69,-.04) rectangle (.69,2.64);
  \foreach \x in {-.69,.69}{\draw[densely dashed,navy!50] (\x,-.04)--(\x,2.64);}
  \draw[navy!70] (0,-.04)--(0,2.64) node[above] {$s_0$};
  \foreach \xl/\yl/\xr/\yr in {-2.06/.48/1.83/.06,-1.87/.86/2.13/.54,-2.1/1.68/1.76/2.05,-1.6/2.08/2.04/2.61}{
   \draw[navy!85!black,semithick] (\xl,\yl)--(\xr,\yr);
   \fill[navy!85!black] (\xl,\yl) circle(1pt) (\xr,\yr) circle(1pt);}
  \draw[teal,very thick] (-1.98,1.10)--(2.08,1.506);
  \foreach \x/\y in {-1.98/1.10,2.08/1.506,0/1.298}
    \fill[teal] (\x,\y) circle(1.6pt);
  \node[above=0pt,teal] at (.2,1.35) {$y$};
  \node[left,teal] at (-1.98,1.10) {$n_0$};
  \node[right,teal] at (2.08,1.506) {$n_1$};
  \draw[<->,>=Latex,thin] (-.69,-.28)--(.69,-.28) node[midway,below] {$2\delta$};
 \end{scope}
 \begin{scope}[shift={(0,-1.32)},x=.08cm,y=6cm]
 \fill[teal!18] (0,0) -- plot [domain=0:60,samples=61] (\x,{cos(\x-30)/cos(30)-1}) -- (60,0)--cycle;
 \fill[navy!8] (0,0) -- plot [domain=0:60,samples=61] (\x,{cos(\x-30)/cos(30)-1+.4*sin(\x)}) --
 plot[domain=60:0,samples=61] (\x,{cos(\x-30)/cos(30)-1})--cycle;
 \draw[navy,thick] plot [domain=0:60,samples=61] (\x,{cos(\x-30)/cos(30)-1+.4*sin(\x)});
 \draw[teal,semithick,densely dashed] plot [domain=0:60,samples=61] (\x,{cos(\x-30)/cos(30)-1});
 \draw[navy!75,thin] (60,0)--(60,{.4*sin(60)});
 \draw[->,>=Latex] (0,0)--(66,0) node[right] {$t$};
 \draw[->,>=Latex] (0,0)--(0,.46) node[above] {$J/v-1$};
 \node[below] at (0,0) {$0$};\node[below] at (60,0) {$\theta$};
 \node[teal!75!black] at (30,.066) {\footnotesize motion};
 \node[navy] at (38,.232) {\footnotesize remainder};
 \end{scope}
\end{tikzpicture}\par

\caption{The schematic chart on the left indexes normal intervals
by their height \(y\) at \(s_0\). The right panel illustrates
\eqref{eq:stress-positive-split} per unit speed for \(v>0\),
\(\theta=\pi/3\), \(\delta_0=0\) and \(\delta_1=.4v\sin\theta\).
The dashed curve separates the contribution \(U+W-1\) of motion
from the remainder \(.4\sin t\).}
\label{fig:crease}
\end{figure}

\emph{Two positive components.}
Put $\alpha=U+W$ and $\delta_i=J(i\theta)-v$ for $i=0,1$.
The sinusoid \(J\) equals \(J(0)U+J(\theta)W\), since the two
agree at \(0,\theta\) and \(\theta<\pi\). Subtracting \(v\) gives
\begin{equation}\label{eq:stress-positive-split}
 J-v=v(\alpha-1)+\delta_0U+\delta_1W,\qquad \delta_0,\delta_1\ge0.
\end{equation}
Both components in Figure~\ref{fig:crease} are nonnegative since for
\(a=\theta/2\) we have
\(\alpha=\cos(t-a)/\cos a\ge1\). In the integral for \(\nu\)
use \(v(\alpha-1)\) for \(\nu^{\mathrm s}\) and
\(\delta_0U+\delta_1W\) for \(\nu^{\mathrm r}\). Multiplication by
\(\alpha\) gives the corresponding pressures, since \(\eta=\eta_0+\eta_1\).
This retains the entire remainder even where \(v=0\).

For the two even tests \(1,\alpha\), reflection about the midpoint
allows us to replace the remainder by \((\delta_0+\delta_1)\alpha/2\)
under the integral, since reflection interchanges \(U,W\). Write
\[
 I_1=\int_0^\theta\alpha\,\dd t=2\tan a,\qquad
 I_2=\int_0^\theta\alpha^2\,\dd t=a\sec^2a+\tan a.
\]
The speed terms give area \(v(I_1-\theta)\) and pressure
\(v(I_2-I_1)=2v\psi(\theta)\) per \(\dd y\). The one-dimensional
area formula for \(P\), injective on \(Y\), takes \(v\,\dd y\) to
arclength on \(\mathcal C\). Summing over the disjoint classes
gives the first two identities in \eqref{eq:stress-speed}.
The remainder and speed pressure-to-area ratios are, respectively,
\begin{equation}\label{eq:stress-ratios}
 R_1=\frac{I_2}{I_1}=\frac12+\frac{\theta}{2\sin\theta},
 \qquad
 R_{\mathrm s}=\frac{I_2-I_1}{I_1-2a}
   =\frac{a\tan^2a}{2(\tan a-a)}-\frac12.
\end{equation}
The first increases up to $B_1$.
For the second, set $f(a)=\tan a-a=\sum_{d\ge3}c_da^d$.
Its nonzero coefficients are positive, recursively from
$\tan'=1+\tan^2$.  With weights $w_d=c_da^d/f(a)$,
differentiating the weighted mean \(af'/f=\sum_d d w_d\) gives
\[
 a\frac{d}{da}\left(\frac{af'}{f}\right)
   =\sum_d d^2w_d-\left(\sum_d d w_d\right)^2\ge0.
\]
Thus $R_{\mathrm s}$ increases and
\[
 R_{\mathrm s}\le
 \frac{2\pi-3\sqrt3}{3(2\sqrt3-\pi)}<1.123517=B_e.
\]
The last strict bound follows, for example, from
$3.141592653589793<\pi<3.141592653589794$ and
$1.732050807568877<\sqrt3<1.732050807568878$.
Also $R_1\le R_{\mathrm s}$ by
$2aI_2\ge I_1^2$.  On smooth sites assign all area and pressure to the
remainder, where their ratio is one.

\emph{The total speed pressure.}
The set \(G\) is Borel by the endpoint labels, since it consists of
the normals over \(\mathcal E\) other than the two endpoints of
their respective intervals. The wedge observation gives
\(G\cap(-G)=\varnothing\). For eigenvalues \(l,m\) of \(Q\) the even
density \(b\) equals \(l(1-m)+m(1-l)\ge0\), with integral
\(4\pi-2A=2T\). On \(G\) we have \(b=\lambda\) almost everywhere.
Thus \(bJ=v\) in \eqref{eq:stress-disintegration}, giving
\[
 \int_G w(x_K(n))b(n)\,\dd\sigma(n)
 =\sum_{\mathcal C}\int_Y w(P(y))\,v(y)\theta(P(y))\,\dd y
 =\int_{\mathcal E} w\theta\,\dd\mathcal H^1 .
\]
Since \(2\psi(\theta)/\theta=(1-\sin\theta/\theta)/(1+\cos\theta)\)
increases to \(\kappa\), this proves the first weighted inequality.
For the second, replace \(w(x_K(n))\) by its even majorant \(F(n)\).
The integrals of \(Fb\) over \(G\) and \(-G\) agree, so each is at
most half the integral over \(\Sph\). Taking \(w=F=1\) gives
\(\Pi\le\kappa T\), even for infinite crease length.
Lemma~\ref{lem:projection} will use the absolute vertical component
of the normal as the majorant for absolute height.

\emph{A fixed endpoint.}
Restrict to the Borel set \(Y_p\subset Y\) where a given vertex
\(p\) is an endpoint mate. Measure \(t\) from this endpoint, swapping
labels when necessary. The endpoint normal is \(P(y)-p\), so its
abscissa \(s_p(y)\) is Lipschitz on \(Y_p\). Indeed this coordinate
is the ratio of the first and third components of the normal, and
the bounded chart keeps the denominator away from zero. Extend
\(s_p\) Lipschitzly to the parameter interval.

At a density point \(y\) of \(Y_p\) where \(P,k,s_p\) are
differentiable, every \(m\in N(P(y))\) satisfies
\(m\cdot(P(z)-P(y))\le0\) for \(z\in Y_p\). Taking the same two
sequences \(z\to y\) from opposite sides for all \(m\) gives
\(P'(y)\perp\operatorname{span}N(P(y))\). The identity
\(n(s_p(y),y)=P(y)-p\) on \(Y_p\) similarly gives
\[
 n_s s_p'(y)+n_y=P'(y).
\]
This one-variable chain rule uses only the explicit chart formula
and differentiability of \(k\) at \(y\). Project onto \(e_\perp\),
perpendicular to the plane of the great circle. The first term
vanishes. Since \(P'\) is parallel to \(e_\perp\) and \(J\ge0\)
up to the endpoints, we obtain
\[
 v=|P'|=|e_\perp\cdot n_y(s_p(y),y)|=J(0)
 \qquad\text{for almost every }y\in Y_p .
\]
This requires no derivative of \(x_K\) at the endpoint. Countability of the vertices allows all fixed
vertex mates to be treated simultaneously.

It follows that $J-v=v(\alpha-1)+\xi\sin t$, where
$\xi=(J(\theta)-v)/\sin\theta\ge0$.
The two endpoint pressures per $\dd y$ are exactly
\begin{equation}\label{eq:stress-fixed-densities}
 \begin{aligned}
 L_0&=v\psi(\theta)
       +\xi\frac{\sin\theta-\theta\cos\theta}{2\sin\theta},\\
 L_1&=v\psi(\theta)
       +\xi\frac{\theta-\sin\theta\cos\theta}{2\sin\theta}.
 \end{aligned}
\end{equation}
These are the elementary integrals of $U(J-v)$ and $W(J-v)$.
The remainder area is \(\xi(1-\cos\theta)\). When \(\xi>0\), the
ratio of its load at the fixed vertex to this area is
\begin{equation}\label{eq:one-endpoint}
 r(\theta)=
 \frac{\sin\theta-\theta\cos\theta}{2\sin\theta(1-\cos\theta)}
 =\frac12
 \frac{\int_0^\theta t\sin t\,\dd t}
      {\int_0^\theta(\cos t-\cos2t)\,\dd t}
 \le r(\pi/3)=C_1.
\end{equation}
For the inequality, the ratio of the integrands is
$t\cos(t/2)/\sin(3t/2)$. It increases since, for $x=t/2$, its reciprocal is
$\tfrac12(\sin x/x)(4\cos x-\sec x)$, a product of positive decreasing
functions on $(0,\pi/6]$.  A ratio of integrals with positive denominator
inherits this monotonicity.
The speed loads in \eqref{eq:stress-fixed-densities} are equal,
and the other coefficients give $L_0\le L_1$, since
$(1+\cos\theta)(\theta-\sin\theta)\ge0$.
This proves \eqref{eq:stress-fixed}.
If the other endpoint is also a fixed vertex, then $J(\theta)=v$,
so $\xi=0$ and the arclength identity gives
\eqref{eq:stress-two-fixed}.
The exceptional sets of heights \(y\) have measure zero, so their
images carry neither area nor pressure by \eqref{eq:stress-disintegration}
and have zero length by the Lipschitz property of \(P\).
Summing over the classes proves the endpoint comparisons as
inequalities of measures. Integration against arbitrary nonnegative
Borel site weights follows by monotone convergence.
\end{proof}

% sections/roof.tex
\section{Pressure at a vertex}\label{sec:roof}

How much pressure can a vertex carry per unit of opposite area?
We will isolate a single spherical triangle that accounts for all
the excess above \(B_1\). Its size will give a lower bound on the
area needed to sustain that excess.

Fix a vertex \(p\). Write \(D=D_p=-N(p)\) for the disk of directions
from \(p\) to its mates, \(\Omega=|D|>0\), \(\mu=\mu_p\) and
\(\eta=\mu(D)\). The disk is closed and spherically convex, and its
chords have length at most one. Proposition~\ref{prop:stress} gives
\begin{equation}\label{eq:roof-order}
 \int_D g\dd\mu\ge\int_D g\dd\sigma
 \qquad\text{for every continuous sublinear function }g\colon\R^3\to\R.
\end{equation}
Using both signs gives equality for linear functions. All the arguments
below apply to any disk and measure with these properties.

\subsection{Reduction to spherical triangles}

To bound an integral against \(\mu\) from above, we majorize the
integrand by a concave homogeneous function and apply
\eqref{eq:roof-order} with the opposite sign. Finite samples let us
compute the resulting area integral one triangle at a time.

\begin{lemma}\label{lem:roof}
The spherical convex hull of $\supp\mu$ is $D$. For Borel data
$b\colon D\to[0,1]$, define
\[
 F_b(n)=\inf\{v\cdot n:v\cdot m\ge b(m)\text{ for all }m\in D\}.
\]
Then
\begin{equation}\label{eq:roof-majorant}
 \int_D b\dd\mu\le\int_D F_b\dd\sigma.
\end{equation}
Take nested finite samples \(A_j\subset D\) spanning spherical polygons
\(D_j\), with \(\{(m,b(m)):m\in\bigcup_j A_j\}\) dense in the graph
of \(b\). One may include any finite set of marks in \(A_1\).
Let \(F_{b,j}\) be the same infimum with constraints only at
\(m\in A_j\), restricted to \(D_j\) and extended by zero elsewhere.
Then
\[
 \int_D F_b\dd\sigma=\lim_{j\to\infty}\int_{D_j}F_{b,j}\dd\sigma .
\]
Each \(D_j\) admits a triangulation with corners in \(A_j\) such that
on each triangle with corners \(n_1,n_2,n_3\),
\[
 F_{b,j}(n)=\sum_{i=1}^3 b(n_i)\lambda_i(n),\qquad
 n=\sum_{i=1}^3\lambda_i(n)n_i,\qquad \lambda_i(n)\ge0 .
\]
\end{lemma}

\begin{proof}
Fix $a\in D$. Since $a\cdot n\ge1/2$ on $D$, the gnomonic map
$n\mapsto n/(a\cdot n)$ sends \(D\) to a compact convex subset
of the plane \(a\cdot x=1\). If the hull of $\supp\mu$ omitted a point of
$D$, affine separation in this plane would give a linear function on
the sphere whose positive part vanishes on $\supp\mu$ and is positive
on a set of positive area in $D$. This contradicts
\eqref{eq:roof-order}. Positivity of the area also holds when the
separated point is on the boundary, by joining it to an interior point.

The vector \(2a\) is feasible. For \(L\ge2\) restrict the infimum
to \(|v|\le L\), obtaining \(F_b^{(L)}\). Its negative is the support
function of the reflected compact feasible set. Thus
\[
 \int_D b\dd\mu\le \int_D F_b^{(L)}\dd\mu
 \le\int_D F_b^{(L)}\dd\sigma .
\]
On \(D\), \(0\le b\le F_b^{(L)}\le2\) and \(F_b^{(L)}\downarrow F_b\).
Bounded convergence gives \eqref{eq:roof-majorant}.

In the gnomonic plane lift each sampled point \(m/(a\cdot m)\) to
height \(b(m)/(a\cdot m)\). The affine functions above these points
are precisely the restrictions of the feasible linear forms for
the sample. Their infimum, \(F_{b,j}(n)/(a\cdot n)\), is the upper
boundary of the convex hull of the lifted points. Triangulate its
faces using their vertices. A mark below this boundary contributes
no vertex. On each triangle the affine barycentric weights \(w_i\)
give the conic coefficients
\(\lambda_i(n)=w_i(a\cdot n)/(a\cdot n_i)\).

The graph of \(b\) has a countable dense subset. Density of the
sample directions alone could miss a jump in the data. Fix
\(n\in\operatorname{int}D\). By approximating a triangle surrounding
its image, we see that all sufficiently large \(D_j\) contain a
fixed neighborhood of \(n\). Feasible forms for these samples with
\(v\cdot n\le3\) are uniformly bounded. Otherwise, normalizing and
passing to a subsequence gives a nonzero linear form nonnegative on
that neighborhood and zero at \(n\), which is impossible.
A subsequential limit of near minimizers therefore exists and
satisfies all constraints by nesting and graph density. Hence
\(F_{b,j}(n)\uparrow F_b(n)\). The zero extensions lie between zero
and two. Since \(\sigma(\partial D)=0\), bounded convergence gives
the asserted limit. No limit against \(\mu\) is needed here.
\end{proof}

For a nondegenerate spherical triangle \(T\subset D\) with vertices
\(n_1,n_2,n_3\), put
\[
 t_{ij}=|n_i-n_j|^2,\qquad q=t_{12}+t_{23}+t_{31}-2,\qquad
 \Delta=|\det(n_1,n_2,n_3)|.
\]
Write $O$ for its area and $U=\int_T\sum_i\lambda_i\dd\sigma$ for
the integral of the conic interpolant with corner values one. We want to
bound the excess $U-B'O$ for $B'\le4/3$.
Since $1-q=\sum_{i<j}(1-t_{ij})$, fixing $q$ fixes the total deficit
in the three squared chords. For \(q>0\) the ratio \((U-B'O)/\Delta\)
is largest when the entire deficit falls on a single side.
The resulting triangle has squared chords \((1,1,q)\).
We estimate the determinant separately to recover the excess itself.

\begin{lemma}\label{lem:simplex}
Set
\begin{align*}
 B_1&=\frac12+\frac{\pi}{3\sqrt3},&
 \Delta_*&=\frac1{\sqrt2},&
 O_*&=3\arccos(1/3)-\pi,&
 U_*&=\frac\pi6\sqrt{\frac32}.
\end{align*}
Every such triangle satisfies $U\le U_*$ and $\Delta\le\Delta_*$.
If $q\le0$, then $U\le B_1O$. If $q>0$, then
\begin{equation}\label{eq:roof-determinants}
 \frac{\sqrt{q(3-q)}}2\le\Delta\le E_{\rm det}(q),\qquad
 O\ge o(q):=2\arctan\frac{\sqrt{q(3-q)}}{6-q},
\end{equation}
where $E_{\rm det}(q)=h\sqrt{3-2h}$ and $h=(2+q)/6$.
For $B'\le4/3$, the function
\begin{equation}\label{eq:roof-simplex}
 \mathcal J_{B'}(t)=\int_{\mathcal L}(x^{-2}-B'x^{-3/2})\dd\ell,
 \qquad x=1-\sum_{i<j}t_{ij}\ell_i\ell_j,
\end{equation}
on $\mathcal L=\{\ell_i\ge0:\sum_i\ell_i=1\}$, with
$\dd\ell=\dd\ell_1\dd\ell_2$, is symmetric, increasing in each
coordinate and convex on $[0,1]^3$. Moreover
$U-B'O=\Delta\mathcal J_{B'}(t)$ and, for $q>0$,
\begin{equation}\label{eq:roof-trial}
 \mathcal J_{B'}(t)\le\mathcal J_{B'}(1,1,q)
 =\frac{2[u(q)-B'o(q)]}{\sqrt{q(3-q)}},
\end{equation}
where \(r^2=1/(4-q)\), \(a_1=a_2=1,\ a_3=\sqrt q\) and
\begin{equation}\label{eq:roof-u}
 u(q)=\sum_{i=1}^3
 \frac{\arcsin(a_i/2)\sqrt{4r^2-a_i^2}}
 {\sqrt{1-r^2}\sqrt{4-a_i^2}}.
\end{equation}
\end{lemma}

\begin{proof}
Radially project the flat triangle to \(T\). For
\(y=\sum_i\ell_i n_i\) we have \(|y|^2=x\) and
\(\big|y\cdot(\partial_1 y\times\partial_2 y)\big|=\Delta\). Hence
\[
 n=\frac{\sum_i\ell_i n_i}{\sqrt x},\qquad
 \lambda_i=\frac{\ell_i}{\sqrt x},\qquad
 \dd\sigma=\Delta x^{-3/2}\dd\ell,\qquad x\ge\frac23.
\]
The last inequality follows from
$\sum_{i<j}\ell_i\ell_j\le1/3$. The first two derivatives of
$x^{-2}-B'x^{-3/2}$ with respect to $1-x$ are
\[
 x^{-3}\bigl(2-\tfrac32 B'\sqrt x\bigr),\qquad
 x^{-4}\bigl(6-\tfrac{15}4B'\sqrt x\bigr),
\]
which are nonnegative in the stated range. This proves the properties
of $\mathcal J_{B'}$. When $0<q<1$, the weights
$(1-t_{ij})/(1-q)$ express $t$ as a convex combination of the
permutations of $(1,1,q)$, proving the comparison. At \(q=1\) there is equality.
For \(q\le0\) increase the coordinates to sum two and compare with
\((1,1,0)\). This comparison takes place on the whole cube, even
where the chords do not form a triangle. At this last triple
\[
 \int_{\mathcal L}x^{-2}\dd\ell=\frac13+\frac{2\pi}{9\sqrt3},
 \qquad
 \int_{\mathcal L}x^{-3/2}\dd\ell=\frac23.
\]
They follow by integrating
$(1-s)(1-s+s^2)^{-j}$ on $[0,1]$, for $j=2,3/2$.
Their ratio is \(B_1\), so \(\mathcal J_{B_1}(1,1,0)=0\).

The Gram matrix of the rays has trace three and largest eigenvalue
$L\ge2$, by the Rayleigh quotient of $(1,1,1)$. Its determinant is
at most $L(3-L)^2/4\le1/2$, giving $\Delta\le\Delta_*$.
For $q>0$ the endpoint Gram matrices corresponding to permutations of
$(1,1,q)$ are positive definite, each with determinant $q(3-q)/4$.
Concavity of log determinant gives the lower bound in
\eqref{eq:roof-determinants}. Averaging the actual Gram matrix over
permutations gives the equilateral Gram matrix with squared chords
$2h$ and determinant $h^2(3-2h)$, giving the upper bound.

The solid-angle and vector-area identities are
\begin{equation}\label{eq:roof-area}
 O=2\arctan\frac{2\Delta}{6-q},\qquad
 \int_T n\dd\sigma=\frac12\sum_{\text{sides}}s\,\xi,
\end{equation}
where $s$ is spherical side length and $\xi$ its inward unit
conormal. The first follows from the half-angle
formula \(\tan(O/2)=\Delta/(1+\sum_{i<j} n_i\cdot n_j)\)
for spherical excess. The triangle lies in a cap of radius \(\pi/3\),
so \(O<\pi\). The second is
$\frac12\int_{\partial T}n\times\dd n$. The determinant lower bound
now proves $O\ge o(q)$. At three unit chords these formulas give
$O_*$ and $U_*$, since the cap axis has scalar product $\sqrt{2/3}$ with each
corner and $1/3$ with each inward conormal. Monotonicity of
$\int x^{-2}\dd\ell$ and $\Delta\le\Delta_*$ also gives $U\le U_*$.
For the triangle $(1,1,q)$, the plane circumradius is $r=1/\sqrt{4-q}$.
For a side of chord \(a\), the distance from the circumcenter to the
chord is \(\sqrt{r^2-a^2/4}\). Dividing by the distance from zero
to the chord gives the scalar product
$\sqrt{4r^2-a^2}/\sqrt{4-a^2}$ of the axis with the inward conormal.
For this unit axis \(z\) we have
\(z\cdot n=\sqrt{1-r^2}\sum_i\lambda_i(n)\). Taking the scalar
product of the vector-area identity with \(z\) and dividing by
\(\sqrt{1-r^2}\) gives \eqref{eq:roof-u}, hence \eqref{eq:roof-trial}.
\end{proof}

\subsection{A balancing triangle and two losses}

In each triangulation of Lemma~\ref{lem:roof} for constant data one,
at most one triangle can have mean \(U/O>B_1\). Its three
corners would have to surround the nearest
point to zero in the Euclidean convex hull of the sampled directions.
We use this observation to find a triangle, then estimate the
contribution from beyond each of its sides.

Call a spherical triangle \(T\subset D\) a \emph{balancing triangle}
if \(q>0\) and the plane of its three corners has equation
\(z\cdot n=c\), with \(|z|=1,\ c>0\) and \(z\cdot n\ge c\) throughout
\(D\). This definition lets us prescribe the corners in
Sections~\ref{sec:diamond} and~\ref{sec:end}.

\begin{lemma}\label{lem:balance}
If \(\eta>B_1\Omega\), then a balancing triangle exists.
For \emph{every} balancing triangle, regardless of \(\eta\), the
corners belong to \(\supp\mu\), the perpendicular foot \(cz\) lies
in the interior of their Euclidean triangle, \(c\ge\sqrt{2/3}\), and
\begin{equation}\label{eq:roof-remainder}
 \eta\le U+B_1(\Omega-O).
\end{equation}
Define
\begin{equation}\label{eq:roof-constants}
 B=\frac{\pi\tan(\pi/6)}{12(1-\cos(\pi/6))},\qquad
 S=\eta-B\Omega,\qquad S_T=U-BO,\qquad
 g(n)=\frac{z\cdot n}{c}-1.
\end{equation}
Then
\begin{align}
 S+(B-B_1)(\Omega-O)&\le S_T,\label{eq:roof-shape-loss}\\
 S+\int_D g\dd\mu&\le S_T.\label{eq:roof-axial-loss}
\end{align}
These are separate bounds on the same surplus. Their losses cannot
be added. In \eqref{eq:roof-axial-loss} the integral of
\(z\cdot n/c-B\) against \(\sigma\) is nonpositive separately on
each of the three regions of \(D\) beyond the sides of \(T\).
\end{lemma}

\begin{proof}
\emph{Finding the triangle.}
For constant data one it suffices to sample \(\supp\mu\) densely.
Indeed its spherical convex hull is \(D\) by Lemma~\ref{lem:roof}.
Every direction in \(D\) is a nonnegative combination of support
directions with coefficient sum at least one, so the support
constraints imply all the others. The sample polygons therefore
exhaust the interior of \(D\), and the same convergence proof applies.

On each triangular cell of the finite majorant, \(F_{1,j}(n)=v\cdot n\)
for some \(v\). Its three unit corner vectors satisfy \(v\cdot n_i=1\),
and every sampled vector satisfies \(v\cdot n\ge1\).
If \(q>0\), the flat triangle of the three vectors is acute. Indeed
its largest squared side is at most one and the other two sum to
more than one. Its circumcenter, the perpendicular foot from zero,
is therefore interior. By the supporting inequality this is also
the nearest point to zero in the Euclidean convex hull of the sample.
Its radial projection lies in the interior of the spherical cell.
Thus at most one cell per triangulation can have \(q>0\).
Different triangulations of a coplanar face may give different cells.

Write \(I_j=\int_{D_j}F_{1,j}\dd\sigma\). If \(\eta>B_1\Omega\),
then \(\lim I_j\ge\eta\). Every cell with \(q\le0\) has
\(U\le B_1 O\) by Lemma~\ref{lem:simplex}. Thus for large \(j\)
there must be an exceptional cell, with
\(U-B_1O\ge I_j-B_1\Omega\) bounded away from zero.
Pass to a convergent subsequence of its three corners.
Boundedness of \(\mathcal J_{B_1}\) keeps \(\Delta\) away from zero,
and the limiting excess is positive, forcing \(q>0\). The plane
inequality passes to every support direction and hence to \(D\).
This gives a balancing triangle.

\emph{Prescribing the triangle.}
For any balancing triangle the same acuteness argument puts \(cz\)
inside the flat triangle. Its distance from zero satisfies the
claimed bound since every convex combination obeys
\[
 \left|\sum_i\ell_i n_i\right|^2
 \ge\frac{1+\sum_i\ell_i^2}{2}\ge\frac23.
\]
Every point of \(D\) on \(z\cdot n=c\) is extreme. Normalizing a
nontrivial convex combination of distinct cap points strictly
increases its \(z\)-coordinate. Hence every such point belongs
to the compact generating set \(\supp\mu\).
Include the three prescribed corners in every sample. They belong
to a common face, since \(z\cdot n/c\) is feasible and equals one
there. All sample vectors on its plane lie on the same circle, so
we can triangulate that face using the prescribed triangle as one
cell. Every other cell now has \(q\le0\), whence
\(I_j\le U+B_1(|D_j|-O)\). Taking the limit proves
\eqref{eq:roof-remainder}, and subtracting \(B\Omega\) gives
\eqref{eq:roof-shape-loss}.

\emph{The axial estimate.}
Linear equilibrium gives the exact identity
\begin{equation}\label{eq:roof-linear-loss}
 S+\int_D g\dd\mu
 =\int_D\left(\frac{z\cdot n}{c}-B\right)\dd\sigma.
\end{equation}
On \(T\), \(z\cdot n/c=\sum_i\lambda_i(n)\), so the integral
there is \(S_T\). For the complement use the
gnomonic plane with pole $z$. The image of $D$ lies in the round disk
of radius $R=\sqrt{1-c^2}/c$, and the image of $T$ is an inscribed
triangle containing zero (Figure~\ref{fig:balance}). The radial density of the integral is
\[
 J(r)=c^{-1}(1+r^2)^{-2}-B(1+r^2)^{-3/2}.
\]
It decreases on $[0,R]$, since $3B\sqrt{1+r^2}\le3B/c<4/c$.
The complement of the triangle in the round disk consists of
three circular segments with disjoint interiors. Take a chord at
distance \(a\) from zero, with coordinate \(x\in[-b,b]\) along it.
The projected disk \(D\) has a nonnegative concave outward height
\(w(x)\), zero at the endpoints. Since \(J\) decreases along each
outward perpendicular, the contribution from this segment is at most
\[
 \int_{-b}^b J\bigl(\sqrt{a^2+x^2}\bigr)w(x)\dd x.
\]
If \(w\equiv0\) there is nothing to prove. Otherwise replace \(w\) by
its even part, which leaves this integral unchanged. On \([0,b)\)
concavity and \(w(b)=0\) make \(w(x)/(1-x/b)\) nondecreasing. The
factor \(J(\sqrt{a^2+x^2})\) decreases. Their covariance under the
probability measure proportional to \((1-x/b)\dd x\) is nonpositive.
Thus the mean of \(J\) with weight \(w\) is at most its mean with
the tent weight \(1-x/b\).

\begin{figure}[htb]
\centering
% figures/balance.tex
% Chart with pole z, rescaled to circumradius 1. The same cap
% w(x) = H (1 - (x/b)^2) is drawn at both scales, b = sqrt(3)/2.
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\pgfmathsetmacro{\halfchord}{sqrt(3)/2}
\pgfmathsetmacro{\rise}{.320}
\pgfmathsetmacro{\third}{\halfchord/3}
\pgfmathsetmacro{\ctrl}{.5+4*\rise/3}
\def\topcap{(-\halfchord,.5) .. controls (-\third,\ctrl)
             and (\third,\ctrl) .. (\halfchord,.5)}
\begin{scope}[shift={(-3.44,0)},scale=1.55]
 \draw[navy!60,dashed] (0,0) circle(1);
 \foreach \rot in {120,240}{
  \begin{scope}[rotate=\rot]
   \path[fill=navy!8] \topcap--cycle;
   \draw[navy,line width=.86pt] \topcap;
  \end{scope}}
 \fill[teal!24] \topcap--cycle;
 \draw[navy,line width=.86pt] \topcap;
 \draw[teal!80!black,fill=navy!3,semithick] (-\halfchord,.5)--(\halfchord,.5)--(0,-1)--cycle;
 \foreach \pt in {30,150,270}{\fill[navy] (\pt:1) circle (.94pt);}
 \fill (0,0) circle (.85pt) node[left] {$z$};
 \node at (.18,.22) {$T$};
 \draw[thin,navy] (-.546,-.224)--(-1.16,-.43) node[left] {$D$};
\end{scope}
\begin{scope}[shift={(2.25,-1.22)},scale=2.98]
 \fill[teal!24] \topcap--cycle;
 \draw[navy,line width=.86pt] \topcap;
 \draw[navy!60,dashed] (30:1) arc[start angle=30,end angle=150,radius=1];
 \draw[teal!80!black,semithick] (-\halfchord,.5) --(\halfchord,.5);
 \draw[thin,navy!66!black] (-\halfchord,.5)--(0,0)--(\halfchord,.5);
 \draw[densely dashed,thin] (0,0)--(0,.5) node[pos=.47,left] {$a$};
 \draw[thin,black!65] (-.047,.5)--(-.047,.453)--(0,.453);
 \fill (0,0) circle (.47pt) node[below=1pt] {$z$};
 \fill[navy] (-\halfchord,.5) circle (.49pt) node[above left] {$-b$}
             (\halfchord,.5) circle (.49pt) node[above right] {$b$};
 \draw[teal!80!black,thin] (0,.50)--(0,.55);
 \node[above left,inner sep=1.7pt] at (-.006,.555) {$x=0$};
 \coordinate (foot) at ({.49*\halfchord},.5);
 \draw[navy!80,densely dotted,semithick] (0,0)--(foot);
 \draw[teal!82!black,thick] (foot)--({.49*\halfchord},{.5+\rise*(1-.49^2)})
       node[pos=.48,left=1pt] {$w(x)$};
 \fill[teal!82!black] (foot) circle(.53pt) node[below right,inner sep=2.2pt] {$x$};
\end{scope}
\end{tikzpicture}\par

\caption{Gnomonic projection with pole \(z\).
The solid curve bounds the projected disk \(D\), which contains \(T\), drawn equilateral
here. The dashed circle passes through the vertices of \(T\).
The detail shows the concave planar height \(w(x)\) above the chord at
distance \(a\) from \(z\). The dotted segment has length
\(\sqrt{a^2+x^2}\).}
\label{fig:balance}
\end{figure}

Put $bc=\sin\beta$. The original chord has length $2bc\le1$, so
$0<\beta\le\pi/6$. Since \(a^2+b^2=R^2\), rescaling \(x=bs\) gives
\(c^2(1+a^2+x^2)=\cos^2\beta+\sin^2\beta\,s^2\).
The tent mean is nonpositive precisely when
\[
 B\ge
 \frac{\int_0^1(1-s)(\cos^2\beta+\sin^2\beta\,s^2)^{-2}\dd s}
 {\int_0^1(1-s)(\cos^2\beta+\sin^2\beta\,s^2)^{-3/2}\dd s}
 =\frac{\beta\tan\beta}{2(1-\cos\beta)}.
\]
The numerator and denominator are respectively
$\beta/(2\sin\beta\cos^3\beta)$ and
$1/[\cos^2\beta(1+\cos\beta)]$. The logarithmic derivative of their
ratio is positive, since $1/\beta-1/\sin\beta+\tan\beta>0$ follows from
\[
 \beta-\sin\beta<\beta(1-\cos\beta)
 <\beta\sin\beta\tan\beta.
\]
The ratio therefore reaches its maximum $B$ at $\beta=\pi/6$.
Each outside segment has nonpositive integral, proving
\eqref{eq:roof-axial-loss}.
\end{proof}

\subsection{Marked directions and transverse pressure}

To use symmetry of the stress, we need bounds on the pressure that
one vertex can return to one or two specified mates.

\begin{lemma}\label{lem:marks}
For distinct marked directions $m_1,m_2\in D$, put
$w_i=\mu(\{m_i\})$. Then
\begin{equation}\label{eq:roof-marks}
 w_1\le C_1\Omega,\qquad
 w_1+w_2\le C_2\Omega,\qquad
 \eta-w_1-w_2\ge\frac{\Omega}{3},
\end{equation}
where
\[
 C_1=1-\frac{\pi}{3\sqrt3}<.39541,\qquad
 C_2=\frac{2U_*}{3O_*}<.775491.
\]
The last inequality also holds with only one marked direction.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:roof} first to the indicator of \(\{m_1\}\),
then to that of \(\{m_1,m_2\}\). On a sampled triangle with one
marked corner, follow a polar ray from that corner to the opposite
side, a distance \(\alpha\le\pi/3\). Along it the finite interpolant is
$\sin(\alpha-\theta)/\sin\alpha$. Its mean against the spherical
area element $\sin\theta\dd\theta$ is
\[
 \frac{\sin\alpha-\alpha\cos\alpha}
 {2\sin\alpha(1-\cos\alpha)}
 =r(\alpha)\le C_1
\]
by \eqref{eq:one-endpoint}.

For a triangle with two marked corners, use the simplex coordinates
of Lemma~\ref{lem:simplex}, with the unmarked corner third. Set
\(v=1-x\le1/3\). Dividing by \(\Delta\), we need to show that
the following function has nonpositive integral over \(\mathcal L\).
\[
 (1-\ell_3)(1-v)^{-2}-C_2(1-v)^{-3/2}.
\]
The integral vanishes by symmetry when all three chords have length one.
After integration, all nonconstant
coefficients of the series in the squared chords are positive. To see
this, let $a_k=(3/2)_k/k!$. Each monomial
$\prod_i\ell_i^{b_i}$ in $v^k$ has $\sum_i b_i=2k$ and $b_3\le k$.
Its weighted mean of $\ell_3$ is $(b_3+1)/(2k+3)$, by the simplex
integral. Thus the multiplier
\((k+1)(1-\ell_3)-C_2a_k\) of \(v^k\), for \(k\ge1\), has mean
under each such monomial at least
\[
 \frac{(k+1)(k+2)}{2k+3}-C_2a_k>0.
\]
The ratio of the first term to $a_k$ starts at $4/5>C_2$ and has
consecutive ratio $(2k+6)/(2k+5)>1$. Uniform convergence follows
from $v\le1/3$, so increasing the chords to one proves the bound.
Triangles with one or no marked corner already satisfy it. Pass to
the finite-majorant limit to obtain the first two inequalities.

Choose a unit vector $u$ orthogonal to the marks. Divide each of
$(u\cdot n)_+$ and $(-u\cdot n)_+$ by its maximum on $D$, omitting
an identically zero term. Their sum is at most one and vanishes at
the marks. On either side of $u^\perp$, contract the spherical
convex region toward a maximizer, retaining fraction $1-t$ of each
geodesic distance. Nonnegative linear height is concave along these
geodesics, so the contracted region has normalized height at least
$t$. In polar coordinates its area factor is
\[
 (1-t)\frac{\sin((1-t)r)}{\sin r}\ge(1-t)^2.
\]
Integrating level sets for $0\le t\le1$ proves that the normalized
height has integral at least one third of that side's area.
Apply \eqref{eq:roof-order} to the two positive-part tests and add.
The same choice of $u$ can be made for a single mark.
\end{proof}

The next estimate forces excess pressure to have a component in
every transverse direction. The discrepancy \(E\) below is the
excess of the pressure moment over the area moment on either side
of \(u^\perp\). The two excesses agree by equality for linear functions.
In \eqref{eq:triangle-full} we take \(u\) perpendicular to the unit
triangle of high vertices and use \(c_0=C_1/B\).

\begin{lemma}\label{lem:mixed}
For a unit vector $u$, set
\[
 \Sigma=\int_D|u\cdot n|\dd\mu,\qquad
 I=\int_D|u\cdot n|\dd\sigma,\qquad E=(\Sigma-I)/2\ge0.
\]
For $0\le c_0\le2-\sqrt{8/3}$,
\begin{equation}\label{eq:roof-mixed}
 \Sigma-c_0E\ge K_*(\eta-B_1\Omega),\qquad
 K_*=\frac{\pi/18}{U_*-B_1O_*}>5.3993.
\end{equation}
More precisely, every spherical triangle of the preceding type satisfies
\begin{equation}\label{eq:roof-mixed-triangle}
 (1-c_0/2)\sum_i|u\cdot n_i|\int_T\lambda_i\dd\sigma
 +\frac{c_0}{2}\int_T|u\cdot n|\dd\sigma
 \ge K_*(U-B_1O).
\end{equation}
The constant $K_*$ is sharp, including for $c_0=0$.
\end{lemma}

\begin{proof}
When $q\le0$, the right side of \eqref{eq:roof-mixed-triangle} is
nonpositive. For $q>0$, convexity from Lemma~\ref{lem:simplex} gives
\begin{equation}\label{eq:roof-mixed-excess}
 \mathcal J_{B_1}(t)\le\mathcal J_{B_1}(1,1,q)
 \le\frac{q(U_*-B_1O_*)}{\Delta_*}.
\end{equation}
Put $M_i=\int_{\mathcal L}\ell_i x^{-2}\dd\ell$ and
$M_*=U_*/(3\Delta_*)>.302$. On the unit cube,
\[
 0\le\partial_{t_{jk}}M_i
 =2\int_{\mathcal L}\ell_i\ell_j\ell_kx^{-3}\dd\ell
 \le\frac{27}{4}\frac1{60}=.1125.
\]
Here the simplex monomial integral is $1/60$ for a repeated label
and $1/120$ for three distinct labels. Since the chord deficits
sum to $1-q$,
\begin{equation}\label{eq:roof-mixed-moments}
 M_i\ge M_*-.1125(1-q)\ge\frac{M_*}{2}(1+q)\ge M_*\sqrt q.
\end{equation}

Write $z_i=u\cdot n_i$, and let $a\ge b$ be the sums of their
positive and negative magnitudes, reversing $u$ if necessary.
The left side of \eqref{eq:roof-mixed-triangle}, divided by
$\Delta$, is at least
\begin{align*}
 &(1-c_0/2)\sum_iM_i|z_i|
 +\frac{c_0}{2}\left|\sum_iM_iz_i\right|\\
 &\hspace{25mm}\ge(\min_iM_i)[a+(1-c_0)b].
\end{align*}
For the second inequality replace the absolute signed sum by the
signed sum itself. The two groups then have coefficients one and
$1-c_0\ge0$. No ordering of their weighted sums is needed.

Let $v_i=n_j\times n_k$ for cyclic triples, and $R=\sqrt3/2$.
The dual-basis identity gives
$\left|\sum_i z_iv_i\right|=\Delta$. Also $|v_i|\le R$ and,
for distinct labels,
\[
 -v_i\cdot v_j=n_i\cdot n_j-(n_i\cdot n_k)(n_j\cdot n_k)
 \le1-q/2-1/4=R^2(1-2q/3),
\]
since every squared chord is at least \(q\). Write
\(\sum z_i v_i=V_+-V_-\), grouping terms by the sign of \(z_i\).
Then \(|V_+|\le Ra\), \(|V_-|\le Rb\), and the last bound gives
\(-V_+\cdot V_-\le R^2(1-2q/3)ab\). Hence
\begin{equation}\label{eq:roof-dual}
 \Delta\le R\sqrt{(a+b)^2-4qab/3}
 \le R\sqrt{(3-q)/2}\,[a+(\sqrt{8/3}-1)b].
\end{equation}
For the last inequality the square root is convex in $b\in[0,a]$.
At \(b=0\) the affine bound is at least as large, since \(q\le1\).
At \(b=a\) there is equality. Since $1-c_0\ge\sqrt{8/3}-1$, combine
\eqref{eq:roof-dual}, \eqref{eq:roof-mixed-moments} and
$\Delta\ge\Delta_*\sqrt{q(3-q)/2}$ to bound the left side of
\eqref{eq:roof-mixed-triangle}, divided by $\Delta$, from below by
\[
 \frac{qM_*\Delta_*}{R}
 =\frac{q(\pi/18)}{\Delta_*}
 \ge K_*\mathcal J_{B_1}(t).
\]
This proves \eqref{eq:roof-mixed-triangle}.

Apply Lemma~\ref{lem:roof} with the continuous data
\(b(n)=1-(1-c_0/2)|u\cdot n|/K_*\in[0,1]\).
On each triangle of \(D_j\), \eqref{eq:roof-mixed-triangle} gives
\[
 \int_T F_{b,j}\dd\sigma
 =\int_T \sum_i b(n_i)\lambda_i\,\dd\sigma\le B_1O+\frac{c_0}{2K_*}
 \int_T|u\cdot n|\dd\sigma .
\]
Sum over \(D_j\), pass to the limit in the area integrals, and use
\eqref{eq:roof-majorant} on the left. After rearrangement this gives
$(1-c_0/2)\Sigma+c_0I/2\ge K_*(\eta-B_1\Omega)$, which is
\eqref{eq:roof-mixed}. Nonnegativity of $E$ follows directly from
\eqref{eq:roof-order}. For sharpness, take the regular three-ray
triangle, mass $U_*/3$ at each corner, and $u$ perpendicular to two
corner rays. Sublinearity and conic interpolation prove the required
order since \(\int_T\lambda_i\dd\sigma=U_*/3\). The remaining ray has
absolute height \(\Delta_*/R\), and all heights have one sign, so
\(\Sigma=I=\pi/18\) and \(E=0\).
\end{proof}

\subsection{The surplus profile}

Write \(S_p=\eta_p-B\Omega_p\). A vertex is \emph{high} if \(S_p>0\).
Let \(H\) denote the set of high vertices. The preceding triangle comparison
gives both an individual ceiling and a quantitative area cost for
positive surplus. We call a vertex with \(S_p\le0\) \emph{low}.

\begin{lemma}\label{lem:profile}
Every vertex satisfies, for $B_1\le B'\le4/3$,
\begin{equation}\label{eq:roof-ceiling}
 \eta-B'\Omega\le\max\{0,U_*-B'O_*\}.
\end{equation}
Put \(q_0=.67^2=.4489\) and \(S_*=U_*-BO_*<.01932\). At a high vertex,
every balancing triangle as in Lemma~\ref{lem:balance} satisfies
\begin{equation}\label{eq:roof-affine}
 q>q_0,\qquad
 S\le S_T\le S_*\frac{q-q_0}{1-q_0},\qquad
 \Omega\ge O\ge o(q)>.38088+8.81S_T.
\end{equation}
For \(q>q_0\) we also have
\begin{equation}\label{eq:roof-profile}
 S_T\le E_{\rm det}(q)\max\{0,\mathcal J_B(1,1,q)\},
\end{equation}
whose right side is nondecreasing in \(q\).
\end{lemma}

\begin{proof}
If the left side of \eqref{eq:roof-ceiling} is positive,
Lemma~\ref{lem:balance} bounds it by $U-B'O>0$ for a balancing
triangle. Monotonicity of $\mathcal J_{B'}$ and
$\Delta\le\Delta_*$ now prove \eqref{eq:roof-ceiling}.
The determinant upper bound is used only after the triangle excess
has been shown positive.

The explicit formulas in Lemma~\ref{lem:simplex} give
\begin{align*}
 1.12819856&<B<1.12819857,&
 .01931529&<S_*<.01931530,\\
 .3808852&<o(q_0)<.3808854,&
 \frac{u(q_0)}{o(q_0)}&<1.12806<B.
\end{align*}
Thus \(\mathcal J_B(1,1,q_0)<0\). At a high vertex any balancing
triangle has \(S_T\ge S>0\) by \eqref{eq:roof-shape-loss}. Hence
\(\mathcal J_B(1,1,q)\ge S_T/\Delta>0\), forcing \(q>q_0\).
Convex interpolation between $q_0$ and one, followed by
$\Delta\le\Delta_*$, proves the bound for $S_T$. Furthermore,
\[
 o'(q)=\frac{2-q}{(4-q)\sqrt{q(3-q)}}>0,
\]
and its logarithmic derivative is
$-1/(2-q)+1/(4-q)-(3-2q)/(2q(3-q))<0$.
Hence $o$ is concave. Its chord from $q_0$ to one gives
\[
 o(q)\ge o(q_0)
 +\frac{O_*-o(q_0)}{S_*}S_T
 >.38088+8.81S_T,
\]
using $O_*>.55128$ and the displayed enclosures. This proves
\eqref{eq:roof-affine}. For \eqref{eq:roof-profile} use
\eqref{eq:roof-trial} and the upper determinant bound in
\eqref{eq:roof-determinants}. Both nonnegative factors are nondecreasing.
\end{proof}

% sections/high.tex
\section{The high vertices}\label{sec:high}

We return to the global minimizer and write \(T=2\pi-A\) for the
total pressure. The constant \(B\) was chosen to control the
integral beyond each side of a balancing triangle. It is small
enough that even two optimal triangles cannot account for the
total surplus \(T-BA\). We will also see that five high vertices
would force two large triangles of mates too close together.

\subsection{How much pressure must be concentrated?}

\begin{lemma}\label{lem:count}
The high set \(H=\{p:\eta_p>B\Omega_p\}\) is finite and has at least
three members. Write \(s=\sum_{i\in H}S_i\), \(x=\sum_{i\in H}\Omega_i\).
On \(\Gamma\setminus H\), the measure \(B\nu-\eta\) is nonnegative,
and
\begin{align}
 s&=T-BA+(B\nu-\eta)(\Gamma\setminus H),\label{eq:total-surplus}\\
 T-BA&>.03880+(1+B)(A_M-A),\qquad
 x>.38088|H|+8.81s.\label{eq:count}
\end{align}
The contribution of the speed component to the exterior deficit
in \eqref{eq:total-surplus} is at least \(.0041 \Pi\). Moreover
\(\Lambda(H,H)>.077\). Every high vertex has
a balancing triangle with \(q>.67^2\), and at least one has
\(q>.82^2\). If \(|H|\le4\), at least two have \(q>.82^2\).
\end{lemma}

\begin{proof}
Each high vertex uses more than \(.38088\) units of opposite area
by \eqref{eq:roof-affine}. Since \(\nu(\Gamma)=A\), there are only
finitely many. Off \(H\) each remaining vertex has nonpositive surplus,
and on nonvertices \(\eta\le B_e\nu\) by Lemma~\ref{lem:creases}.
In particular
\[
 B\nu^{\mathrm s}-\eta^{\mathrm s}\ge
 (B/B_e-1)\eta^{\mathrm s}\ge .0041\eta^{\mathrm s}.
\]
Splitting \(\eta-B\nu\) over \(H\) and its complement gives
\eqref{eq:total-surplus}. With \(a=A_M-A\ge0\) we have
\(T-BA=T_M-BA_M+(1+B)a\), where \(T_M-BA_M>.0388055\)
(Appendix~\ref{app:rounding}). In particular \(s>.03880\),
whereas two vertices contribute less than \(2(.01932)=.03864\).
Thus \(|H|\ge3\). Summing \eqref{eq:roof-affine} on \(H\) now gives
the bound on \(x\) in \eqref{eq:count}.

Some of this pressure passes between high vertices. By symmetry,
\[
 \Lambda(H,H)=2\eta(H)-T+\Lambda(H^c,H^c)
 \ge 2(Bx+s)-T>.077 .
\]
Here we used \eqref{eq:count}, \(|H|\ge3\) and \(T=T_M+a\).
The coefficient of \(a\) in the lower bound is
\(2(8.81B+1)(1+B)-1>0\).

The side length \(.67\) comes from the cutoff \(q_0\).
We choose \(.82\) so that a triangle with \(q\le.82^2\)
can account for neither the average pressure ratio nor the
surplus required of a second vertex when \(|H|\le4\). Indeed,
\[
 \frac{u(.82^2)}{o(.82^2)}<1.14135<1.1414<\frac{T_M}{A_M},
 \qquad E_{\rm det}(.82^2)\mathcal J_B(1,1,.82^2)<.00628 ,
\]
by \eqref{eq:roof-u}, \eqref{eq:roof-trial} and \eqref{eq:roof-profile}.
Since \(T/A\ge T_M/A_M\) and \(B_e<1.1414\), some vertex has
pressure ratio above \(1.1414\). By \eqref{eq:roof-remainder}
each balancing triangle there satisfies \(U-1.1414\,O>0\).
But \(\mathcal J_{1.1414}(1,1,.82^2)<0\), so monotonicity and
\eqref{eq:roof-trial} force \(q>.82^2\). If \(|H|\le4\),
the second largest surplus is greater than
\((.03880-.01932)/3>.00649\). The bound \eqref{eq:roof-profile} for \(S_T\ge S_i\)
then gives the same conclusion for two vertices.
\end{proof}

\subsection{The cost of a common arc}

Fix a finite set \(P\) of vertices and \(J\subset P\).
We want to bound the pressure \(\Lambda(J,P^c)=\Lambda(P^c,J)\)
returning to \(J\) from outside \(P\). An exterior
vertex with one mate in \(J\) contributes at most \(C_1\) times its
opposite area. A crease point can have two mates in \(J\), in which
case we have to count the second return as well.

\begin{lemma}\label{lem:returns}
Suppose each vertex outside \(P\) has at most one mate in \(J\).
Let \(M_J\) denote the total pressure at crease points with both
endpoint mates in \(J\). Then
\begin{equation}\label{eq:returns}
 \Lambda(J,P^c)
 \le C_1\Big(A-\sum_{i\in P}\Omega_i\Big)
 +\Big(\frac12-\frac{C_1}{B_e}\Big)\Pi+\frac{M_J}{2}.
\end{equation}
For each pair of backers, the corresponding part of \(M_J\) is
less than \(.129\).
\end{lemma}

\begin{proof}
Count from \(P^c\) towards \(J\). Smooth sites send no pressure
to vertices. By Lemma~\ref{lem:marks}, each exterior vertex returns
at most \(C_1\) times its opposite area. Partition the creases by
their endpoint mates in \(J\). For one such mate, \eqref{eq:stress-fixed}
allows \(C_1\) times the remainder area plus half the speed pressure.
For two, \eqref{eq:stress-two-fixed} gives zero remainder and the
entire speed pressure, accounting for the additional \(M_J/2\).
The speed component itself uses at least \(\Pi/B_e\) of the
exterior area, giving \eqref{eq:returns}.

For a fixed pair there is at most one common arc by
Lemma~\ref{lem:arc}. Isolated common mates and endpoints carry
zero mass if they are creases.

For backers at distance \(2c\), put \(R=\sqrt{1-c^2}\) and
\(\theta=2\arcsin c\). The angle between their two directions at a
common mate is \(\theta\). By \eqref{eq:stress-two-fixed}, the total
pressure on an open arc of angle \(\gamma\) is
\begin{equation}\label{eq:common-mass}
 M=2\psi(\theta)R\gamma
   =\frac{\theta-\sin\theta}{2R}\gamma
   \le .1046\gamma<.129 .
\end{equation}
Use \(\theta\le\pi/3\), \(R\ge\sqrt3/2\) and \(\gamma\le\theta_0\).
\end{proof}

By a \emph{full arc} we mean the entire arc of common mates
of a given pair of backers.

The last term in \eqref{eq:returns} favors a common arc. But the
directions of the arc at a high backer trace a small circle, whereas
its balancing triangle has great-circle sides. The discrepancy forces
both an extra area and a loss of pressure.

\begin{lemma}\label{lem:arcloss}
Suppose an arc as in \eqref{eq:common-mass} has a high backer \(p\).
Fix any balancing triangle \(T\) at \(p\).
The arc contributes at least
\begin{equation}\label{eq:cubic}
 \frac{M}{2}\frac{(1-1.225c)\gamma^2}{12}
 \ \ge\ 1.435 M^3
\end{equation}
to \(S_T-S_p\), and at least
\begin{equation}\label{eq:extra-area}
 L(c,\gamma)=2\arctan(c\tan(\gamma/2))-c\gamma
\end{equation}
to \(\Omega_p-O\). For \(c=1/2\) one has
\(L(1/2,\gamma)\ge\gamma^3/32\). Both estimates hold for the same \(T\). In particular, summing
over distinct full arcs backed by \(p\), we have
\[
 S_T\ge S_p+1.435\sum M^3,\qquad
 \Omega_p\ge o(q)+\sum L(c,\gamma)
 >.38088+8.81S_T+\sum L(c,\gamma).
\]
The other backers need not be high.
\end{lemma}

\begin{proof}
\emph{Pressure on the arc.}
Let \(a\) be the unit vector from \(p\) to the other backer.
The disk \(D_p\) lies in \(a\cdot n\ge c\), by testing each mate
against that backer. The directions of the arc have the form
\(n(\phi)=ca+R(u\cos\phi+v\sin\phi)\), \(0\le\phi\le\gamma\), in an
orthonormal frame. Write the balancing plane as \(z\cdot n=c_p\)
and \(g(n)=z\cdot n/c_p-1\). On the arc,
\[
 (g\circ n)''=-1-g\circ n+c\,z\cdot a/c_p\le-(1-1.225c)
\]
since \(c_p\ge\sqrt{2/3}\). Its endpoint values are nonnegative.
Subtracting \((1-1.225c)\phi(\gamma-\phi)/2\) leaves a
concave function with nonnegative endpoint values. Thus \(g>0\)
on the open arc and its mean there is at least
\((1-1.225c)\gamma^2/12\). The pressure returning to \(p\) on the open arc is
uniform in \(\phi\) and has mass \(M/2\). This gives the first bound
in \eqref{eq:cubic} by \eqref{eq:roof-axial-loss}. For the second,
\(c\le1/2\) and \(M\le .1046\gamma\) by \eqref{eq:common-mass}, so
the coefficient of \(M^3\) is at least \(.3875/(24\cdot .1046^2)>1.435\).

\emph{Area beyond the chord.}
Project centrally with pole \(a\). The cap \(a\cdot n\ge c\)
becomes a round disk containing the projected \(D_p\).
The entire part of this round disk on the arc side of the chord
is the convex hull of the arc. Thus it lies in the projected
\(D_p\). Apart from the endpoints, every direction in this segment
has \(g>0\). We proved this on the open arc, and normalizing any
nontrivial convex combination of distinct arc directions strictly
increases its \(z\)-coordinate above \(c_p\).
Every corner of \(T\) has \(g=0\) and lies in the round disk.
Hence all three corners lie on the opposite side of the chord,
with equality possible only at its ends. The segment therefore
adds its whole area to that of \(T\).

The spherical segment area is the sector
\((1-c)\gamma\) less the spherical triangle at \(a\). The latter has
area \(\gamma-2\arctan(c\tan(\gamma/2))\), by the spherical cosine
law and excess formula. This gives \eqref{eq:extra-area}.
For \(c=1/2\), put \(t=\gamma/2\). Then
\[
 \partial_\gamma L(1/2,\gamma)
 =\frac{3\sin^2 t}{8(1-\tfrac34\sin^2 t)}\ge\frac{3\gamma^2}{32},
\]
since \(\sin^2t\ge t^2(1-t^2/3)\) and
\((1-t^2/3)(1+3t^2/4)\ge1\) for \(0\le t<\pi/4\).
Integrating from zero gives the cubic area bound.

\emph{Adding the estimates.}
Each direction of a full arc is extreme in \(D_p\), by its enclosing
cap \(a\cdot n\ge c\). Two distinct full arcs cannot share an interior
point, since that point would have more than two nonsmooth mates
(Lemma~\ref{lem:arc}). Thus the pressure integrals add over the
open arcs. In a single gnomonic chart for \(D_p\) these arcs lie
on the boundary of a convex disk and their endpoints do not alternate.
Their convex hulls therefore have disjoint interiors, so the areas
also add. The summed pressure bound uses only
\eqref{eq:roof-axial-loss}. The area bound uses the segments outside
\(T\) together with \eqref{eq:roof-affine} on \(T\) itself.
\end{proof}

% sections/separation.tex
\subsection{Separation of vertices with large contact triangles}
\label{sec:separation}

To separate two sites, choose a random mate at each, independently.
The expected squared distance between the mates is the sum of their
variances and the squared distance between their means. It cannot
exceed one. For sites too close together, we will choose the two
distributions so that this bound fails.

For \(0<b\le1\), say that a site \(p\) admits a \(b\)-triple if it has three unit mates
\(y_1,y_2,y_3\) satisfying
\[
 \sum_{i<j}|y_i-y_j|^2\ge 2+b^2.
\]
Thus \(b\) is the square root of a lower bound on the triangle parameter
\(q=\sum_{i<j}|y_i-y_j|^2-2\) used in
Lemma~\ref{lem:profile}. In particular the three corners \(n_i\)
of a balancing triangle at \(p\) give the mates \(y_i=p+n_i\),
with exactly the same squared sides.

\begin{lemma}[Separation]\label{lem:separate}
In a set of diameter at most one in \(\R^3\), two distinct sites admitting
\(b_1\)- and \(b_2\)-triples have distance greater than \(d_0\) in each
row of the following table.
\begin{equation}\label{eq:separation-table}
\begin{array}{ccccc}\toprule
b_1&b_2&d_0&R_1&R_2\\ \midrule
.67&.67&.74&.905&.905\\
.82&.67&.85&.958&.854\\
1&.67&.90&.9815&.8287\\ \bottomrule
\end{array}
\end{equation}
For the two sites \(p,p'\), the entries \(R_1,R_2\) are strict
lower bounds on \(F_p(.9),F_{p'}(.9)\), defined below, under the
trial assumption \(|p-p'|\le d_0\).
For our minimizer, \(3\le |H|\le4\). Each of two high vertices
is at distance greater than \(.85\) from every other high vertex.
More generally, writing \(z_i=S_i/.01932\) for \(i\in H\), we have
\begin{equation}\label{eq:separation-mark}
 |i-j|>.74+.16\min(1,z_i+z_j),\qquad
 1-|i-j|^2\le .19+.29(1-z_i-z_j)_+ \quad(i\ne j\text{ in }H).
\end{equation}
If \(|H|=3\), all three distances exceed \(.90\).
\end{lemma}

The closer a surplus is to its maximum, the more nearly regular its
triangle must be. The interpolation in \eqref{eq:separation-mark}
turns this fact into a bound on the sum of two distance deficits
in Section~\ref{sec:pendant}.

\begin{proof}
\emph{The variance bound.}
Fix the two sites \(p,p'\) and a mate triple at each.
Put \(d=|p-p'|>0\) and \(a=(p-p')/d\). Here we use the outward
vectors \(m_i=p-y_i\), so \(|m_i-da|=|p'-y_i|\le1\) gives
\(a\cdot m_i\ge d/2\). For a scalar \(g>0\) put
\[
 F_p(g)=\max_{\substack{\lambda_i\ge0\\\sum_i\lambda_i=1}}
 \left\{2g\left(a\cdot\bar m-\frac d2\right)
                   +1-|\bar m|^2\right\},
 \qquad \bar m=\sum_i\lambda_i m_i,
\]
and define \(F_{p'}(g)\) using its own mates and the direction \(-a\).
For a random mate \(Y\) with probabilities \(\lambda_i\), the two
terms measure its mean displacement past the bisecting plane,
scaled by \(2g\), and its variance. Choose the maximizing mixtures
and draw \(Y,Z\) independently. Put \(v=\mathbb EZ-\mathbb EY\).
Since \(\mathbb E|Z-Y|^2\le1\), completing the square gives
\begin{align}
 F_p(g)+F_{p'}(g)
 &=2g\,a\cdot v+\operatorname{Var}Y+\operatorname{Var}Z \notag\\
 &\le 1+2g\,a\cdot v-|v|^2
 \le 1+g^2.                                      \label{eq:separation-variance}
\end{align}

\emph{Signed coordinates.}
Suppose \(0<d\le d_0<1\). To bound \(F_p(g)\) from below we will
take the positive coordinates of \(a\) in the basis of the three
\(m_i\) and normalize them to probabilities. First we verify that
this is possible. A mate triangle with squared side sum greater
than two is acute, since the two smaller squared sides sum to more
than one and the largest is at most one.  Its circumradius is at
most \(1/\sqrt3\), by the sine law at its largest angle.  Consequently the
perpendicular foot from the origin to the plane of the \(m_i\) is an
interior point of their triangle at positive distance from the origin.
In particular the \(m_i\) are linearly independent.

The vector \(a\) is outside their positive cone.  Indeed, if
\(a=\sum_i\alpha_i m_i\) with \(\alpha_i\ge0\), then
\(\sum_i\alpha_i\ge1\).  Summing the unit-ball inequalities at \(y_i\)
would give, for every site \(y\),
\[
 a\cdot(y-p)\le-\frac12|y-p|^2,\qquad
 |p'-y|^2\le(1-d)|p-y|^2+d^2\le1-d+d^2<1,
\]
contradicting the existence of a unit mate at \(p'\).
There is also a positive coordinate, since \(a\cdot m_i>0\).
With \(\xi_i^\pm=\max(\pm\xi_i,0)\), normalize the signed coordinates to obtain
\[
 \sum_i\xi_i m_i=L a,\qquad L>0,\qquad
 \sum_i\xi_i^+=1,\qquad t:=\sum_i\xi_i^-<1.
\]
For the last inequality, write the perpendicular foot as \(c z\), with
\(|z|=1\), \(c>0\).  Its positive convex representation implies
\(a\cdot z>0\), and projection of the displayed identity onto \(z\)
gives \(c(1-t)=L\,a\cdot z>0\).
Test \(F_p\) with \(\lambda_i=\xi_i^+\).
The variance is \(\sum_{i<j}\lambda_i\lambda_j|m_i-m_j|^2\).
Since \(a\cdot\bar m=L+a\cdot\sum_i\xi_i^-m_i\ge L+td/2\)
and \(d(1-t)\le d_0(1-t)\), we obtain
\begin{equation}\label{eq:separation-signed}
 F_p(g)\ge
 2gL-gd_0(1-t)
       +\sum_{i<j}\xi_i^+\xi_j^+|m_i-m_j|^2.
\end{equation}

Write \(\tau_{ij}=|m_i-m_j|^2\). With the actual signed coordinates
\(\xi_i\) fixed, denote the right side of \eqref{eq:separation-signed}
by \(D_\xi(\tau,d_0)\), where \(\tau=(\tau_{12},\tau_{23},\tau_{31})\)
and
\[
 L^2=(1-t)^2-\sum_{i<j}\xi_i\xi_j \tau_{ij}.
\]
Thus \(D_\xi\) is concave in the squared sides and affine in
\(d_0\). For a \(b\)-triple the deficits \(1-\tau_{ij}\) are nonnegative
and sum to at most \(1-b^2\). It suffices to bound \(D_\xi\) at the
vertices of this simplex, namely the regular triangle and the three
permutations of \((1,1,b^2)\). Their Gram matrices are positive
definite, so \(L\) is well defined throughout the simplex.
We vary only the squared sides in the formula for \(D_\xi\).
The trial triangles need not occur in the given set.

\emph{The scalar bounds.}
Set \(g=.9\). For each pair \((b,R)=(b_i,R_i)\) in a row we
need \(D_\xi(\tau,d_0)>R\). We treat the two possible sign patterns.

If just one coordinate is positive, the variance term vanishes.
Shortening a side between opposite signs decreases \(L\), while
shortening a side between two negative signs increases it.
Thus we can take \(\xi_1=1\) and shorten the side \(12\), relabelling
if necessary. Allow a zero coordinate among the other two.
Minimizing over their magnitudes gives
\(D_\xi(\tau,d_0)\ge gL_1(b,d_0)\), where
\begin{equation}\label{eq:separation-one}
 L_1(b,d_0)=\frac b3
 \left(2\sqrt{(3-b^2)(3-d_0^2)}-bd_0\right).
\end{equation}
Indeed, put \(w=(\xi_2^-,\xi_3^-)^T\), \(\mathbf1=(1,1)^T\) and
\[
 G=\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix},\qquad
 v=\begin{pmatrix}1-b^2/2\\1/2\end{pmatrix}.
\]
After division by \(g\) we minimize
\(2\sqrt{1-2v^Tw+w^TGw}+d_0(\mathbf1^Tw-1)\).
Allowing all \(w\in\R^2\) can only lower the minimum.
Complete the square around \(G^{-1}v\). At fixed
\(r=\|w-G^{-1}v\|_G\), the least value of
\(\mathbf1^T(w-G^{-1}v)\) is \(-r\sqrt{\mathbf1^TG^{-1}\mathbf1}\).
Minimizing over \(r\ge0\) now gives
\[
 \sqrt{(1-v^TG^{-1}v)(4-d_0^2\mathbf1^TG^{-1}\mathbf1)}
       +d_0(\mathbf1^TG^{-1}v-1),
\]
which gives \eqref{eq:separation-one} since
\(1-v^TG^{-1}v=b^2(3-b^2)/3\),
\(\mathbf1^TG^{-1}v=1-b^2/3\) and
\(\mathbf1^TG^{-1}\mathbf1=4/3\).

If two coordinates are positive, denote their weights by \(x,1-x\).
Put \(U=xm_1+(1-x)m_2\), \(V=1-|U|^2\) and \(c=U\cdot m_3\).
Now \(L^2=1-V-c^2+(t-c)^2\). Minimizing over all real \(t\) gives
\begin{equation}\label{eq:separation-two}
 D_\xi(\tau,d_0)\ge V+g\left[
      \sqrt{(4-d_0^2)(1-V-c^2)}-d_0(1-c)\right].
\end{equation}
For a regular triangle or a shortening between the two positive
coordinates, \(c=1/2\)
and \(0\le V\le1/4\).  Concavity reduces this case to
\[
 M(d_0):=\min_{V\in\{0,1/4\}}
 \left\{V+g\sqrt{(4-d_0^2)(3/4-V)}-\frac{gd_0}{2}\right\}.
\]
Otherwise put \(\delta_b=1-b^2\). After relabelling,
\(V=x(1-x)\) and \(c=(1+\delta_bx)/2\).
To prove the strict lower bound \(R\), it suffices to show that
\(g\sqrt{(4-d_0^2)(1-V-c^2)}\) exceeds \(R-V+gd_0(1-c)\).
The difference of their squares is
\begin{align*}
 P(x)={}&k\left[\frac34-(1+\delta_b/2)x
                         +(1-\delta_b^2/4)x^2\right]
                   -(r_0-r_1x+x^2)^2\\
       ={}&x(1-x)(x-v_0)^2+A_2x^2+A_1x+A_0,
\end{align*}
where
\[
 \begin{gathered}
 k=g^2(4-d_0^2),\quad r_0=R+gd_0/2,\quad
 r_1=1+gd_0\delta_b/2,\quad v_0=r_1-\tfrac12,\\
 A_2=k(1-\delta_b^2/4)-r_1^2-2r_0+2v_0+v_0^2,\\
 A_1=-k(1+\delta_b/2)+2r_0r_1-v_0^2,\qquad A_0=3k/4-r_0^2.
 \end{gathered}
\]
If \(A_0>0\) and \(4A_2A_0-A_1^2>0\), this polynomial is positive on
\([0,1]\).  It follows that the radical exceeds the absolute value of
the compared expression, so squaring introduces no sign assumption.

For the first two rows of \eqref{eq:separation-table}, substitute
both entries \((b_i,d_0,R_i)\) of each row. In each test
\[
 gL_1-R_i>.0005,\qquad M(d_0)>.97,\qquad
 A_0>.15,\qquad 4A_2A_0-A_1^2>.0007.
\]
In the third row \(M(.90)>.9816\). At \(b=1\) only the cases
\(gL_1>.9857\) and \(c=1/2\) occur. At \(b=.67\) we obtain
\[
 gL_1-.8287>.0002,\qquad A_0>.4159,\qquad
 4A_2A_0-A_1^2>.0133 .
\]
These follow by rational substitution, squaring positive quantities
in the bounds for \(gL_1\) and \(M\).
Thus \(D_\xi(\tau,d_0)>R_i\) at every trial triangle for site \(i\).
By concavity \(F_p(.9)>R_1\) and \(F_{p'}(.9)>R_2\). Their sum
therefore exceeds \(R_1+R_2\ge1.81=1+g^2\), contradicting
\eqref{eq:separation-variance} even in the first row, where
\(R_1+R_2=1.81\).

\emph{The number of high vertices.}
By Lemma~\ref{lem:count}, at least three vertices are high. All
admit \(.67\)-triples, and one admits an \(.82\)-triple. Thus all
are separated by more than \(.74\), and one is separated from the
others by more than \(.85\). If there were five or more, choose
five including that one.
An affine dependence gives two convex combinations on disjoint
groups with the same mean. Strict convexity of the unit ball about
a mate makes each site extreme, so each group has at least two
members. Assign any unused site weight zero to obtain groups of
sizes two and three.

Let \(u\) be the coefficient of the \(.82\)-site, in a group of size
\(j\in\{2,3\}\). For independent draws from the two groups the
expected squared distance is strictly greater than
\(.74^2+\delta u\), where \(\delta=.85^2-.74^2\).
But the means coincide, so the same expectation is the sum of
the variances. For weights \(w_i\) on one group the variance is at
most \(\sum_{i<k}w_iw_k=(1-\sum_i w_i^2)/2\). Thus the sum is at most
\[
 \frac7{12}-\frac{j}{2(j-1)}(u-1/j)^2,
\]
by Cauchy--Schwarz on the other coefficients.  The difference of these
lower and upper bounds is at least
\[
 .74^2-\frac7{12}+\frac{\delta}{j}
       -\frac{\delta^2(j-1)}{2j}>.012
 \qquad(j=2,3),
\]
a contradiction.  Hence \(|H|\le4\). Lemma~\ref{lem:count} now
supplies two vertices admitting \(.82\)-triples. Each is separated
from the others by more than \(.85\).

\emph{Interpolation.}
The bound on \(S_T\) in \eqref{eq:roof-affine} shows that the three
squared-side deficits at \(i\) sum to at most
\((1-.67^2)(1-z_i)\). In the reduction to extreme triangles we
can therefore reserve a weight \(z_i\) for the regular triangle.
For sites \(i,j\), represent the two convex combinations of squared
sides by step functions on \([0,1]\), with
the regular triangle at \(i\) on \([0,z_i]\) and at \(j\) on
\([1-z_j,1]\). The union of these intervals has length
\(\rho=\min(1,z_i+z_j)\). On the union take \(d_0=.90\) and use
the last row of \eqref{eq:separation-table}, interchanging the sites
if necessary. On an overlap either site can play the role of the
\(.67\)-triple. Elsewhere take \(d_0=.74\) and use the first row.
Thus the mean trial distance is \(\bar d=.74+.16\rho\).

Suppose \(d\le\bar d\). At each site fix the actual signed coordinates
and \(g=.9\). Apply \eqref{eq:separation-signed} once, with
\(d_0=\bar d\). Since \(D_\xi\) is the sum of a concave function of
the squared sides and an affine function of \(d_0\), its value at the
actual squared sides and \(\bar d\) is at least the mean of the trial
values.
Only the signs and normalization of the coordinates entered the
scalar bounds, so the trial triangles need no further cone condition.
The two trial values sum to more than \(1.81\) everywhere. This
contradicts \eqref{eq:separation-variance} and proves the first
inequality of \eqref{eq:separation-mark}.
Squaring and using \(1-(.90-.16u)^2\le .19+.29u\) for
\(0\le u\le1\) gives the second. Finally
\(\sum_{i\in H}z_i>.03880/.01932>2\), so with only three vertices
each pair has \(z_i+z_j>1\).
\end{proof}

\begin{lemma}[No exterior triple contact]\label{lem:triple}
Let four sites in a diameter-one set in \(\R^3\) admit, respectively,
\(.82\)-, \(.82\)-, \(.67\)- and \(.67\)-triples.
No fifth site is a unit mate of three of them.
In particular, if \(|H|=4\), every site outside \(H\) has at most two
unit mates in \(H\).
\end{lemma}

\begin{proof}
Suppose a fifth site \(x\) mates three of the sites, denoted
\(y_1,y_2,y_3\), and let \(h\) be the omitted site. We first show
that \(x\) must be close to \(h\), then apply the variance bound to
this pair. The triangle at \(x\) has a lower bound on each side,
which will replace the squared-side sum in the preceding proof.

\emph{An upper bound on the distance.}  Set
\[
 d=|x-h|>0,\quad a=(x-h)/d,\quad n_i=x-y_i,\quad
 e_i=1-|h-y_i|^2.
\]
Then \(n_i\cdot a=(d^2+e_i)/(2d)\).
By Lemma~\ref{lem:separate}, all distances among the four sites exceed
\(.74\), and each distance from either of the first two exceeds
\(.85>.82\). Hence \(|y_i-y_j|>l\) and \(0\le e_i\le E\), with
\((l,E)=(.74,1-.82^2)\) if \(h\) is one of the first two sites
and \((.82,1-.74^2)\) otherwise. In the latter case every pair
among the \(y_i\) contains one of the first two sites.

The triangle of the \(n_i\) is acute, since \(2l^2>1\).
Write its perpendicular foot as \(c z\), where \(|z|=1\).
It is a convex combination of the \(n_i\), whose pairwise scalar
products are at least \(1/2\), so \(c\ge\sqrt{2/3}\).
The foot of each altitude is on the base and within distance
\(1/2\) of the nearer endpoint. Thus each altitude is at least
\(\sqrt{l^2-1/4}\).  The minimum planar
width of a triangle is its least altitude.  Indeed, while both supporting
lines meet single vertices, their separation is a cosine function of
their direction and has no local minimum.
It follows that the spread of \(n_i\cdot a\) is at least
\(\sqrt{l^2-1/4}\,|a-(a\cdot z)z|\), and is at most \(E/(2d)\).
The convex representation of the foot also gives
\(0<a\cdot z\le(d^2+E)/(2dc)\).
Adding the squares of these two component bounds yields
\begin{equation}\label{eq:separation-exterior-close}
 4d^2\le\frac32(d^2+E)^2+\frac{E^2}{l^2-1/4}.
\end{equation}
The right side minus the left is a convex quadratic in \(d^2\).
It is negative at both endpoints of \([.55^2,1]\) for the first choice
of \((l,E)\), and at both endpoints of \([.74^2,1]\) for the second.
Thus \(d<.55\), respectively \(d<.74\).

\emph{The minimum-side test.}
Set \(g=.9\), and take \(d_0=.55\) or \(.74\), respectively.
Use the triple \(y_1,y_2,y_3\) at \(x\) and the given triple at \(h\).
By \eqref{eq:separation-variance},
\(F_x(.9)+F_h(.9)\le1.81\).

At either site whose chosen triple has all sides at least \(l\),
the triangle is acute since \(2l^2>1\). Its perpendicular foot is
interior, so the signed-coordinate construction through
\eqref{eq:separation-signed} applies. Write \(F\) for that site's
function. Pairwise scalar products are at most \(c_0=1-l^2/2\).
With one positive coordinate,
\(L^2\ge1-2c_0t+3t^2/4\), since a convex combination of two unit vectors
with scalar product at least \(1/2\) has squared norm at least \(3/4\).
Minimizing over real \(t\) gives
\[
 F(g)\ge g\left[
 \sqrt{(1-4c_0^2/3)(4-4d_0^2/3)}
                   +d_0(4c_0/3-1)\right].
\]
With two positive coordinates combine
\eqref{eq:separation-signed} and \eqref{eq:separation-two} on
\(0\le V\le1/4\), \(1/2\le c\le c_0\).
The radicand is positive throughout this rectangle and concave.
Thus the expression is concave, so its four corners suffice.
Substitution and squaring positive quantities give the following
bounds for \(F(.9)\).
\[
\begin{array}{cccc}\toprule
l&d_0&\text{one positive coordinate}&\text{two positive coordinates}\\ \midrule
.74&.55&>.914&>.931\\
.82&.74&>.968&>.956\\ \bottomrule
\end{array}
\]
If \(h\) is one of the first two sites, its \(.82\)-triple has
every side at least \(.82\), since the other two squared sides
are at most one each. The first row therefore applies at both
\(x\) and \(h\), giving \(F_x(.9)+F_h(.9)>2(.914)>1.81\).

Otherwise the second row applies at \(x\), giving \(F_x(.9)>.956\).
At \(h\) use the scalar bound for a \(.67\)-triple at trial
distance \(.74\) proved in Lemma~\ref{lem:separate}. It gives
\(F_h(.9)>.905\) since \(d<.74\) and \(x\) has a unit mate.
Again the sum exceeds \(1.81\), a contradiction.
\end{proof}

% sections/graphs.tex
\section{The contact graph}\label{sec:graphs}

We know that \(H\) has three or four vertices and that
\(\Lambda(H,H)>0\). Which unit distances does this force?
Join vertices \(p,q\) when \(|p-q|=1\), and call the edge
\emph{loaded} if \(\lambda_{pq}>0\). The mark bounds of
Section~\ref{sec:roof} limit the pressure on a few loaded edges.
The return estimate of Lemma~\ref{lem:returns} limits how much of
the balance can come from outside. Together with the geometry of
common arcs, these bounds force further edges, some of which may
carry no pressure. We need only show that at least one of the
following configurations occurs.

\begin{lemma}\label{lem:graph}
If \(K\) contains no regular unit tetrahedron, some set of vertices
containing \(H\) induces one of the following unit-distance graphs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Four vertices have exactly five edges. Both ends of the
missing edge and at least one of the other vertices are high.
\item Four vertices have exactly the three edges of a triangle
and one pendant edge. The three vertices of degree less than three
are high.
\item The high set consists of the three vertices of a unit triangle.
\end{enumerate}
\end{lemma}

\begin{figure}[htb]
\centering
% figures/graphs.tex
\begin{tikzpicture}[x=2.68cm,y=2.68cm,font=\small,line cap=round,line join=round,
   solidpin/.style={circle,draw=navy,fill=navy,inner sep=1.54pt},
   maybe/.style={circle,draw=navy,fill=white,inner sep=1.54pt,line width=.9pt},
   unit/.style={navy,line width=.9pt},
   short/.style={rust,semithick,densely dashed},
   reuleaux/.style={draw=navy!44,fill=navy!5,thin}]
 \pgfmathsetmacro{\rpin}{sqrt(3)/2}
 % Reuleaux triangle on (-1/2,0), (1/2,0), (0,R)
 \newcommand{\reuleaux}{%
  \path[reuleaux] (-.5,0) arc[start angle=-120,end angle=-60,radius=1]
     arc[start angle=0,end angle=60,radius=1]
     arc[start angle=120,end angle=180,radius=1] -- cycle;}
 % ---- (i) five unit distances: plane of A_-A_+C, d=|C-D|=.92 ----
 \begin{scope}[shift={(-1.7,0)}]
  \reuleaux
  \pgfmathsetmacro{\gam}{2*asin(.92/sqrt(3))}% gamma in (7.1)
  \coordinate (Am) at (-.5,0); \coordinate (Ap) at (.5,0);
  \coordinate (C) at (0,\rpin);   \coordinate (D) at (0,{\rpin*cos(\gam)});% projection of D
  \draw[unit] (Am)--(Ap)--(C)--cycle (Am)--(D)--(Ap);
  \draw[short] (C)--(D);
  \path (Am) node[solidpin,label=below:{$A_-$}] {}
        (Ap) node[maybe,label=below:{$A_+$}] {}
        (C)  node[solidpin,label=above:{$C$}] {}
        (D)  node[solidpin,label=right:{$D$}] {};
  \node at (0,-.365) {(i) Five unit distances};
  \node[font=\footnotesize] at (0,-.535) {Proposition~\ref{prop:diamond}};
 \end{scope}
 % ---- (ii) pendant edge: plane of AB'C, D at height h_D over the plane ----
 \begin{scope}
  \reuleaux
  \coordinate (B) at (-.5,0); \coordinate (C) at (.5,0);
  \coordinate (A) at (0,\rpin);  \coordinate (D) at (0,{sqrt(3)/8});% as in the meridian figure below
  \draw[unit] (B)--(C)--(A)--cycle (A)--(D);
  \draw[short] (B)--(D)--(C);
  \path (A) node[maybe,label=above:{$A$}] {}
        (B) node[solidpin,label=below:{$B'$}] {}
        (C) node[solidpin,label=below:{$C$}] {}
        (D) node[solidpin,label={[label distance=1pt]10:{$D$}}] {};
  \node at (0,-.365) {(ii) A pendant edge};
  \node[font=\footnotesize] at (0,-.535) {Proposition~\ref{prop:pendant}};
 \end{scope}
 % ---- (iii) three high vertices ----
 \begin{scope}[shift={(1.7,0)}]
  \reuleaux
  \coordinate (q1) at (-.5,0); \coordinate (q2) at (.5,0); \coordinate (q3) at (0,\rpin);
  \draw[unit] (q1)--(q2)--(q3)--cycle;
  \path (q1) node[solidpin,label=below:{$q_1$}] {}
        (q2) node[solidpin,label=below:{$q_2$}] {}
        (q3) node[solidpin,label=above:{$q_3$}] {};
  \node at (0,-.365) {(iii) Three high vertices};
  \node[font=\footnotesize] at (0,-.535) {Proposition~\ref{prop:arms} and \S\ref{sec:end}};
 \end{scope}
\end{tikzpicture}\par

\caption{The three cases of Lemma~\ref{lem:graph}. Filled points
are high and open points may be high or low. In (i) at least one
backer is high, and we label it \(A_-\). Solid segments show unit
distances in space, whether loaded or not. Dashed segments show
shorter distances, with
\(|CD|=.92\) in (i). Shading shows the projection of \(K\) onto
the plane of the unit triangle (Lemma~\ref{lem:cut}). In (i) and
(ii) \(D\) lies above that plane.}
\label{fig:graphs}
\end{figure}

We collect the numerical bounds that recur in the contact counts.
At a vertex \(i\), the opposite area \(\Omega_i\) is the area of its
mate disk, \(\eta_i\) is the pressure of its incident diameters counted
from \(i\), and \(S_i=\eta_i-B\Omega_i\). For the rest of the containment
proof we use
\begin{equation}\label{eq:graphs-constants}
\begin{array}{@{}lll@{}}\toprule
\text{Global bounds} & A\le A_M<A_0=2.93412 & T_M<3.34908\\
\text{Vertex threshold} & B_-=1.12819<B<1.12820 & G=.03880\\
\text{Vertex estimates} & o=.3808,\quad b=8.81 & S_0=.01932\\
\text{One or two marks} & C_1<c_1=.39541 & C_2<c_2=.775491\\
\text{Speed contribution} &
 \alpha_{\mathrm s}=\tfrac12-C_1/B_e<\alpha_0=.1481 &
 \rho_{\mathrm s}=.0041,\quad\Pi_0=.390\\ \bottomrule
\end{array}
\end{equation}
Write
$s=\sum_{i\in H}S_i$, $x=\sum_{i\in H}\Omega_i$, and
$a=A_M-A\ge0$. Lemmas~\ref{lem:profile}, \ref{lem:count}
and~\ref{lem:marks} give
\begin{equation}\label{eq:graphs-basic}
 S_i<S_0,\qquad \Omega_i\ge o+bS_i\quad(i\in H),\qquad
 s>G+(1+B)a,\qquad \lambda_{ij}\le c_1\min(\Omega_i,\Omega_j).
\end{equation}
The atom bound applies to any two distinct vertices. We will retain
individual exterior deficits in the bound for \(s\) when needed.

\subsection{Four high vertices have at least four loaded edges}

\begin{lemma}\label{lem:graphs-fourloaded}
If $|H|=4$, at least four distinct unordered pairs in $H$ are loaded.
\end{lemma}

\begin{proof}
Put $e=\eta(H)=Bx+s$ and $I_H=\Lambda(H,H)$, so $I_H$ counts both
orientations of each internal atom. Suppose there are at most three
loaded pairs. Assign them to distinct endpoints by Hall's theorem.
Indeed, any one, two or three distinct edges meet at least two,
three or three vertices, respectively. At least one high vertex
remains unassigned. The atom bound
and $\Omega_i\ge o$ therefore give
\[
 I_H\le2c_1(x-o).
\]
Let $t=T-e$ be the exterior marginal and
$Y=\Lambda(H^c,H^c)=T-2e+I_H$ its part remaining exterior.
By Lemma~\ref{lem:triple}, an exterior vertex has at most two high
mates. Lemma~\ref{lem:marks} leaves at least $\Omega_i/3\ge
\eta_i/(3B)$ of its pressure exterior. A crease with a single high
mate leaves at least half its pressure exterior, and a smooth site
sends no pressure to a high vertex. The only exceptions are creases
with two high backers. If their total pressure is $P$, Lemma~\ref{lem:creases}
gives $P\le \Pi\le\kappa T$ with \(\kappa\) as in
\eqref{eq:stress-constants}. Integrating the preceding inequalities gives $3BY\ge t-P$. Hence
\begin{align*}
 0&\le3BY-t+\kappa T\\
  &\le(3B-1+\kappa)T-(6B-1)(Bx+s)+6Bc_1(x-o).
\end{align*}
The coefficient of \(x\) is \(B(1-6B+6c_1)<0\). Substituting
$x\ge4o+bs$ gives an expression decreasing in $s$, and substituting
$s\ge G+(1+B)a$, $T=T_M+a$, gives one decreasing in $a$.
For the latter sign, already
$(6B-1)(1+B)>3B-1+\kappa$, with the omitted terms negative.
The maximum is thus at $a=0$, $s=G$.
With $x_0=4o+bG=1.865028$ and $\kappa T_M<.3864$, it is bounded above by
\[
 \begin{split}
 &(3(1.12820)-1)(3.34908)+.3864\\
 &\quad -(6(1.12819)-1)(1.12819x_0+.03880)
       +6(1.12820)(.39541)(x_0-o)<-.017.
 \end{split}
\]
This is a contradiction.
\end{proof}

\subsection{A four-cycle acquires a diagonal}

Four edges on four vertices give a triangle or a four-cycle.
With just three high vertices forming a path, we shall first find
a fourth vertex joined to both leaves. In either cycle the difficulty
is the extra return \(M_J/2\) in \eqref{eq:returns} when both
backers of an arc are counted. The next lemma compares that return
with the extra area the arc occupies at a high backer.

\begin{lemma}\label{lem:cycle-segment}
Let an ordinary retained arc have backing chord $2c\in(0,1]$ and
endpoint chord $a\in(0,1]$. Write $M$ for its total open-arc pressure
and $\mathcal L$ for its spherical segment area at either backer.
Then
\begin{equation}\label{eq:cycleu-segment}
 \mathcal L>22M^3,\qquad
 \begin{cases}
 M/2-1.496\mathcal L<.0124,&a\ge.74,\\
 M/2-B_-\mathcal L<.0076,&a\ge.90.
 \end{cases}
\end{equation}
At a high backer $i$, this segment gives
$\Omega_i\ge o+bS_i+\mathcal L$.
\end{lemma}

\begin{proof}
Put $R=\sqrt{1-c^2}$, $\gamma=2\arcsin(a/(2R))$ and
$f(c)=(\arcsin c-cR)/R$. By \eqref{eq:common-mass} and
\eqref{eq:extra-area},
\[
 M=f(c)\gamma,\qquad
 \mathcal L=2\arctan(c\tan(\gamma/2))-c\gamma.
\]
The segment formula subtracts the spherical triangle area
$\gamma-2\arctan(c\tan(\gamma/2))$ from the sector area
$(1-c)\gamma$, so it does not require a high backer.
Differentiation at fixed $c$ gives
\[
 M_a=\frac{f(c)}{\sqrt{R^2-a^2/4}},\qquad
 \mathcal L_a=\frac{ca^2}{(4-a^2)\sqrt{R^2-a^2/4}}.
\]
The identity
$\arcsin c-cR=\int_0^c2v^2/\sqrt{1-v^2}\,\dd v$
shows, after $v=ct$, that $f(c)/c^3$ increases. Consequently
\[
 \frac{M_c}{M}\ge\frac3c,\qquad
 \frac{\mathcal L_c}{\mathcal L}
 \le\frac1c+\frac{c}{1-c^2-a^2/4}\le\frac1c+1<\frac3c.
\]
Indeed, \(\partial_c\log\mathcal L_a(c,t)=1/c+c/(1-c^2-t^2/4)\)
increases with \(t\). Its average on \(0<t<a\) with weight
\(\mathcal L_a(c,t)\) is \(\mathcal L_c/\mathcal L\). Thus both
$\mathcal L/M$ and $\mathcal L/M^3$ decrease with $c$.

At $c=1/2$, integration gives
$\mathcal L\ge a^3/(12\sqrt3)$, while convexity of $M$ in $a$
gives $M(a,1/2)\le aM(1,1/2)<.129a$. Hence
$\mathcal L/M^3>1/(12\sqrt3\,(.129)^3)>22$.
For $\alpha=1.496$ or $B_-$, a positive value of
$M/2-\alpha\mathcal L=M(1/2-\alpha\mathcal L/M)$ increases
with $c$. It suffices to take $c=1/2$, where
\[
 \frac{\mathcal L_a}{M_a}
 =\frac{a^2}{2f(1/2)(4-a^2)}>.75\qquad(a\ge.74).
\]
The difference therefore decreases with $a$. At the two left endpoints,
putting $y=a/\sqrt{3-a^2}$ gives
\[
 M=2\left(\frac\pi{3\sqrt3}-\frac12\right)\arctan y,
 \qquad \mathcal L=2\arctan(y/2)-\arctan y,
 \qquad
 \begin{array}{ccc}\toprule
a&M<&\mathcal L>\\\midrule
 .74&.092349&.022590\\
 .90&.114307&.043994\\ \bottomrule
\end{array}
\]
which prove \eqref{eq:cycleu-segment}. These enclosures follow by
squaring to enclose the radicals, using
$3.14159265358<\pi<3.14159265360$, and the alternating arctangent
bounds through degrees $39$ and $41$ for $y<.61$.
Finally Lemma~\ref{lem:arcloss} places the segment outside the
balancing triangle, whose area is at least $o+bS_i$ by
\eqref{eq:roof-affine}. This proves the last assertion without
using the axial pressure-loss bound.
\end{proof}

\begin{lemma}\label{lem:graphs-cycle}
A unit four-cycle on vertices containing $H$ has a unit diagonal.
Moreover, if $H=\{p,q,r\}$, $|p-q|=|q-r|=1$ and $|p-r|<1$,
there is a vertex $u\notin H$ with
$|u-p|=|u-q|=|u-r|=1$. These four vertices then have exactly five
unit distances, with $.90<|p-r|<1$.
\end{lemma}

\begin{proof}
Since $|H|\le4$, Lemma~\ref{lem:count} and
\eqref{eq:stress-speed} give
\begin{equation}\label{eq:cycleu-budget}
 s>G+\rho_{\mathrm s}\Pi,\qquad
 \Pi<.115338\left(3.34908+\frac{4S_0-G}{1+B_-}\right)<\Pi_0.
\end{equation}
The second follows from $s<4S_0$ and
$s>G+(1+B)(A_M-A)$.

\paragraph{The fourth vertex when $|H|=3$.}
Suppose $pq,qr$ are unit distances and $|p-r|<1$.
If no exterior vertex mated both $p,r$, Lemma~\ref{lem:returns}
with $J=\{p,r\}\subset H$ would give
\[
 \Lambda(J,H^c)
 \le c_1(A_0-3o-bG)+\alpha_0\Pi_0+.129/2<.6956.
\]
Each leaf has only one possible internal atom. The single-mark bound
therefore gives instead
\[
 \Lambda(J,H^c)
 \ge(B_--c_1)[2o+b(G-S_0)]+G-S_0>.7033.
\]
Thus a vertex $u\notin H$ mates both leaves. It is unique among
exterior vertices, since $q,u$ are already two solid common mates
of $p,r$, and the interior of a common arc contains no vertex
(Lemma~\ref{lem:arc}). It remains to exclude $|q-u|<1$.

\paragraph{The common geometry and return estimate.}
Suppose a four-cycle on a set $P$ of vertices containing $H$ has
no unit diagonal. If only three corners are high, they form the
path just considered. In either case Lemma~\ref{lem:arc} gives
one retained arc between opposite corners, backed by the other two.
The common mates of the backers form exactly this arc, since its
solid endpoints cannot lie inside a longer one. The common mates
of the endpoints are precisely the backers. Thus no vertex outside
$P$ mates opposite corners.

We want to count returns to three corners at once. To choose which
one to omit, mark each cycle edge whose ends have a common mate
outside $P$, including a crease point. Opposite marked edges would
give two unit triangles. By Lemma~\ref{lem:cut} they share a site,
which must be their common exterior mate. This site would mate
all four corners, impossible since only the backers mate both arc
endpoints. Thus all marked edges share a corner $k$. If there
are none, choose any $k$.

Let $X_i=\Lambda(\{i\},P^c)$ and
$\mathcal R=c_1(A_0-\sum_{i\in P}\Omega_i)+\alpha_0\Pi$.
Whenever $J$ is an opposite pair or $P\setminus\{k\}$,
each exterior vertex has at most one mate in $J$. Any crease with
two selected backers lies on the retained arc. Counting from the
exterior as in Lemma~\ref{lem:returns} gives
\begin{equation}\label{eq:cycleu-return}
 \sum_{i\in J}X_i\le\mathcal R+M_J/2.
\end{equation}
Here $M_J$ is the full arc pressure $M$ if both backers are selected,
and zero otherwise. To use the rounded constant $c_1$, reserve
area $\Pi/B_e$ for the speed component. The remaining return is at
most $c_1$ times the remaining area. The speed return is at most
$\Pi/2+M_J/2$, and $1/2-c_1/B_e<\alpha_0$.

\paragraph{Four high corners.}
Put $N=B_--c_2=.352699$ and $x_3=x-\Omega_k$.
Take $J=P\setminus\{k\}$ and let $\epsilon$ be one if $J$
contains both backers and zero otherwise. Each selected vertex
$i$ has only two possible internal atoms, so
$X_i\ge N\Omega_i+S_i$ by Lemma~\ref{lem:marks}.
Summing and using \eqref{eq:cycleu-return} gives
\[
 Nx_3+s-S_k\le c_1(A_0-x)+\alpha_0\Pi+\epsilon M/2.
\]
Lemma~\ref{lem:cycle-segment} supplies
\[
 x\ge4o+bs+2\mathcal L,\qquad
 x_3\ge3o+b(s-S_0)+(1+\epsilon)\mathcal L.
\]
After inserting \eqref{eq:cycleu-budget}, the necessary inequality is
\[
 K_4+[2c_1+(1+\epsilon)N]\mathcal L\le\epsilon M/2,
\]
where, with $s_0=G+\rho_{\mathrm s}\Pi_0$,
\[
 K_4=N[3o+b(s_0-S_0)]+s_0-S_0+c_1(4o+bs_0)-c_1 A_0-\alpha_0\Pi_0
 >.01458.
\]
Here $\rho_{\mathrm s}[1+b(N+c_1)]-\alpha_0<0$ justifies replacing $\Pi$ by
$\Pi_0$. For $\epsilon=0$ the inequality is impossible.
For $\epsilon=1$, both endpoints of the retained arc are high,
so its chord exceeds $.74$ by Lemma~\ref{lem:separate}. Since
$2(c_1+N)>1.496$, \eqref{eq:cycleu-segment} again contradicts it.

\paragraph{Three high corners.}
The opposite pairs are $p,r$ and $q,u$. For the low corner $u$ we
have no comparable area bound. Keep its deficit
$\ell=B\Omega_u-\eta_u\ge0$ in the count.
Let $n,m$ be the arc pressures backed respectively by $p,r$ and
$q,u$, and let $\mathcal L_n,\mathcal L_m$ be their segment areas,
zero for the absent arc. The preceding geometry gives $mn=0$.
Since $\ell$ and the speed deficit come from disjoint sets,
\eqref{eq:total-surplus} and Lemma~\ref{lem:cycle-segment} give
\begin{equation}\label{eq:cycleu-three}
 \begin{gathered}
 s\ge G+\rho_{\mathrm s}\Pi+\ell,\qquad
 \Omega_i\ge o+bS_i+\mathcal L_n\ (i=p,r),\qquad
 \Omega_q\ge o+bS_q+\mathcal L_m,\\
 \mathcal L_n\ge22n^3,\qquad
 m/2-B_-\mathcal L_m<.0076\quad(m>0).
 \end{gathered}
\end{equation}
For the last estimate the retained chord is $pr$, whose length
exceeds $.90$ by Lemma~\ref{lem:separate}.

To compute the left side of \eqref{eq:cycleu-return}, subtract
internal atoms from the vertex pressures. With weights $a_i$ this reads
\[
 \sum_{i\in P}a_iX_i=\sum_{i\in P}a_i\eta_i
 -\sum_{ij\text{ a cycle edge}}(a_i+a_j)\lambda_{ij},
\]
where each edge occurs once. Keep the corner $k$ common to the
marked edges. We distinguish its possible positions on the cycle
$p,q,r,u,p$. In every case both opposite-pair bounds remain available.
First suppose $k=q$ or $u$ and take $a_i=\mathbf 1_{i\ne k}$. The two edges at $k$ have weight one, the
other two weight two. Put $V=\Omega_p+\Omega_r$. For $j=q,u$,
the single-mark bounds give
$\lambda_{pj}+\lambda_{rj}\le c_1\min(V,2\Omega_j)$.
In both cases $M_J=n$. We obtain
\[
 \begin{array}{ccl}\toprule
k&D_k&\text{necessary inequality}\\\midrule
 q&\frac32(B_--c_1)&
 D_q V+c_1\Omega_q+S_p+S_r-\ell\le c_1 A_0+\alpha_0\Pi+n/2\\
 u&B_--\frac23c_1&
 D_u(V+\Omega_q)+s\le c_1 A_0+\alpha_0\Pi+n/2.\\ \bottomrule
\end{array}
\]
For the first row use $\min(V,2\Omega_q)\le V$ and minimize
$(B_-+c_1)\Omega_u-2c_1\min(V,2\Omega_u)$ at $2\Omega_u=V$,
using $B_-<3c_1$. For the second use
$\Omega_u-\min(V,2\Omega_u)\ge-V/2$ and
$2\min(V,2\Omega_q)\le\frac76 V+\frac53\Omega_q$.
Substitution of \eqref{eq:cycleu-three} gives in either row
\[
 K_k+44D_kn^3\le n/2,
\]
where
\begin{align*}
 K_q={}&(2D_q+c_1)o+(1+bD_q)G+(bc_1-1-bD_q)S_0-c_1 A_0
          +[\rho_{\mathrm s}(1+bD_q)-\alpha_0]\Pi_0>.062,\\
 K_u={}&3D_uo+(1+bD_u)G-c_1 A_0
          +[\rho_{\mathrm s}(1+bD_u)-\alpha_0]\Pi_0>.117.
\end{align*}
The coefficients of $\ell$ are nonnegative, those of $\Pi$ negative.
In the first row the coefficient of $S_q$ is negative, so $S_q<S_0$
is used. Both $44D_k>38$, whereas
$\max_{v\ge0}(v/2-38v^3)<.023$. This excludes both rows.

By symmetry only $k=p$ remains. Add $t=.92$ times the return
inequality for $J=\{p,r\}$ to that for $J=P\setminus\{p\}$.
The weights on $p,r,q,u$ are $t,1+t,1,1$. Thus each edge at $p$
has weight $1+t$ and each at $r$ has weight $2+t$. We take
$t$ close to, but below, $(B_--c_2)/(c_2-c_1)$ so that the
coefficient of $\Omega_u$ stays positive.
For the edges at \(q\) use \(\lambda_{pq}\le c_1\Omega_q\) and
\(\lambda_{rq}\le c_1\Omega_r\). At \(u\) bound the two atoms
together, then count \(\lambda_{ru}\) once more. The sum to subtract
is at most
\[
 \underbrace{(1+t)c_1\Omega_q+(2+t)c_1\Omega_r}_{\text{edges at }q}
 +\underbrace{[(1+t)c_2+c_1]\Omega_u}_{\text{edges at }u}.
\]
The resulting inequality is
\[
 \begin{aligned}
 &A_p\Omega_p+A_r\Omega_r+B_-\Omega_q+A_u\Omega_u+tS_p+(1+t)S_r+S_q-\ell\\
 &\hspace{7em}\le(1+t)(c_1 A_0+\alpha_0\Pi)+(m+tn)/2,
 \end{aligned}
\]
where
\[
 \begin{gathered}
 A_p=tB_-+(1+t)c_1,\qquad A_r=(1+t)B_--c_1,\\
 A_u=B_--c_2-t(c_2-c_1)>.003,\\
 B_p=bA_p+t,\qquad B_r=bA_r+1+t,\qquad B_q=bB_-+1.
 \end{gathered}
\]
On inserting the area bounds in \eqref{eq:cycleu-three}, the
surplus coefficients satisfy $B_r>\max(B_p,B_q,1)$. Eliminating
$S_r=s-S_p-S_q$ therefore gives
$B_pS_p+B_rS_r+B_qS_q\ge B_rs+(B_p+B_q-2B_r)S_0$.
Use the lower bound on $s$, discard the nonnegative terms in
$\Omega_u$ and $\ell$, and replace $\Pi$ by $\Pi_0$ since its
coefficient below is negative. This yields
\[
 K_p+22(A_p+A_r)n^3+B_-\mathcal L_m\le(m+tn)/2,
\]
where
\[
 \begin{split}
 K_p={}&(A_p+A_r+B_-)o+B_rG+(B_p+B_q-2B_r)S_0
       -(1+t)c_1 A_0\\
      &+[\rho_{\mathrm s} B_r-(1+t)\alpha_0]\Pi_0>.0156,
 \qquad 22(A_p+A_r)>78.
 \end{split}
\]
If $n>0$, then $m=0$ and
$\max_{v\ge0}(.46v-78v^3)<.0136$. If $m>0$, the remaining
right side is below $.0076$ by \eqref{eq:cycleu-three}.
If both vanish the contradiction is immediate. The cubic bounds
used here follow from
$\max_{v\ge0}(av-bv^3)=\frac{2a}{3}\sqrt{a/(3b)}$.
Thus every cycle containing $H$ has a unit diagonal. For the path
$p,q,r$ it must be $qu$, since $|p-r|<1$. The lower bound on
$|p-r|$ follows from Lemma~\ref{lem:separate}.
\end{proof}

\subsection{From loaded edges to unit triangles}

\begin{proof}[Proof of Lemma~\ref{lem:graph}]
There are three or four high vertices by Lemma~\ref{lem:separate}.
With four, Lemma~\ref{lem:graphs-fourloaded} gives at least four
unit edges. Six would give a regular unit tetrahedron, and five
give (i). With four edges, consider the two missing pairs. If they
are disjoint we have a four-cycle without a diagonal, contrary to
Lemma~\ref{lem:graphs-cycle}. If they meet, their common vertex
has degree one and the other three form a triangle, giving (ii).

With three high vertices, a triangle gives (iii), and a path gives
(i) by Lemma~\ref{lem:graphs-cycle}. By Lemma~\ref{lem:count},
\(\Lambda(H,H)>0\), so there is an edge. It remains to consider
the case of exactly one edge \(B'C\), with third vertex \(D\).
We claim that a vertex \(A\notin H\) mates all three, giving (ii).

For this, write \(e=\eta(H)\) and \(X=\Lambda(H,H^c)\).
We have \(x\ge3o+bG=1.484228\), \(e>B_-x+G>1.7132\), and
\(T<3.34908+(3S_0-G)/(1+B_-)<3.3581\). Since the pressure on
\(B'C\), counted both ways, is at most \(c_1(x-\Omega_D)\),
\[
 X\ge (B_--c_1)x+c_1\Omega_D+G>1.27698 .
\]
If no such \(A\) existed, every exterior vertex could return at
most a fraction \(1-1/(3B)<.705\) of its pressure to \(H\), by
Lemma~\ref{lem:marks}. Smooth sites send no pressure to vertices.
A crease with just one mate in \(H\) returns at most half its
pressure by \eqref{eq:stress-fixed}. Creases with two such mates
return all their pressure, but this is pure speed pressure by
\eqref{eq:stress-two-fixed}. Thus symmetry and \(\Pi<.390\) give
\[
 X\le .705(T-e)+.295\Pi<.705(3.3581-1.7132)+.295(.390)<1.275 ,
\]
a contradiction.
\end{proof}

% sections/diamond.tex
\section{Five unit distances}\label{sec:diamond}

In case (i) of Lemma~\ref{lem:graph} the missing edge joins
two high vertices \(C,D\). The retained arc between them plays
two roles. It limits the surplus at the two backers, so the ends
must supply a substantial part of the total surplus. Yet the arc
also takes up part of the vertical pressure moment above the unit
triangle through \(C\), without sending any pressure to \(C\).
We show that too little moment remains. The same argument with
\(D\) low will give a deficit estimate for the ends of the arms
in Sections~\ref{sec:triangle}--\ref{sec:end}.

Put \(R=\sqrt3/2\), and write the four solid sites as
\begin{equation}\label{eq:diamond-pins}
 \begin{gathered}
 A_-=(-1/2,0,0),\qquad A_+=(1/2,0,0),\qquad C=(0,R,0),\\
 D=(0,R\cos\gamma,R\sin\gamma),\qquad
 0<d=|C-D|=\sqrt3\sin(\gamma/2)<1,\quad 0<\gamma<\theta_0.
 \end{gathered}
\end{equation}
Here \(d\) denotes the full missing distance, twice the corresponding
half-chord in \eqref{eq:fourpoints}. All other pair distances are one.
By Lemma~\ref{lem:arc}, the body
contains the arc
\[
 P_\phi=(0,R\cos\phi,R\sin\phi),\qquad 0\le\phi\le\gamma.
\]
At every interior point its only nonsmooth mates are \(A_-,A_+\).
The arc cannot extend beyond either solid endpoint.
Figure~\ref{fig:arms} shows how this arc sits over the triangle.
For a mate \(Y\) of \(C\), the right derivative of
\(|P_\phi-Y|^2\) at \(\phi=0\) is \(-2Rz_Y\le0\), so \(z_Y\ge0\).
At \(D\) reflect the coordinate frame in the bisector plane through
\(A_-A_+\). This fixes both backers and sends \(\phi\) to
\(\gamma-\phi\). Every mate of \(D\) therefore has nonnegative
height \(y\sin\gamma-z\cos\gamma\) in that frame.

\subsection{Deep mates and the backing caps}

\begin{lemma}[A transverse mate]\label{lem:deep}
Suppose \(A_-,A_+,C\) have the coordinates in
\eqref{eq:diamond-pins}, and every mate of \(C\) has nonnegative
height. Choose a mate \(Y=(\xi,y,z)\) of \(C\) maximizing \(y\).
Define its depth by \(q=2\sqrt3\,y\) and put \(u=1-q\).
Then \(0\le u\le1\) and
\begin{equation}\label{eq:diamond-depth}
 u=2-|Y-A_-|^2-|Y-A_+|^2,\qquad
 y=\frac{1-u}{2\sqrt3},\qquad |\xi|\le\frac u2,\qquad
 z\ge\sqrt{\frac{2-u-u^2}{3}}.
\end{equation}
Thus \(q\) is the triangle parameter for the mates \(A_-,A_+,Y\).
No triple at \(C\) has a larger parameter. Equivalently, every triple
of mate directions at \(C\) has squared-chord sum at most \(3-u\). More generally, for \(0\le a\le1/2\), every triple in
\[
 \left\{(\xi,v,\sqrt{1-\xi^2-v^2}):
 v\ge\frac{1+a}{\sqrt3},\quad
 v\ge\frac{1+|\xi|}{\sqrt3},\quad \xi^2+v^2\le1\right\}
\]
has squared-chord sum at most \(3-2a\).
If \(C\) is high, the depth satisfies
\begin{equation}\label{eq:diamond-depth-surplus}
 q>.4489+28S_C,\qquad
 S_C<.01932-.035(1-q).
\end{equation}
\end{lemma}

\begin{proof}
Put \(v=R-y\) and \(a=\sqrt3v-1=u/2\). The unit distance to \(C\) and the two pin-ball
constraints give
\[
 \xi^2+v^2+z^2=1,\qquad v\ge(1+|\xi|)/\sqrt3.
\]
Since the pins themselves are mates, \(0\le a\le1/2\).
All mate directions, after reversing the second coordinate, lie in
the displayed region. Fix two of a triple. Maximizing the squared-chord
sum means minimizing their sum dotted with the third. This objective is concave
in \((\xi,v)\), since the coefficient of
\(\sqrt{1-\xi^2-v^2}\) is nonnegative. A minimum occurs at the boundary.
On each straight piece an endpoint suffices. On the circular piece
the objective is linear in \(\xi,\sqrt{1-\xi^2}\) with positive
second coefficient, hence concave in \(\xi\). Again an endpoint
suffices. Repeating for the three directions reduces
to the four corners
\[
 (\pm1/2,R,0),\qquad
 \left(\pm a,\frac{1+a}{\sqrt3},
       \sqrt{1-a^2-\frac{(1+a)^2}{3}}\right).
\]
Their triple sums are at most \(3-2a\),
\(2-2a+4a^2\le3-2a\), or \(2\) for a repeated corner.
This gives the triple bound. For \(Y\) the two squared distances
to \(A_\pm\) are \(1-u/2\mp\xi\). Inserting \(|\xi|\le u/2\)
in \(z^2=1-v^2-\xi^2\) gives \eqref{eq:diamond-depth}.

If \(C\) is high, let \(q_*\) be its balancing-triangle parameter.
The triple bound and Lemma~\ref{lem:profile} give
\[
 q\ge q_*>.4489,\qquad
 S_C\le S_*\frac{q_*-.4489}{.5511}
       \le S_*\frac{q-.4489}{.5511}.
\]
Now \(S_*<.01932\), \(.5511/.01932>28\), and
\(S_*/.5511>.035\) give \eqref{eq:diamond-depth-surplus}.
\end{proof}

\begin{figure}[htb]
\centering
% figures/arms.tex
% Oblique view and a view along the line through the backing pins. Length unit 3.85 cm in
% the image of the first coordinate. The middle panel looks along the x-axis.
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
% Use the same separation of C and D as in the first contact diagram.
\pgfmathsetmacro{\armhalf}{asin(.92/sqrt(3))}
\pgfmathsetmacro{\armang}{2*\armhalf}
\begin{scope}[shift={(-5.24,-1.44)},x=3.85cm,y=3.85cm]
 \pgfmathsetmacro{\Rpin}{sqrt(3)/2}
 \coordinate (p1) at (-.5,0);
 \coordinate (p2) at (.5,0);
 \coordinate (p3) at ({-.105*\Rpin},{.5*\Rpin});
 % The planar Reuleaux triangle in the map (x,y,z) to (x-.105y,.5y+z).
 \filldraw[fill=navy!5,draw=navy!70,thin,samples=61]
  plot[domain=-120:-60] ({cos(\x)-.105*(\Rpin+sin(\x))},{.5*(\Rpin+sin(\x))})
  --plot[domain=0:60] ({-.5+cos(\x)-.105*sin(\x)},{.5*sin(\x)})
  --plot[domain=120:180] ({.5+cos(\x)-.105*sin(\x)},{.5*sin(\x)})--cycle;
 \draw[navy!60,thin] (p1)--(p2)--(p3)--cycle;
 \draw[teal,very thick] plot[domain=0:27,samples=51]
  ({.25-.75*cos(\x)-.0525*\Rpin*(1-cos(\x))},{.25*\Rpin*(1-cos(\x))+\Rpin*sin(\x)}) coordinate (d1);
 \draw[teal,very thick] plot[domain=0:20,samples=51]
  ({-.25+.75*cos(\x)-.0525*\Rpin*(1-cos(\x))},{.25*\Rpin*(1-cos(\x))+\Rpin*sin(\x)}) coordinate (d2);
 \draw[rust,very thick] plot[domain=0:\armang,samples=51]
  ({-.105*\Rpin*cos(\x)},{.5*\Rpin*cos(\x)+\Rpin*sin(\x)}) coordinate (d3);
 \foreach \i in {1,2,3}{
   \fill[navy] (p\i) circle (1.65pt);
   \fill[navy] (d\i) circle (1.5pt);}
 \path (p1) node[below left] {$A_-$} (p2) node[below right] {$A_+$}
       (p3) node[below=1.5pt,inner sep=3pt] {$C$}
       (d1) node[above left] {$D_1$} (d2) node[above right] {$D_2$}
       (d3) node[above] {$D$};
\end{scope}
\begin{scope}[shift={(-1.68,-1.4)},scale=.90]
 \coordinate (o) at (0,0); \coordinate (c) at (3.55,0);
 \coordinate (d) at (\armang:3.55);
 \draw[->,>=Latex,thin,black!72] (-.40,0)--(4.22,0) node[below right=1pt] {$y$};
 \draw[->,>=Latex,thin,black!72] (0,-.18)--(0,3.56) node[left] {$z$};
 \draw[navy,semithick] (o)--(d) node[pos=.67,above left] {$R$} (o)--(c);
 \draw[navy!78,dashed] (d)--(d|-o) node[pos=.64,left=1.3pt,inner sep=1pt,font=\footnotesize] {$Z(d)$};
 \draw[navy] (.72,0) arc(0:\armang:.72);
 \node at (\armhalf:1.0) {$\gamma$};
 \draw[rust,very thick] (c) arc (0:\armang:3.55);
 \draw[navy!90,semithick] (c)--(d);
 \node[right=2pt] at (\armhalf:3.55) {$P_\phi$};
 \node[font=\footnotesize] at (2.47,1.04) {$d$};
 \fill[navy] (o) circle (1.6pt) node[below=2pt] {$A_\pm$}
             (c) circle (1.6pt) node[below] {$C$}
             (d) circle (1.6pt) node[above] {$D$};
\end{scope}
\begin{scope}[shift={(3.96,-.37)},x=2.03cm,y=2.03cm]
 % C is on the positive horizontal ray. The cap center bisects angle gamma.
 \pgfmathsetmacro{\caprad}{.5/cos(\armhalf)}
 \coordinate (pole) at (0,0);
 \coordinate (start) at (1,0);
 \coordinate (end) at (\armang:1);
 \draw[black!78,thin,dashed] (-56:1) arc(-56:82:1);
 \fill[teal!17] (pole)--(start) arc(0:\armang:1)--cycle;
 \draw[navy,semithick] (\armhalf:\caprad) circle[radius=\caprad];
 \draw[navy,semithick] (start)--(pole)--(end);
 \draw[rust,very thick] (start) arc(0:\armang:1);
 \fill[navy] (pole) circle(1.45pt) node[below left=1.5pt,align=center,inner sep=1pt] {$A_+$\\[-1pt]\footnotesize$t=0$}
     (start) circle(1.45pt) node[right=4pt] {$C$}
     (end) circle(1.45pt) node[above right=2.6pt] {$D$};
 \draw[navy,thin] (0:.33) arc[start angle=0,end angle=\armang,radius=.33];
 \node[navy,font=\footnotesize] at (\armhalf:.535) {$\gamma$};
 \draw[navy,thin] (.20,{.5*tan(\armhalf)+sqrt(\caprad*\caprad-.09)})--(.025,.915)--(-.15,.915) node[left] {$L=1$};
 \draw[black!62,thin] (-31:1)--(1.07,-.53) node[right,black] {$t=1$};
\end{scope}
\end{tikzpicture}\par

\caption{Three arms as in Section~\ref{sec:triangle}, with
\(q_1=A_-,q_2=A_+,q_3=C\) and \(D_3=D\). Their angles here
are \(27^\circ,20^\circ,\gamma\), with \(d=.92\) as in
Figure~\ref{fig:graphs}. Section~\ref{sec:diamond} uses only the arm
\(CD\). The view along \(A_-A_+\) (center) shows
the height \(Z(d)=R\sin\gamma\). The right panel charts mate
directions at \(A_-\). The radius is \(t=\sqrt3\tan(\rho/2)\),
where \(\rho\) is the angle from the ray toward \(A_+\).
That ray maps to the origin and \(CD\) to \(t=1\),
\(0\le\phi\le\gamma\). The shaded sector lies in the disk
\(L\ge1\) of Lemma~\ref{lem:lock}.}
\label{fig:arms}
\end{figure}

The transverse mates will allow us to prescribe the supporting
triangle in Lemma~\ref{lem:balance}. At \(A_-\), set \(\tau=\tan(\gamma/2)=d/\sqrt{3-d^2}\) and define
\[
 L(n)=n_1+\frac{n_2+\tau n_3}{2R}
\]
on inward unit mate directions. The rays toward \(A_+,C,D\) have
\(L=1\). We say that this cap is locked if \(L\ge1\) throughout
\(D_{A_-}\). At \(A_+\) use reflection in \(x=0\), which
interchanges the backers and fixes \(C,D\). Measure azimuth
\(\phi\) about \(A_-A_+\) from \(C\) toward \(D\). The arc occupies
\([0,\gamma]\).

\begin{lemma}[The circumcap and sector bound]\label{lem:lock}
Choose the transverse mate at \(C\) as in \eqref{eq:diamond-depth}.
A mate ray at \(A_-\) past \(C\) (\(\phi<0\)) with \(L\le1\) requires
\begin{equation}\label{eq:diamond-captest}
 2\sqrt{2-u-u^2}
 \le(1-u)\tau+\frac{(u+2\xi)(1+\tau^2)}{2\tau}.
\end{equation}
Past \(D\) (\(\phi>\gamma\)) use the same test with the transverse
mate chosen at \(D\) after reflection in the bisector plane. To test at
\(A_+\), replace \(\xi\) by \(-\xi\) in each test.
Fix \(\epsilon\in\{-,+\}\). If the tests past \(C\) and \(D\)
both fail at \(A_\epsilon\), its cap is locked, only the three
displayed rays lie on the rim, and
\begin{equation}\label{eq:diamond-sector}
 S_{A_\epsilon}\le P(d):=
 \left(\frac38+\frac{h_*R}{2}-\frac B2\right)\gamma
 +\frac{\pi}{6\sqrt3}\tan(\gamma/2),\qquad
 h_*=\frac{\pi/3-R}{3}.
\end{equation}
The surplus bound holds whether or not the backer is high.
\end{lemma}

\begin{proof}
A mate other than \(A_+\) of \(A_-\) has coordinates
\((x,r\cos\phi,r\sin\phi)\), where
\[
 x=\cos\rho-1/2,\quad r=\sin\rho,\quad
 0<\rho\le\pi/3,\qquad t=\sqrt3\tan(\rho/2)\in(0,1].
\]
The endpoint constraints are
\(\cos\phi,\cos(\phi-\gamma)\ge t/3>0\), so we take
\(\gamma-\pi/2<\phi<\pi/2\). The condition \(L\ge1\) is
equivalent to \(\cos\phi+\tau\sin\phi\ge t\).
It holds for \(0\le\phi\le\gamma\), with equality only at
\(\rho=\pi/3\) and \(\phi=0,\gamma\) in this range of positive
\(\rho\). The excluded axial direction toward \(A_+\) also gives
equality. In the polar chart of Figure~\ref{fig:arms}, the cap
\(L\ge1\) is the disk \(t\le\cos\phi+\tau\sin\phi\).
The endpoint constraints leave only two exterior azimuthal intervals. Consider
\(\phi=-\theta<0\). The distances to \(D\) and to the chosen
transverse mate give
\[
 \cos(\theta+\gamma)\ge t/3,\qquad
 (1-u)\cos\theta-2\sqrt3z\sin\theta
 \ge(1-u)t-\frac{3(u+2\xi)(1-t^2)}{4t}.
\]
If \(L\le1\), then \(0<\cos\theta\le t+\tau\sin\theta\).
Insert this bound in the first constraint and use
\(\sin\gamma-\tau\cos\gamma=\tau\). Squaring the same bound gives the
second estimate below.
\[
 \frac{\sin\theta}{t}\le\frac{\cos\gamma-1/3}{\tau},\qquad
 \frac{1-t^2}{t\sin\theta}
 \le(1+\tau^2)\frac{\sin\theta}{t}+2\tau
 \le\frac{2(1+\tau^2)}{3\tau}.
\]
Substitution in the second constraint proves
\eqref{eq:diamond-captest}, since \(1-u,u+2\xi\ge0\).
Reflection in the bisector plane turns \(\phi>\gamma\) into
\(\gamma-\phi<0\) and preserves \(L\). The height sign at \(D\)
proved above lets us apply Lemma~\ref{lem:deep} there and repeat
the calculation with its own mate. Reflection in \(x=0\) reverses
the axial coordinate for the tests at \(A_+\). This proves the
other tests and the assertion about the rim.

At a locked backer the triangle on the three rim rays has squared
chords \(1,1,d^2\), hence positive parameter \(d^2\). Its plane
supports the disk on the side away from zero, so the prescribed-triangle
version of Lemma~\ref{lem:balance} applies even at a low backer.
In polar coordinates about the ray toward the other backer, the disk
within \(0\le\phi\le\gamma\) is exactly
\(0\le\rho\le\pi/3\). The retained arc and spherical convexity give
one inclusion, and the unit ball of the other backer gives the reverse.
The two remaining portions of the disk are precisely its intersections
with the circular segments beyond the sides from the axis to the two
ends of the arc in the central projection of Figure~\ref{fig:balance}.
Their integrals of \(L-B\) are separately nonpositive by
Lemma~\ref{lem:balance}.

Linear equilibrium, as in \eqref{eq:roof-linear-loss}, gives
\[
 S_{A_-}+\int_{D_{A_-}}(L-1)\,\dd\mu_{A_-}
       =\int_{D_{A_-}}(L-B)\,\dd\sigma.
\]
The loss is nonnegative. On the open primary arc,
\[
 L-1=\tfrac12(\cos\phi-1+\tau\sin\phi),\qquad
 \dd\mu_{A_-}=h_*R\,\dd\phi
\]
by Lemma~\ref{lem:creases}. Retain this loss and discard the two
nonpositive integrals. Integrating over the polar sector gives
\eqref{eq:diamond-sector}, using
\[
 \int_0^{\pi/3}\sin^2\rho\,\dd\rho=\frac\pi6-\frac{\sqrt3}{8},
 \quad \sin\gamma+\tau(1-\cos\gamma)=2\tau,
 \quad h_*R=\frac{\pi}{6\sqrt3}-\frac14.
\]
Reflection gives the same result at \(A_+\).
\end{proof}

\subsection{How far apart are the ends?}
Lemma~\ref{lem:separate} separates the endpoints when both are high.
To treat a low endpoint \(D\), we compare one transverse mate at
each end of the arc. The comparison
uses only distances, so neither mate needs to carry pressure.

\begin{lemma}[Facing mates]\label{lem:distance}
Put \(R=\sqrt3/2\), and suppose a diameter-one set contains
\[
 A_-=(-1/2,0,0),\quad A_+=(1/2,0,0),\quad C=(0,R,0),\quad
 D=(0,R\cos\gamma,R\sin\gamma),
\]
where \(d=|C-D|\in(0,1]\) and
\(\gamma=2\arcsin(d/\sqrt3)\).
Let \(Z,W\) be unit mates of \(C,D\), respectively, of the form
\[
 Z=(a,Y_q,z),\qquad
 W=(a',Y_r\cos\gamma+z'\sin\gamma,
                    Y_r\sin\gamma-z'\cos\gamma),
 \qquad Y_t=\frac{t}{2\sqrt3},
\]
with \(q,r\in[0,1]\) and \(z,z'\ge0\).
Define \(Z_t=\sqrt{t-t^2/3}\), \(c=1-2d^2/3\), \(s=\sqrt{1-c^2}\), and
\begin{equation}\label{eq:separation-phi}
 \Phi(q,r,d)=q+r-\frac{qr}{2}
       +2(Z_qZ_r-Y_qY_r)c-2(Z_qY_r+Y_qZ_r)s.
\end{equation}
Then
\[
 1\ge |Z-W|^2\ge\Phi(q,r,d).
\]
The function \(\Phi\) is nondecreasing in \(q,r\) separately and
nonincreasing in \(d\).  In particular,
\begin{equation}\label{eq:separation-phi-table}
\begin{array}{cccc}\toprule
q&r&d&\Phi(q,r,d)\text{ is greater than}\\ \midrule
.4489&.2916&.53&1.0345\\
.839&.2916&.90&1.0195\\ \bottomrule
\end{array}
\end{equation}
\end{lemma}

\begin{proof}
The unit-mate equations give
\(|Z|^2=1/4+q/2\), \(|W|^2=1/4+r/2\).
The unit balls about \(A_-\) and \(A_+\) therefore imply
\[
 |a|\le(1-q)/2,\quad |a'|\le(1-r)/2,\qquad
 z\ge Z_q,\quad z'\ge Z_r.
\]
The exact squared distance is
\[
 \frac12+\frac{q+r}{2}-2aa'
       +2(zz'-Y_qY_r)c-2(zY_r+Y_qz')s.
\]
Here \(c\ge1/3\), \(s/c\le\sqrt8\), and \(Z_t\ge\sqrt8\,Y_t\)
for \(0\le t\le1\).  Thus the expression is nondecreasing separately
in \(z,z'\).  Substitute their lower bounds and
\(aa'\le(1-q)(1-r)/4\) to obtain \eqref{eq:separation-phi}.

The two coefficients satisfy \(Z_qZ_r-Y_qY_r\ge0\) and \(Z_qY_r+Y_qZ_r\ge0\).
Since \(\gamma\) increases with \(d\), \(\Phi\) is nonincreasing in \(d\).
For \(q>0\),
\[
 \partial_q\Phi
 =1-\frac r2+2Z_q'(Z_rc-Y_rs)
                  -\frac{Y_rc+Z_rs}{\sqrt3}
 \ge1-\frac r2-\frac{\sqrt{r-r^2/4}}{\sqrt3}\ge0.
\]
We used \(Z_q'\ge0\), \(Z_rc-Y_rs\ge0\), and
\(Y_r^2+Z_r^2=r-r^2/4\le3/4\).
Symmetry handles \(r\), and continuity handles zero.
Finally the two entries in \eqref{eq:separation-phi-table} follow by
substituting \(c=1-2d^2/3\) and bounding its radicals to eight decimal
places by squaring. The resulting lower bounds exceed respectively
\(1.0345203\) and \(1.0195906\).
\end{proof}

When the circular arc from \(C\) to \(D\) lies in \(K\), the sign
conditions \(z,z'\ge0\) follow by differentiation at the two endpoints,
as in Lemma~\ref{lem:cut}.

\begin{lemma}[The common geometric bounds]\label{lem:diamond-caps}
In \eqref{eq:diamond-pins}, suppose one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(C,D\) are high.
\item \(H=\{A_-,A_+,C\}\) and \(D\) admits a \(.54\)-triple.
\end{enumerate}
Then both backing caps are locked. In the first case \(d>.74\), and
in the second \(d>.90\). Writing \(x=1-d\) and
\(Z(d)=R\sin\gamma=d\sqrt{1-d^2/3}\), one has
\begin{equation}\label{eq:diamond-common-bounds}
 S_{A_-},S_{A_+}\le P(d)\le .01318-.054x,\qquad
 Z(d)\ge .8164-.57x.
\end{equation}
\end{lemma}

\begin{proof}
Take the transverse mates at both ends, and write their depths as
\(q=1-u\) and \(r=1-w\). In the first case \(q,r>.4489\), and
Lemma~\ref{lem:separate} gives \(d>.74\). In the second,
\(q>.4489\) and \(r\ge.2916\). Indeed, applying the triple bound in
Lemma~\ref{lem:deep} at \(D\) in the reflected frame gives
\(r\ge .54^2\). The facing-mates comparison in
Lemma~\ref{lem:distance} gives
\(1\ge\Phi(q,r,d)\). Its first tabulated value implies \(d>.53\).
Thus in both cases \(.321<\tau<.708\).

In \eqref{eq:diamond-captest} the right side is at most
\(\tau+u/\tau\), or \(\tau+u(1-\tau^2)/(2\tau)\) if \(\xi\le0\).
Both bounds increase with \(u\) here and are convex in \(\tau\).
We can thus use the largest indicated \(u\) and the two endpoints
of each interval. The left side decreases with \(u\).
\[
\begin{array}{ccccc}\toprule
u\le&\text{axial condition}&\tau\text{ interval}&
 \text{right side}&\text{left side}\\ \midrule
 .5511&|\xi|\le u/2&[.321,.708]&
 \tau+.5511/\tau<2.04&>2.13\\
 .7084&\xi\le0&[.321,.708]&
 \tau+.7084(1-\tau^2)/(2\tau)<1.32&>1.777\\
 .7084&|\xi|\le u/2&[.608,.708]&
 \tau+.7084/\tau<1.774&>1.777\\ \bottomrule
\end{array}
\]
In the first case the first row applies at both ends and both backers.
In the second it applies past \(C\). Choose the backer at which the
signed axial coordinate of the mate at \(D\) is nonpositive. The
second row locks that cap.

We now show \(d>.90\) in the second case. The function \(P\) is
increasing on \([.53,1]\), since its derivative with respect to \(\gamma\)
is increasing and is greater than \(.0038\) at \(d=.53\).
If \(d\le.90\), the locked backer has surplus at most
\(P(.90)<.00578\). By Lemma~\ref{lem:count}, the other backer's
ceiling and \eqref{eq:diamond-depth-surplus},
\[
 .03880<\sum_{p\in H}S_p
 <.00578+2(.01932)-.035(1-q).
\]
Hence \(1-q<.161\), so \(q>.839\). But
\(\Phi(.839,.2916,.90)>1.0195\) contradicts the facing-mates
comparison. Now \(d>.90\) gives \(\tau>.608\), and the third row
locks the other cap.

Finally, \(P\) is increasing and convex in \(\gamma\) on this
interval, and \(\gamma=2\arcsin(d/\sqrt3)\) is increasing and
convex in \(d\). The endpoint bounds
\[
 P(.74)<-.0010,\quad P(1)<.01318,\qquad
 Z(.74)>.6690,\quad Z(1)>.8164
\]
therefore prove \eqref{eq:diamond-common-bounds} by the chord bound
for \(P\) and concavity of \(Z\).
For the scalar bounds above, write
\(\gamma=2\arctan(d/\sqrt{3-d^2})\). Rational bounds on radicals
by squaring, and the alternating arctangent sums through degrees
\(59\) and \(61\), give all the stated strict inequalities.
\end{proof}

\subsection{The first moment across a unit triangle}
\label{sec:projection}

To see how much pressure can reach \(C\), we weight each return
by the height of its source above the plane of \(A_-A_+C\).
The bound depends only on the projection onto that plane, so we
prove it for any unit triangle with solid pins \(p_1,p_2,p_3\).
They need not be high. Orient their plane horizontally and write
\(z_y\) for the signed height of \(y\). We will use
\begin{equation}\label{eq:triangle-constants}
 A_\circ=\frac{\pi-\sqrt3}{2},\qquad H_0=\sqrt{2/3},\qquad
 \alpha=\frac{C_1}{B},\qquad \alpha_{\mathrm s}=\frac12-\frac{C_1}{B_e}.
\end{equation}
Here \(A_\circ\) is the projected area by Lemma~\ref{lem:cut}.
Also \(|z_y|\le H_0\) throughout \(K\), since summing the three squared
distances to the pins gives \(3|y|^2+1\le3\) with the centroid as origin.

At each pin put
\[
 \Sigma_i^\pm=\int_{D_{p_i}}(\pm n_z)_+\,\dd\mu_{p_i}(n),\qquad
 I_i^\pm=\int_{D_{p_i}}(\pm n_z)_+\,\dd\sigma(n),\qquad
 \Sigma_i=\Sigma_i^++\Sigma_i^- .
\]
By the positive-part tests in \eqref{eq:stress-vertex} and equality
on linear functions, the discrepancies on the two sides agree,
\begin{equation}\label{eq:triangle-offset}
 E_i=\Sigma_i^+-I_i^+=\Sigma_i^--I_i^-\ge0 .
\end{equation}
In particular \(E_i=0\) if all the mates of \(p_i\) lie on one side
of the plane.

\begin{lemma}\label{lem:projection}
For either orientation of the plane,
\begin{align}
 \int_\Gamma |z_y|\,\dd\eta(y)&=A_\circ+\sum_i E_i,
 &\int_{z_y>0} z_y\,\dd\eta(y)&\le A_\circ,\label{eq:triangle-height}\\
 f:=\int_\Gamma |z_y|\,\dd\eta^{\mathrm s}(y)&\le
 \kappa\sqrt3<.19978 . \label{eq:triangle-speed}
\end{align}
\end{lemma}

\begin{proof}
Every diameter has endpoints of opposite weak signs by
Lemma~\ref{lem:cut}. Thus
\[
 2\int_\Gamma |z_y|\,\dd\eta(y)
   =\int_E |z_y-z_{y'}|\,\Lambda(\dd y,\dd y').
\]
Off the pins the integrand on the right equals
\(\operatorname{sgn}(z_y)(z_y-z_{y'})\), since a nonpin in the
plane has only a horizontal contact. The same holds for the pair
\(x_K(n),x_K(-n)\). Apply \eqref{eq:stress-equilibrium} with the vertical
unit vector times \(\operatorname{sgn}(z_y)\), taking zero on the
plane. The test omits \(\Sigma_i\) at the pin \(p_i\) and
\(\int_{N(p_i)} |n_z|\,\dd\omega=I_i^++I_i^-\) on the sphere,
since \(\omega=\sigma\) on this normal disk.
Restoring these terms adds their difference \(2E_i\). We obtain
\[
 2\int_\Gamma |z_y|\,\dd\eta(y)
 =\int_{\Sph}|n_z|\,\dd\omega(n)+2\sum_i E_i
 =2A_\circ+2\sum_i E_i .
\]
Indeed integration against \(\omega\) here is the same as against
\(S_K\), and each half of the surface projects onto the Reuleaux
triangle. By symmetry
\[
 \sum_i E_i\le\sum_i\Sigma_i^-
 =\int_{z_y<0}(-z_y)\,\Lambda(\dd y,\{p_1,p_2,p_3\})
 \le\int_{z_y<0}(-z_y)\,\dd\eta(y).
\]
This proves the bound for the positive side.

For the speed moment apply the weighted bound of
Lemma~\ref{lem:creases} with \(w(y)=|z_y|\) and \(F(n)=|n_z|\).
Indeed, the two endpoints of a diameter have opposite weak signs
by Lemma~\ref{lem:cut}, so
\[
 |n_z|=|z_{x_K(n)}-z_{x_K(-n)}|
      =|z_{x_K(n)}|+|z_{x_K(-n)}|.
\]
Thus \(F\) is an even majorant. The projection onto the plane
of the pins has area \(A_\circ\). With \(b\) as in
Lemma~\ref{lem:creases} we obtain
\[
 f\le\kappa\int_{n_z>0} n_z b(n)\,\dd\sigma(n)
 =\kappa(\pi-2A_\circ)=\kappa\sqrt3 .\qedhere
\]
\end{proof}

Here is a useful consequence of the one-direction bound. On any Borel
set \(U\) disjoint from \(H\), write
\(\Delta=(B\nu-\eta)|_{H^c}\). This is a nonnegative measure of mass
less than \(\chi=s-.03880\), by \eqref{eq:total-surplus}. The
pressure returning from \(U\) to a single fixed vertex \(p\) satisfies
\begin{equation}\label{eq:one-return}
 \Lambda(\dd y,\{p\})\le C_1\dd\nu(y)+\alpha_{\mathrm s}\dd\eta^{\mathrm s}(y)
   =\alpha(\dd\eta(y)+\dd\Delta(y))+\alpha_{\mathrm s}\dd\eta^{\mathrm s}(y).
\end{equation}
Indeed \eqref{eq:roof-marks} gives the assertion at a vertex, and
\eqref{eq:stress-fixed} gives it on creases since
\(\eta^{\mathrm s}\le B_e\nu^{\mathrm s}\). Smooth sites send
nothing to \(p\).

We will also need a lower bound at a pin whose mates lie in \(z\ge0\).
In horizontal coordinates with origin at that pin, let the two
directions toward the other pins be \(m_\pm=(\pm1/2,R,0)\).
Let \(n=(\xi,v,z)\) be another mate direction, and put
\(q=3-2\sqrt3v\). Then
\[
 |n-m_+|^2+|n-m_-|^2=1+q,\qquad |\xi|\le(1-q)/2 .
\]
If \(q>0\), the spherical triangle \(T\) on the three directions gives
\begin{equation}\label{eq:vector-bound}
 \Sigma_i=\int_{D_{p_i}} n_z\,\dd\sigma(n)
 \ge \int_T n_z\,\dd\sigma(n)\ge\pi q/18 .
\end{equation}
Indeed, orient the triangle so the boundary goes from \(m_+\)
to \(m_-\). The vertical components of the three successive cross
products are \(R,-v/2-R\xi,-v/2+R\xi\). The last two are nonpositive.
In \eqref{eq:roof-area} the multiplier on each cross product is
\(\theta/(2\sin\theta)\), largest on the first side. Replacing all
three by that largest value gives
\(\pi(R-v)/(6R)=\pi q/18\).

\subsection{Removing the arc from the upper half-space}

If \(D\) is low, we must still account for the moment it uses.
The next estimate relates its area and deficit. It will also control
the far endpoints of the arms when only the three pins are high.

\begin{lemma}\label{lem:lowvertex}
Let \(D\) be a low vertex and write \(w=\Omega_D\),
\(\ell=Bw-\eta_D\). If \(\eta_D>1.1194w\), then \(D\) admits
a \(.54\)-triple. Whenever \(D\) admits such a triple,
\begin{equation}\label{eq:diamond-low}
 v:=w-.30888\ge0,\qquad \ell\ge .00270-.043v.
\end{equation}
\end{lemma}

\begin{proof}
Set \(r=.54^2=.2916\). If \(\eta_D>1.1194w\), then
\(1.1194>B_1\) allows us to apply Lemma~\ref{lem:balance}.
The resulting triangle at \(D\) has \(q>r\) by \eqref{eq:roof-remainder} and
\eqref{eq:roof-trial}, since \(u(r)/o(r)<1.1194\).
Its corners give the required triple. Now take any \(.54\)-triple at \(D\).
Its spherical area gives \(w\ge o(r)>.30888\) by Lemma~\ref{lem:simplex}.
If \(\eta_D\le1.1194w\), then \(\ell\ge.00879w>.00270\).
Otherwise use the balancing triangle just found.
For \(q\ge q_0=.4489\), \(w\ge o(q_0)>.38088\), so the proposed
lower bound is negative. For \(r<q<q_0\), convexity in
\eqref{eq:roof-simplex} and \(\mathcal J_B(1,1,q_0)<0\) give
\[
 \ell\ge -S_T
 \ge [B o(r)-u(r)]\,\frac{q_0-q}{q_0-r}
 > .00270\,\frac{q_0-q}{q_0-r}.
\]
In passing from \(\mathcal J_B\) to \(S_T\) we used the lower bound
\(\sqrt{r(3-r)}/2\) on the determinant, since the integral is negative.
Finally Lemma~\ref{lem:profile} gives \(v\ge o(q)-o(r)\ge.408(q-r)\),
and \(.00270/[.408(q_0-r)]<.043\).
\end{proof}

\begin{proposition}\label{prop:diamond}
Suppose \(K\) has no regular unit tetrahedron. The four sites in
\eqref{eq:diamond-pins} cannot contain all the high vertices if
\(C,D\) are both high. If \(H=\{A_-,A_+,C\}\), then \(D\) admits no
\(.54\)-triple.
\end{proposition}

\begin{proof}
Suppose one of these two configurations occurs. In the first, exchange
\(C,D\) if necessary so that \(S_C\ge S_D\). Write \(x=1-d\), and
let \(\chi=s-.03880\) as in Section~\ref{sec:projection}. Since
\(H\subseteq\{A_-,A_+,C,D\}\) and \(|H|\ge3\) by
Lemma~\ref{lem:count}, at least one backer is high. Thus \(P(d)>0\) in
Lemma~\ref{lem:diamond-caps}, and the sum of the surpluses of the
high backers is at most \(2P(d)\) even if only one is high. This leaves
\begin{equation}\label{eq:diamond-end-reserve}
 S_C+\max(0,S_D)\ge .01244+.108x+\chi .
\end{equation}

Take the unit triangle \(A_-A_+C\) as the horizontal plane, with
\(D\) above it. We estimate the vertical pressure \(\Sigma_C\)
received by \(C\). All its mates have nonnegative height, so
\(\Sigma_C=\int_{z_y>0}z_y\,\Lambda(\dd y,\{C\})\) by symmetry.
For a lower bound use the transverse mate of Lemma~\ref{lem:deep}
in \eqref{eq:vector-bound}. For an upper bound first remove \(D\)
and the open arc \(CD\) from the positive half-space. Their
distances from \(C\) are at most \(d<1\), so no return to \(C\)
is lost. These deletions remove respectively \(Z(d)\eta_D\) and
\[
 \int_0^\gamma 2h_*R^2\sin\phi\,\dd\phi=h_*d^2
\]
from the positive first moment. The open arc has pure speed
pressure by \eqref{eq:stress-two-fixed}, so its contribution also
comes off the speed moment. The vertex \(D\) contributes only to
the first integral. All remaining positive-height sites are outside
\(H\). Apply \eqref{eq:one-return} there with weight \(z_y\),
using Lemma~\ref{lem:projection} and \(\int z_y\,\dd\Delta\le H_0\chi\)
on this set. Thus
\begin{align}
 .1745(.4489+28S_C)&<\Sigma_C \notag\\
 &\le\alpha(A_\circ-Z(d)\eta_D-h_*d^2+H_0\chi)
      +\alpha_{\mathrm s}(.19978-h_*d^2)\notag\\
 &<.27659-.3504(.8164-.57x)\eta_D
       -.03005(1-2x)+.287\chi .
 \label{eq:diamond-moment}
\end{align}
Here \(\alpha>.3504\), \(\alpha A_\circ+.19978\alpha_{\mathrm s}<.27659\),
\((\alpha+\alpha_{\mathrm s})h_*>.03005\) and \(\alpha H_0<.287\).

\emph{Both ends high.}
We have \(\eta_D\ge1.12819(.3808+8.81 S_D)+S_D\).
After substitution, the first line of \eqref{eq:diamond-moment}
minus the last exceeds
\[
 -.0454+4.886 S_C+3.129 S_D-.189x-.287\chi ,
\]
where \(S_D<.01932\) bounds the coefficient of \(xS_D\).
Since \(S_C\ge S_D>0\), the two surplus terms together are at
least \(4(S_C+S_D)\). By \eqref{eq:diamond-end-reserve} the
difference thus exceeds \(.00436+.243x+3.713\chi>0\), a contradiction.

\emph{Only \(C\) high among the ends.}
Now \(D\) is low and admits a \(.54\)-triple by assumption.
Use \(w,v,\ell\) from Lemma~\ref{lem:lowvertex}. Since \(D\notin H\),
\eqref{eq:total-surplus} gives \(\ell\le\chi\).
Insert \(\eta_D\ge1.12819(.30888+v)-\chi\) and
\eqref{eq:diamond-end-reserve} in \eqref{eq:diamond-moment}.
Using \(x<.10\), the first line minus the last is greater than
\[
 -.00774+.397x+.300v+4.312\chi
 \ \ge\ .0039024+.397x+.114584v>0,
\]
since \(\chi\ge\ell\ge.00270-.043v\) by \eqref{eq:diamond-low}.
This contradiction proves the proposition.
\end{proof}

\begin{corollary}\label{lem:deficit}
Suppose the high vertices are the three pins of a unit triangle and
\(K\) has no regular unit tetrahedron. Every other common mate \(D\)
of two pins satisfies, with \(w=\Omega_D\),
\begin{equation}\label{eq:triangle-deficit}
 \eta_D\le1.1194w,\qquad
 Bw-\eta_D\ge m(w):=\max\{.00879w,\ .02359w-.005872\}.
\end{equation}
\end{corollary}

\begin{proof}
If \(D\) is not a vertex, both masses vanish. Otherwise label
the two pins \(A_\pm\) and the third \(C\). We have \(0<|C-D|<1\)
since equality at one would complete a regular tetrahedron. Thus
Proposition~\ref{prop:diamond} excludes a \(.54\)-triple at \(D\),
and Lemma~\ref{lem:lowvertex} gives \(\eta_D\le1.1194w\). This gives the first
linear bound for the deficit. For the second we need only consider
\(\eta_D>B_1 w\). Its balancing triangle has \(0<q<r=.2916\), so
\[
 \eta_D-B_1w
 \le U-B_1O\le E_{\rm det}(r)\mathcal J_{B_1}(1,1,r)
 < .571132\cdot .0102802<.005872
\]
by \eqref{eq:roof-determinants}--\eqref{eq:roof-u}.
Now use \(B-B_1>.02359\).
\end{proof}

% sections/pendant.tex
\section{A triangle with a pendant edge}\label{sec:pendant}

In the middle panel of Figure~\ref{fig:graphs}, \(D\) lies above
the unit triangle \(AB'C\) and touches only \(A\) among the pins.
Except for \(DA\), every diameter through \(D\) reaches below the
plane. We shall count returns to \(D\) from below and to \(B',C\)
from above. The same point \(D\) that requires pressure from below
also limits how far the mate disks of \(B',C\) can extend below
the plane. This forces much of their pressure to come from above.

\begin{proposition}\label{prop:pendant}
Suppose \(K\) contains no regular unit tetrahedron. There cannot be
four solid sites \(A,B',C,D\), with full high set either
\(\{A,B',C,D\}\) or \(\{B',C,D\}\), whose only unit pairs are
\[
 AB',\qquad AC,\qquad B'C,\qquad AD.
\]
\end{proposition}

Retain the constants in \eqref{eq:graphs-constants}. To distinguish
the surface area from the pin \(A\), denote it by \(\mathcal A\). Put
\[
 \mathcal P=\{A,B',C,D\},\qquad x=\sum_{i\in\mathcal P}\Omega_i,
 \qquad s_{\mathcal P}=\sum_{i\in\mathcal P}S_i .
\]
Unlike the sum over \(H\), \(s_{\mathcal P}\) includes
\(S_A=\eta_A-B\Omega_A\) even when \(A\) is low.
All vertices outside \(\mathcal P\) are low. The deficit identity and
Lemmas~\ref{lem:count} and~\ref{lem:creases} therefore give
\begin{equation}\label{eq:pendant-speed}
 s_{\mathcal P}>G+.0041\Pi,\qquad \Pi<.390.
\end{equation}
Indeed \(s_{\mathcal P}=T-B\mathcal A+(B\nu-\eta)(\mathcal P^c)\), and the
speed component contributes at least \(.0041\Pi\) to the last term.
The second bound follows from \eqref{eq:cycleu-budget}.
At every high site, \(0<S_i<S_0\) and \(\Omega_i\ge o+bS_i\).
Write \(q_i\) for the parameter of a chosen balancing triangle there.

\subsection{The lower parts of the two disks}

Place \(A,B',C\) in the horizontal plane. If \(D\) lay in this plane,
then \(|AD|=1\) would put it on the open Reuleaux arc from \(B'\)
to \(C\) centered at \(A\). Its only mate would be \(A\), by the proof
of Lemma~\ref{lem:cut}, contradicting solidity. Orient the vertical
axis so that \(D\) has height \(h_D>0\).
Denote the parts of \(\Gamma\) strictly above and below this plane by
\(\Gamma^+,\Gamma^-\). Write
\(\Lambda(i,E)=\Lambda(\{i\}\times E)\) for pressure from \(i\)
to a set \(E\) of sites. Put
\(\Omega^-=\Omega_{B'}^-+\Omega_C^-\), where the minus sign denotes
the lower part of the inward mate disk. Diameters avoiding the
three pins cross their plane strictly, by Lemma~\ref{lem:cut}.
Planar nonpins have only their arc-center mate and carry no pressure,
by the mixed-load exclusion in Proposition~\ref{prop:stress}.

Here is the geometric estimate used throughout. Set
\(R=\sqrt3/2\). For any upper unit mate \(Z\) of
\(A\), of height \(h\), write
\(e_i=1-|Z-i|^2\), \(i=B',C\), and \(u=e_{B'}+e_C\). Then
\begin{equation}\label{eq:pendant-wings}
 \begin{split}
 3h^2&=2-u-e_{B'}^2-e_C^2+e_{B'}e_C,\\
 h\Omega^-&\le G_1(u):=
 (2-u)\left(\frac1{4\sqrt3}-\frac{\pi/3-R}{2}\right)
                         +\frac{u}{2\sqrt3}.
 \end{split}
\end{equation}
At \(i=B'\) or \(C\), take the first horizontal axis toward \(A\)
and the second toward the side containing the other pin \(j\).
Subtracting squared distances to the pins gives the coordinates of \(Z-i\),
\[
 X_i=(1-e_i)/2,\qquad
 Y_i=(1+2e_j-e_i)/(2\sqrt3),\qquad h,
 \qquad \{i,j\}=\{B',C\}.
\]
A lower mate direction has coordinates
\((\sqrt{1-t^2}\cos\phi,\sqrt{1-t^2}\sin\phi,-t)\),
where \(0\le\phi\le\pi/3\), \(t\ge0\), by the two pin constraints.
The unit ball centered at \(Z\) bounds the depth of this direction.
Since \(X_i,Y_i\ge0\),
\[
 ht\le \sqrt{1-t^2}(X_i\cos\phi+Y_i\sin\phi)-X_i
    \le Y_i\sin\phi-X_i(1-\cos\phi).
\]
The equatorial seam belongs to the disk, so each meridian is an
interval starting at \(t=0\). Integrate the bound for its other endpoint
using the area element \(dt\,d\phi\). Thus
\begin{equation}\label{eq:pendant-one-wing}
 h\Omega_i^-
 \le I_i:=\frac{1+2e_j-e_i}{4\sqrt3}
                    -\frac{1-e_i}{2}(\pi/3-R).
\end{equation}
Figure~\ref{fig:pendant} shows this integral for \(Z=D\).
Adding the two bounds gives the second line of
\eqref{eq:pendant-wings}. The first follows by squaring the
coordinates of \(Z-i\).

\begin{figure}[htb]
\centering
% figures/pendant.tex
% Along B'C use A=(R,0), D=(sqrt(3)/8,sqrt(37)/8) in (y,z).
% Both squared-distance defects equal 1/8, so X_i=7/16 and Y_i=3sqrt(3)/16.
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\begin{scope}[shift={(-5.75,-1.06)},x=3.2cm,y=3.2cm]
 \pgfmathsetmacro{\rbase}{sqrt(3)/2}
 \coordinate (o) at (0,0);
 \coordinate (a) at (\rbase,0);
 \coordinate (d) at ({sqrt(3)/8},{sqrt(37)/8});
 \draw[black!50] (-.12,0)--(1.09,0);
 \draw[navy,thick] (o)--(a)--(d);
 \draw[dashed,thin,navy] (d)--(d|-o) node[midway,left] {$h_D$};
 \draw[rust,very thick] (a) arc[start angle=0,end angle=28,radius=\rbase]
   node[right] {arm};
 \fill[navy] (d) circle (1.6pt) node[above] {$D$}
   (a) circle (1.6pt) node[below] {$A$}
   (o) circle (1.6pt) node[below] {$B',C$};
\end{scope}
\begin{scope}[shift={(.93,.99)},x=4.85cm,y=-17cm]
 \fill[teal!12] (0,0) -- plot[domain=0:1,samples=72]
  (\x,{(3*sqrt(3)*sin(60*\x)-7*(1-cos(60*\x)))/16})
  -- (1,0) -- cycle;
 \draw[navy,dashed,thin] (1,0)--(1,.0625);
 \draw[teal,very thick] plot[domain=0:1,samples=72]
  (\x,{(3*sqrt(3)*sin(60*\x)-7*(1-cos(60*\x)))/16});
 \draw[navy,thin,dashed] (.31,0)--(.31,{(3*sqrt(3)*sin(18.6)-7*(1-cos(18.6)))/16});
 \draw[->,>=Latex] (0,0)--(1.14,0) node[right] {$\phi$};
 \draw[->,>=Latex] (0,0)--(0,.133) node[left] {$ht$};
 \draw[thin] (0,.0625)--(-.024,.0625) node[left,inner sep=1.5pt,font=\footnotesize] {$1/16$};
 \node[above left,inner sep=2pt] at (0,0) {$0$};
 \node[above,inner sep=2pt] at (.31,0) {$\phi_0$};
 \node[above,inner sep=2pt] at (1,0) {$\pi/3$};
 \node[teal!72!black] at (.65,.046) {$I_i$};
 \node[below=2pt,inner sep=1pt] at (.61,.108) {$Y_i\sin\phi-X_i(1-\cos\phi)$};
\end{scope}
\end{tikzpicture}\par

\caption{The view along \(B'C\) (left) shows \(AD\) and a possible
arm from \(A\). At \(i=B'\) or \(C\) (right), \(\phi\) is measured
from the direction toward \(A\). The enlarged vertical scale shows
\(ht\) increasing downwards. The dashed segment at \(\phi_0\)
bounds \(ht\) on that meridian. Thus the shaded area \(I_i\)
bounds \(h\Omega_i^-\) from above. Here \(Z=D\), \(h=h_D\)
and \(e_{B'}=e_C=1/8\).}
\label{fig:pendant}
\end{figure}

If \(A\) is high, put \(z_i=S_i/S_0\). Lemma~\ref{lem:separate}
gives
\[
 e_i<.4524,\qquad
 e_{B'}+e_C\le .38+.29z_A<.67\qquad(Z=D).
\]
For the latter inequality, use its interpolated defect bound and
\((1-z_{B'}-z_D)_++(1-z_C-z_D)_+\le z_A\), which follows from
\(\sum z_i>2\) and \(0<z_i<1\).
The expression for \(h^2\) in \eqref{eq:pendant-wings} decreases
in either defect. At fixed sum its minimum occurs at an endpoint.
Its worst pair is therefore \((.4524,.2176)\). Since \(G_1\)
increases, this proves
\begin{equation}\label{eq:pendant-height}
 h_D>.626,\qquad G_1(e_{B'}+e_C)<.265,\qquad \Omega^-<.424.
\end{equation}
If \(A\) is low, the three-high separation in
Lemma~\ref{lem:separate} gives \(e_{B'},e_C<.19\). Consequently
\begin{equation}\label{eq:pendant-low}
 h_D>.726,\qquad \Omega^-<.272,\qquad \Omega_A\ge o(.62)>.444.
\end{equation}
For the last bound, the three actual mate directions
\(B'-A,C-A,D-A\) span a triangle in \(D_A\) with parameter
\(1-e_{B'}-e_C>.62\). Lemma~\ref{lem:simplex} bounds its area
from below without any surplus assumption at \(A\).

We next bound the pressure returned to \(B'\) and \(C\)
from the upper half-space. We claim that
\begin{equation}\label{eq:pendant-one-side}
 \Lambda(i,\Gamma^+)\ge(B_--c_2)\Omega_i+S_i-.353\Omega_i^-,
 \qquad i=B',C.
\end{equation}
At \(i\), let the two horizontal pin directions be
\((\pm1/2,R,0)\). Every mate direction \((\xi,v,t)\) satisfies
\(v\ge(1+|\xi|)/\sqrt3\).
For a lower mate, \(|t|\le1-h_D<.374\). With
\(u=2(\sqrt3v-1)\), the sphere equation and \(|\xi|\le u/2\)
give \(t^2\ge(2-u-u^2)/3\), so \(u>.8\).
Reflect just the closed lower part of the disk. It lies in the
general region of Lemma~\ref{lem:deep} with \(a=.4\), so every
triple there has squared-chord sum at most \(2.2\).

The equator has zero spherical area but may carry pressure.
To include that pressure, apply Lemma~\ref{lem:roof} with data one
on the closed lower disk and zero on the open upper disk.
The linear function \(v/R-t/\sqrt6\) majorizes these data, with
equality only at the two pin directions. For \(t>0\) positivity
follows from \(v\ge1/\sqrt3\). For \(t\le0\) we need
\((1-u)/3\le |t|/\sqrt6\). This is immediate for \(u\ge1\)
and strict for \(.8<u<1\) by the bound on \(t^2\).
Equality forces \(u=1,t=0\), hence \(|\xi|=1/2\).

Include both pin directions in every finite sample. In the gnomonic
plane the equator cuts the sample polygon precisely in their chord,
since the pin constraints make them the extreme equatorial directions.
The majorizing form exposes exactly the lifted chord, since
only the two pins give equality. Over every point of the chord
the upper boundary of the convex hull must therefore coincide
with this edge. A face crossing it would meet the supporting plane
in its relative interior and hence lie in that plane, which is
impossible for a two-dimensional face. We can thus triangulate
the halves separately without adding equatorial corners.
Lower triangles have \(q\le .2\), hence mean roof at most \(B\)
by Lemma~\ref{lem:simplex} and \(\mathcal J_B(1,1,.4489)<0\).
An upper triangle can be marked only at these two pin directions,
so its mean is at most \(c_2\) by the proof of Lemma~\ref{lem:marks}.
Passing to the limit in Lemma~\ref{lem:roof} now yields
\(\eta_i-\Lambda(i,\Gamma^+)\le B\Omega_i^-+c_2\Omega_i^+\).
Since \(B-c_2<.353\), this proves \eqref{eq:pendant-one-side}.

If \(B',C\) have a common mate other than \(A\), they can both
receive pressure from the same upper site. We shall need a sharper
bound on \(\Omega^-\) in this case. By Lemma~\ref{lem:cut} their
arm issues from \(A\), placing all mates of \(A\) on its side of
the plane. The mate \(D\) fixes this as the upper side, and all
other arms are on that side too.
When \(A\) is high, let \(k\in\{1,2,3\}\) be the number of arms.
Then
\begin{equation}\label{eq:pendant-arm-wings}
 \Omega^-<\ell_k\ (k=1,2),\qquad \Omega^-=\ell_3=0,
 \qquad(\ell_1,\ell_2)=(.314,.295).
\end{equation}
For \(k=1\), let \(q_A\) be the parameter of the balancing
triangle at \(A\). Lemma~\ref{lem:deep} gives an upper mate
with \(u\le1-q_A<1\). Since \(e_{B'}^2+e_C^2-e_{B'}e_C\le u^2\),
\eqref{eq:pendant-wings} gives \(3h^2\ge2-u-u^2\ge q_A(3-q_A)>0\).
Hence
\[
 \Omega^-\le L(q_A),\qquad
 L(q)=G_1(1-q)\sqrt{\frac3{q(3-q)}}.
\]
This function decreases on \((0,1]\).
If \(z_A\ge.2\), the affine profile gives
\(q_A\ge.4489+.5511z_A>.559\). If \(z_A\le.2\), take \(Z=D\)
in \eqref{eq:pendant-wings} and use \(L(1-u)\) instead.
The actual triangle at \(A\) then has parameter
\(1-u\ge.62-.29z_A\ge.562\).
In either case \(\Omega^-<L(.559)<.314\).
For \(k=2\), one of \(B',C\) issues an arm and has zero lower area.
For the other, use \eqref{eq:pendant-one-wing} with \(Z=D\).
Its numerator decreases in \(e_i\) and increases in \(e_j\), so
\[
 h_D\Omega^-\le\frac{1+2(.4524)}{4\sqrt3}-\frac{\pi/3-R}{2}
       <.18435<.626(.295).
\]
For \(k=3\), both lower areas vanish.

\subsection{The area required by crease pressure}

The upper arms allow two pins to share a source of pressure.
Below the plane, a crease can send half its speed pressure to \(D\).
In the case of four high vertices we will need the area required
by each of these contributions. For the lower creases the key is
that their directions at \(D\) run along the boundary of its disk.

\begin{lemma}\label{lem:pendant-speed-area}
Let \(p\) be high, and let \(J\) be the full speed pressure on any
Borel family of creases having \(p\) as an endpoint mate. Then
\begin{equation}\label{eq:pendant-speed-area}
 \Omega_p\ge o+bS_p+.136J-.0053.
\end{equation}
\end{lemma}

\begin{proof}
Translate the chosen sites by \(-p\). Their directions lie on
\(\partial D_p\) by the wedge observation. This translation is
injective and preserves arclength. Write \(\dd J\) for the
translated speed measure. Then
\[
 \dd J\le \rho_{\rm c}\,\dd\mathcal H^1|_{\partial D_p},
 \qquad \rho_{\rm c}=.121,\qquad
 \dd\mu_p\ge\tfrac12\dd J .
\]
The first bound follows from \eqref{eq:stress-speed} and
\(2\psi(\pi/3)<.121\). For the second, the first density in
\eqref{eq:stress-fixed-densities} contains half the speed load
and a nonnegative remainder. Use symmetry to count it at \(p\).
Let \(T\) be the balancing triangle, \(O=|T|\),
\(E=\Omega_p-O\), and \(g=z\cdot n/d-1\), where
\(z\cdot n=d\) is its supporting plane.
Using the affine profile for \(S_T\) and the axial loss
\eqref{eq:roof-axial-loss}, we get
\[
 \Omega_p=O+E\ge o+bS_T+E
          \ge o+bS_p+E+\frac b2\int g\dd J.
\]
Thus, with \(\tau=.136\), it suffices to bound
\(\int(\tau-bg/2)_+\dd J\) by \(E+.0053\).
Since the integrand is nonnegative, we can use the arclength
bound on the entire boundary for any Borel family in the lemma.

Project to the supporting plane, writing
\[
 n=\frac{dz+X}{\sqrt{d^2+|X|^2}},\qquad
 |X|\le r=\sqrt{1-d^2}<.578,\qquad d\ge\sqrt{2/3}>.816.
\]
The inverse map has maximal stretch at most \(1/d\) and area
density \(d/(d^2+|X|^2)^{3/2}\ge d\). The projected disk is
convex and contains the inscribed triangle. Its interior contains
the center \(X=0\) of the circle, which lies inside the triangle
by Lemma~\ref{lem:balance}. Thus the three circular segments
outside the triangle have disjoint interiors. Along the chord
of each segment the projected disk has an outer boundary given
by a concave graph
\((t,h+f(t))\), \(-l\le t\le l\), \(f\ge0\),
\(f(\pm l)=0\), \(h=\sqrt{r^2-l^2}\).
Indeed, the disk contains the chord and lies in the circle, so
\(0\le f(t)\le\sqrt{r^2-t^2}-h\). Since \(h>0\), the circle has finite
endpoint slopes \(\pm l/h\). Concavity therefore bounds the slopes
of \(f\) in absolute value by \(l/h\).
If \(E_j\) is the spherical area of the disk beyond this chord, then
\[
 \sum_j E_j=E,\qquad \int f\dd t\le E_j/d,\qquad
 \int|\dd f|=2\max f\le2E_j/(dl).
\]
The variation bound follows by integrating the tent under the graph.
Projection fixes the corners, so the three half-chords are
\(\sqrt{t_j}/2\) for the squared sides \(t_j\). We have \(l>.335\) and
\(\sum 1/l\le4+2/.67\) by maximizing the convex reciprocal-square-root
sum on the squared-side simplex \(t_1+t_2+t_3\ge2+.4489\),
\(t_i\le1\).

Put \(v=b/4\). Along the graph,
\(g=(d^2+|X|^2)^{-1/2}-1\ge(r^2-|X|^2)/2\).
Since \(r^2-|X|^2=l^2-t^2-(2h+f)f\) and \(2h+f\le r+h\),
\[
 (\tau-bg/2)_+
 \le(\tau-v(l^2-t^2))_++v(r+h)f(t).
\]
Bound planar arclength by \(\dd t+|\dd f|\). Use the displayed
estimate for \(\dd t\) and the bound \(\tau\) for \(|\dd f|\).
After multiplication by \(\rho_{\rm c}/d\), the terms involving
\(f\) and its variation contribute at most
\[
 \frac{\rho_{\rm c}}{d^2}\left(\frac{2\tau}{l}+v(r+h)\right)E_j
 \le .62E_j.
\]
The coefficient is strictly less than \(.62\). If \(E_j=0\),
then \(f\equiv0\), but the integral along the flat chord still
has to be counted near its ends.
On the support of the remaining term,
\(|t|/l\ge\sqrt{1-\tau/(v(.335)^2)}>.66\).
Hence \(l^2-t^2\ge1.66l(l-|t|)\) there, and two linear tents give
\[
 \int_{-l}^l(\tau-v(l^2-t^2))_+\dd t
 \le\frac{\tau^2}{1.66vl}.
\]
Summing this arclength contribution over the three chords gives at most
\[
 \frac{.121}{.816}\frac{(.136)^2}{1.66(8.81/4)}
                \left(4+\frac2{.67}\right)<.00524.
\]
Hence the integral is at most \(.62E+.00524<E+.0053\), as required.
\end{proof}

For the upper arms suppose \emph{all three pins are high}.
An open arm of angle \(\gamma_i>0\) has pressure
\(M_i\le .1046\gamma_i\) by \eqref{eq:common-mass}.
Lemma~\ref{lem:arcloss} gives an extra area of at least
\(\gamma_i^3/32>27M_i^3\) at each of its two backers. At any
one pin these segments lie outside its balancing triangle and
have disjoint interiors. Thus \(k\ge1\) arms of total pressure
\(M=\sum_i M_i\) add at least \(54\sum_i M_i^3\ge54M^3/k^2\)
to the sum of the three affine area bounds.

\subsection{Counting returns on the two sides}

First suppose the pair \(B',C\) has no arm. It then has no common
mate other than \(A\), by Lemma~\ref{lem:cut}.
Count
\[
 X=\Lambda(D,\Gamma^-)+\Lambda(B',\Gamma^+)+\Lambda(C,\Gamma^+).
\]
By symmetry we can count at the exterior sites. Each has at most
one counted mate, either \(D\) from below or one of \(B',C\) from
above. Partition the sites by that mate, using the Borel condition
of unit distance. Apply \eqref{eq:one-return} on each part and add.
This gives
\[
 X\le C_1(\mathcal A-x)+\alpha_{\mathrm s}\Pi
   \le c_1(A_0-x)+.1481\Pi .
\]
At \(D\) subtract its only pin atom, bounded by \(c_1\Omega_D\),
and apply \eqref{eq:pendant-one-side} at the other two vertices.
With \(N=B_--c_2+c_1\), the result is
\begin{equation}\label{eq:pendant-no-arm}
 c_1\Omega_A+N(\Omega_{B'}+\Omega_C)+B_-\Omega_D+s_{\mathcal P}-S_A
 \le c_1A_0+.1481\Pi+.353\Omega^-.
\end{equation}
If \(A\) is high, the affine area bounds, \(S_A\le S_0\),
\(S_D\ge0\), and \eqref{eq:pendant-speed} give the lower bound
\[
 (c_1+2N+B_-)o+(1+Nb)G+(c_1b-1-Nb)S_0-c_1A_0
       +[.0041(1+Nb)-.1481](.390)>.1593
\]
for the left side minus the first two terms on the right.
The coefficients of \(S_A\) and \(\Pi\) here are negative, and
the discarded extra coefficient of \(S_D\) is positive.
But \(.353\Omega^-<.353(.424)<.1497\).
If \(A\) is low, use \(\Omega_A>.444\), the three high-area
bounds, and \(s_{\mathcal P}-S_A\ge s_{\mathcal P}\). The corresponding lower bound is
\[
 c_1(.444)+(2N+B_-)o+(1+Nb)G-c_1A_0
       +[.0041(1+Nb)-.1481](.390)>.2636,
\]
whereas \(.353\Omega^-<.353(.272)<.0961\). Both are impossible.

Now suppose the pair \(B',C\) has an arm. All mates of \(A\)
lie in the closed upper half-space. We weight the return to \(D\)
by \(r_0=1.961\), just below \(c_2/c_1\), so that one marked
direction below the plane costs at most as much as two above. Count
\[
 X=\Lambda(A,\Gamma^+\setminus\{D\})+\Lambda(B',\Gamma^+)+\Lambda(C,\Gamma^+)
                              +r_0\Lambda(D,\Gamma^-).
\]
Every return is exterior. Above the plane a supplier has at most
two of the three pins as mates, since three would give a regular
tetrahedron. Below it only \(D\) is counted. Partition again by
the set of counted mates. The vertex contributions cost at most
\(c_2\) times their area, since \(r_0c_1<c_2\). The same holds
for the remainder on creases by \eqref{eq:stress-fixed}, since a
crease with two fixed pin mates has zero remainder by
\eqref{eq:stress-two-fixed}. The speed part returns at most its
full mass above and at most the fraction \(r_0/2<1\) below.
It uses at least \(\Pi/B_e\) in area, so
\[
 X\le c_2(A_0-x-\Pi/B_e)+\Pi\le c_2(A_0-x)+.310\Pi.
\]
For a lower bound use \eqref{eq:pendant-one-side} at \(B',C\).
At \(A\) subtract at most \(c_2\Omega_A\) for its two planar
atoms, and subtract \(\lambda_{AD}\). At \(D\) subtract
\(r_0\lambda_{AD}\). Summing before estimating the shared atom gives
\[
\begin{aligned}
 X\ge{} &(B_--c_2)x+s_{\mathcal P}-.353\Omega^-\\
         &+((r_0-1)B_-+c_2)\Omega_D+(r_0-1)S_D-(r_0+1)\lambda_{AD}.
\end{aligned}
\]
Symmetry gives \(\lambda_{AD}\le c_1\Omega_D\). Since \(S_D>0\) and
\((r_0-1)B_-+c_2-(r_0+1)c_1>.688\), we obtain
\begin{equation}\label{eq:pendant-weighted}
 B_- x+s_{\mathcal P}+.688\Omega_D
 \le c_2A_0+.310\Pi+.353\Omega^-.
\end{equation}
The surplus \(S_A\) has been retained exactly once, so this
inequality also holds when \(A\) is low.
In that case \eqref{eq:pendant-low} gives
\(x>.444+3o+bs_{\mathcal P}\), since \(S_A\le0\).
Using \(\Omega_D\ge o\) and \eqref{eq:pendant-speed} in
\eqref{eq:pendant-weighted} requires
\[
 \begin{split}
 &B_-(.444+3o+bG)+G+.688o-c_2A_0\\
 &\hspace{12mm}+[.0041(1+B_- b)-.310](.390)
       \le .353\Omega^-.
 \end{split}
\]
Its left side exceeds \(.09740\), while its right side is less
than \(.353(.272)=.096016\).

It remains that all four sites are high. To sharpen the speed
estimate, let \(M\) be the speed pressure on the \(k\) open arms
and \(J\) that on creases with endpoint mate \(D\).
The arms lie above the plane and the latter creases below it,
by Lemma~\ref{lem:cut}. Put \(W=\Pi-M-J\ge0\).
These three parts return at most the respective fractions
\(1,r_0/2,1/2\) to the weighted count. Indeed the arms account
for all creases with two upper pin mates. The endpoints
have zero speed mass. The upper bound for \(X\) therefore improves
by \(.0195J+.5W\), and so does \eqref{eq:pendant-weighted}.
Each arm now has two high backers among the pins. Apply the
doubled area estimate there and Lemma~\ref{lem:pendant-speed-area}
at the distinct site \(D\). Since \(\Omega_D\) occurs both in \(x\)
and separately in \eqref{eq:pendant-weighted}, the gain
\(.136J-.0053\) has total coefficient \(B_-+.688\). We use
\[
 x\ge4o+bs_{\mathcal P}+\frac{54}{k^2}M^3+.136J-.0053,
 \qquad \Omega_D\ge o+.136J-.0053.
\]
Substitute these bounds, \eqref{eq:pendant-speed}, and
\eqref{eq:pendant-arm-wings} into the improved inequality. Its
left-minus-right difference is at least
\[
 C_k+\frac{54B_-}{k^2}M^3-.26515M
       +.00135J+(.5-.26515)W,
\]
where
\[
 C_k=B_-(4o+bG)+G+.688o-c_2A_0
              -.353\ell_k-(B_-+.688)(.0053).
\]
Here \(.310-.0041(1+bB_-)<.26515\), and
\(.136(B_-+.688)+.0195-.26515>.00135\).
Only \(M\) can give a negative contribution.
For \(v,d>0\), \(\max_{t\ge0}(dt-vt^3)=\frac{2d}{3}
\sqrt{d/(3v)}\). With \(d=.26515\), the needed bounds are
\[
 \begin{array}{cccc}\toprule
k&1&2&3\\ \midrule
 C_k\text{ greater than}&.00904&.01575&.11988\\
 \displaystyle\max_{M\ge0}\left(.26515M-\frac{54B_-}{k^2}M^3\right)
       \text{ less than}&.00674&.01347&.02020\\ \bottomrule
\end{array}
\]
Every difference is positive. This contradiction proves
Proposition~\ref{prop:pendant}.\hfill\(\square\)\par

% sections/triangle.tex
\section{Three high vertices on a unit triangle}\label{sec:triangle}

Only the last configuration in Figure~\ref{fig:graphs} remains.
The three pins \(q_1,q_2,q_3\) of a unit triangle form the whole
high set \(H\), and there is no regular unit tetrahedron.
A common mate of two pins, other than the third, produces an arm
issuing from that third pin by Lemma~\ref{lem:cut}. Put the triangle
in \(z=0\), with all arms above the plane. If there are none, either
orientation will do.

Figure~\ref{fig:arms} shows the three possible arms. The dots in
that figure mark positions. In the present case only the three pins
are high.

We use the projection estimate twice. First count the vertical
moment returned to all three pins. An arm helps supply this moment
because its points can send pressure to both backers. Now suppose
one arm is absent and count only what its two backers receive.
No exterior site can contribute to both of them. We shall see
that the remaining arms cannot meet both requirements.

\begin{proposition}\label{prop:arms}
Under these assumptions all three arms are present.
\end{proposition}

Retain \(R=\sqrt3/2\), \(A_\circ,H_0,\alpha,\alpha_{\mathrm s}\) from
\eqref{eq:triangle-constants} and \(h_*=\psi(\pi/3)\) from
\eqref{eq:stress-constants}. If an arm issues from \(q_i\), denote
its angle by \(t_i\) and its far endpoint by \(D_i\). Put
\[
 0<t_i<\theta_0,\qquad
 z_i=R\sin t_i,\qquad d_i^2=\tfrac32(1-\cos t_i),\qquad
 w_i=\Omega_{D_i}.
\]
Corollary~\ref{lem:deficit} applies to each such \(D_i\).
If \(D_i\) is not a vertex, both \(w_i\) and its pressure atom vanish.
For instance, arm 3 issues from \(q_3\) and returns pressure to
\(q_1,q_2\). Here \(z_i\) is the endpoint height and \(d_i^2=|D_i-q_i|^2<1\),
since equality would complete a regular tetrahedron. For a missing
arm set \(t_i=z_i=d_i^2=w_i=0\), with no endpoint assigned.
Different arms are disjoint, since a point above the plane touching
all three pins would complete a regular tetrahedron. On an open
arm both endpoint mates are fixed, so by \eqref{eq:stress-two-fixed}
the pressure is entirely speed pressure, with density
\(2h_*R\,\dd t\). At height \(R\sin t\) this gives the mass
and first moment
\begin{equation}\label{eq:triangle-arm-masses}
 2h_*Rt_i,\qquad \int_0^{t_i}2h_*R^2\sin t\,\dd t=h_*d_i^2.
\end{equation}

\subsection{What the pins receive}
Return to sums over the high set alone. Put
\(s=\sum_{i\in H}S_i\), \(x=\sum_{i\in H}\Omega_i\),
\(G=.03880\) and \(\chi=s-G>0\). Set \(\delta=B-B_1=(\pi-3)/6>.02359\) and
\[
 J_i=(C_2-C_1)z_iw_i+h_*d_i^2/2,\qquad
 V_i=\Sigma_i-\alpha E_i .
\]
Here \(\Sigma_i\) and \(E_i\) are the vertical moment and offset of
Section~\ref{sec:projection}. Subtracting \(\alpha E_i\) will cancel
the offset in the projection formula \eqref{eq:triangle-height}.
Since \(\alpha<2-\sqrt{8/3}\), Lemma~\ref{lem:mixed} gives
\(V_i\ge K_*(S_i+\delta\Omega_i)\). We claim
\begin{equation}\label{eq:triangle-full}
 K_*(s+\delta x)\le \sum_i V_i
 \le \alpha A_\circ+\alpha H_0 \chi+\alpha_{\mathrm s}f+\sum_i J_i,
 \qquad f=\int |z|\,\dd\eta^{\mathrm s}.
\end{equation}
By symmetry, \(\sum_i\Sigma_i\) is the moment returned to the pins
from \(H^c\), since pin pairs have zero height. On the sites with
just one pin mate, partition by that mate and apply
\eqref{eq:one-return} with weight \(|z|\) on each Borel part.
Only the arms require an allowance beyond this single return.
At a solid far endpoint the two-mark bound of Lemma~\ref{lem:marks}
increases \(C_1w_i\) to \(C_2w_i\). A nonsolid endpoint has zero
singleton mass.
On an open arm the right side of \eqref{eq:one-return} already
covers half the pressure, since \(\eta^{\mathrm s}\le B_e\nu^{\mathrm s}\).
The other half contributes \(h_*d_i^2/2\) by
\eqref{eq:triangle-arm-masses}. These are the two terms of \(J_i\).
Thus
\[
 \sum_i\Sigma_i\le
 \alpha\int_{H^c}|z|\,(\dd\eta+\dd\Delta)
       +\alpha_{\mathrm s} f+\sum_i J_i .
\]
Use \eqref{eq:triangle-height}, \(|z|\le H_0\) and
\(\Delta(H^c)<\chi\), then subtract \(\alpha\sum_i E_i\) to get
\eqref{eq:triangle-full}.

Suppose now that arm 3 is absent, so \(t_3=0\). The two pins
\(q_1,q_2\) have no common mate other than \(q_3\).
We claim that
\begin{equation}\label{eq:triangle-omission-mixed}
 K_*[S_1+S_2+\delta(\Omega_1+\Omega_2)]
 \le V_1+V_2\le \alpha A_\circ+\alpha H_0 \chi+\alpha_{\mathrm s}f.
\end{equation}
Delete from \(H^c\) all negative-height mates of \(q_3\). None
can be a mate of either \(q_1\) or \(q_2\), since that would give
a downward arm. The integral of \(|z|\) against \(\eta\) on the
deleted set is at least \(\Sigma_3^-\ge E_3\) by symmetry and
\eqref{eq:triangle-offset}. Thus the
remaining absolute moment is at most \(A_\circ+E_1+E_2\).
Apply \eqref{eq:one-return} on the remaining set, partitioned by
which of \(q_1,q_2\) is served. We may keep the full allowances
\(H_0\chi\) and \(f\) for the deficit and speed integrals.
Subtracting \(\alpha(E_1+E_2)\) proves the upper bound with no
\(J_i\) term, even if all arms are absent.

\subsection{The cost of the two remaining arms}
\begin{proof}[Proof of Proposition~\ref{prop:arms}]
Keep the assumption \(t_3=0\). An arm can increase the right
side of \eqref{eq:triangle-full} through \(J_i\), but it also
requires extra area at both backers. We first include this cost
on the left of both moment inequalities.
Use \(o,b,S_0\) from \eqref{eq:graphs-constants}. At each pin \(q_j\)
choose its balancing triangle, with area \(O_j\) and surplus \(S_j^T\).
Lemmas~\ref{lem:profile} and \ref{lem:arcloss} give
\[
 S_j^T\le S_0,\qquad O_j\ge o+bS_j^T,\qquad
 S_j^T-S_j\ge\sum_{i\ne j}P_i,\qquad
 \Omega_j-O_j\ge\sum_{i\ne j}L_i,
\]
where
\[
 P_i=p\,t_i^3,\quad p=\frac{h_*R(1-1.225/2)}{12},\qquad
 L_i=2\arctan\!\left(\tfrac12\tan(t_i/2)\right)-\tfrac12t_i
    \ge\frac{t_i^3}{32}.
\]
The bound for \(L_i\) follows by integrating the derivative estimate
in the proof of Lemma~\ref{lem:arcloss} with \(c=1/2\).
The pressure losses are integrals on disjoint open arms.
The area losses are the circular segments beyond their geodesic
chords, disjoint from the balancing triangle and from each other,
by Lemma~\ref{lem:arcloss}. We combine the extra area with only the
axial estimate for the surplus.

Each remaining arm has one backer among \(q_1,q_2\) and the
other at \(q_3\). Thus it contributes twice to the area estimate
for \(x\), once to that for \(\Omega_1+\Omega_2\), and also limits
\(S_3\) through \(S_3\le S_0-P_1-P_2\). We obtain
\begin{align*}
 x&\ge3o+bs+2\sum_i(L_i+bP_i),\\
 S_1+S_2&\ge s-S_0+P_1+P_2,\\
 \Omega_1+\Omega_2
 &\ge2o+b(S_1+S_2)
    +\sum_{i=1,2}(L_i+bP_i).
\end{align*}
Insert these into \eqref{eq:triangle-full} and
\eqref{eq:triangle-omission-mixed}. Using the exact value of \(\delta\) and rounding outwards gives
\begin{align}
 .1516+6.235\chi+.01175\sum_i t_i^3
 &\le .1481f+\sum_i(.3801z_iw_i+.03020d_i^2),
    \label{eq:triangle-rounded-full}\\
 6.235\chi+.01689(t_1^3+t_2^3)
 &\le .02292+.1481f.
    \label{eq:triangle-rounded-omission}
\end{align}
For the first inequality the constant term and the coefficient
of \(\chi\) before rounding satisfy
\[
 \begin{split}
 K_*[(1+b\delta)G+3\delta o]-\alpha A_\circ&>.151608,\\
 K_*(1+b\delta)-\alpha H_0&>6.2357.
 \end{split}
\]
The second inequality has the same coefficient of \(\chi\) and
right-hand constant
\(\alpha A_\circ-K_*[(1+b\delta)(G-S_0)+2\delta o]<.022915\).
The cubic coefficients are
\[
 2K_*\delta(1/32+bp)>.011755,\qquad
 K_*[\delta/32+(1+2b\delta)p]>.016892.
\]
Finally \(\alpha_{\mathrm s}<.1481\), \(C_2-C_1<.3801\), and \(h_*/2<.03020\).

The same arms also force \(\chi\) to be large. The speed part
of the exterior deficit is at least \((B-B_e)\Pi/B_e\).
Integrate \(H_0-|z|\ge0\) against the speed measure and retain
the open arms. Their exact masses and moments in
\eqref{eq:triangle-arm-masses} give
\[
 H_0\Pi\ge f+\sum_i(2h_*RH_0t_i-h_*d_i^2).
\]
The arms present have distinct far endpoints. Their deficit atoms
are disjoint from this speed measure. Since \(m(0)=0\), missing
arms add nothing. Using Corollary~\ref{lem:deficit} and
\((B-B_e)/(B_eH_0)>.00510\), we obtain
\begin{equation}\label{eq:triangle-total-deficit}
 \chi\ge\sum_i m(w_i)
    +.00510\left[f+\sum_i(2h_*RH_0t_i-h_*d_i^2)\right].
\end{equation}

We now compare the gain \(J_i\) with the area and deficit costs
of the same arm. Add \eqref{eq:triangle-rounded-full} to \(5/2\) times
\eqref{eq:triangle-rounded-omission}, and insert
\eqref{eq:triangle-total-deficit}. Put
\(\omega_0=3.5(6.235)=21.8225\), \(e=.00510\omega_0\). The coefficient
of \(f\) on the right is \(3.5(.1481-6.235\cdot.00510)>0\),
so the bound \(f<.19978\) in \eqref{eq:triangle-speed} gives
\begin{align*}
 .0129&<.1516-2.5(.02292)-3.5(.1481-6.235\cdot.00510)(.19978)\\
 &\le\mathcal P(t_1,w_1)+\mathcal P(t_2,w_2),
\end{align*}
where, for \(z=R\sin t\) and \(d^2=\tfrac32(1-\cos t)\),
\[
 \mathcal P(t,w)=.3801zw-\omega_0 m(w)-.053975t^3
    +(.03020+eh_*)d^2-2eh_*RH_0t .
\]

For fixed \(t\), the two affine functions defining \(m\) in
\eqref{eq:triangle-deficit} meet at \(w_* = .005872/.01480\).
The function \(\mathcal P(t,w)\) is affine up to \(w_*\) and
decreases thereafter, since \(.3801z<\omega_0(.02359)\).
It suffices to test \(0\) and \(w_*\). At zero,
\[
 \mathcal P(t,0)\le-.053975t^3+.0277t^2-.00949t\le0
\]
by \(1-\cos t\le t^2/2\) and the negative discriminant of the
quadratic factor. At \(w_*\), use the degree-five Taylor bound
\(\sin t\le t-.154t^3\) for \(0\le t\le1.231\), together with
\(.13060<.3801 Rw_*<.13061\) and \(\omega_0(.00879)w_* > .0761\).
Then
\[
 \mathcal P(t,w_*)\le-.076+.1212t+.0277t^2-.074t^3
 \le-.076+.178t-.1018t^2<.002 .
\]
The second inequality uses \(t(t-.875)^2\ge0\), and the last
uses \(-.076+.178^2/(4\cdot.1018)<.002\).
Thus the two arms together contribute less than \(.004\),
contradicting the required \(.0129\). Any missing arm can be
numbered third, so the proposition follows.
\end{proof}

% sections/end.tex
\section{The last three arcs}\label{sec:end}

We finish the proof of Theorem~\ref{thm:pins}. By Proposition~\ref{prop:arms}
an arm now issues from every pin. Thus every mate of each pin
lies in \(z\ge0\) by Lemma~\ref{lem:cut}. In particular,
\(E_i=0\) and \eqref{eq:triangle-height} becomes
\begin{equation}\label{eq:end-total}
 \int |z|\dd\eta=A_\circ .
\end{equation}
Off the arms, exterior sites can return at most half their pressure
to the pins. An open arm returns all its pressure, but this incurs
an axial loss at each backer. At the far endpoint the loss is
nonnegative and may vanish. We shall compare the additional return
with these losses and the exterior deficit, arm by arm.

\subsection{A supporting plane through two prescribed directions}
The height estimate \eqref{eq:vector-bound} uses a triangle with
two horizontal corners. To relate the required height moment to
the loss of surplus, we need the \emph{same} triangle in the
axial estimate \eqref{eq:roof-axial-loss}.
At each \(q_i\) choose horizontal axes so that its two mate directions to
the other pins are \(m_\pm=(\pm1/2,R,0)\). For a mate direction
\(n=(\xi,v,z)\), comparison with \(m_\pm\) gives
\[
 v\ge(1+|\xi|)/\sqrt3,\qquad
 u=2(\sqrt3v-1)\ge0,\qquad |\xi|\le u/2,\qquad
 z^2\ge(2-u-u^2)/3.
\]
Every form \(v/R+\tau z\) equals one at \(m_\pm\). Take the
smallest slope that makes it at least one throughout the disk,
\[
 \tau_i=\max_{n\in D_{q_i},\,z>0}\frac{1-v/R}{z},
 \qquad L_i(n)=v/R+\tau_i z,\qquad e_i=1-\sqrt6\,\tau_i.
\]
The maximum is positive. The directions along either arc backed by
\(q_i\) have \(v/R=(1+\cos\phi)/2\) at angle \(\phi\) from the base,
by rotation about the direction to the other backer. For a positive
numerator we have \(u<1\) and
\[
 \frac{1-v/R}{z}=\frac{1-u}{3z}
 \le \min\left\{\frac z2,\sqrt{\frac{1-u}{3(2+u)}}\right\}.
\]
This proves attainment away from the equator and \(0<\tau_i\le1/\sqrt6\).
At \(z=0\) we have \(u\ge1\), so \(L_i\ge1\) on the whole disk.

Let \(T_i\) be the spherical triangle on \(m_\pm\) and a
maximizing direction \(n_i\). Its chordal plane is \(L_i=1\), and
its parameter is \(q=1-u(n_i)>0\) by the two dot products.
The chordal triangle is acute, since its squared sides sum to more
than two and each is at most one. Also \(e_i\le1-q\), since
\(\sqrt6\,\tau_i=\sqrt{2/3}\,q/z(n_i)\ge q\) by \(z(n_i)\le H_0\).
Let \(S_i^T=\int_{T_i}(L_i-B)\,\dd\sigma\) be its surplus.
The plane supports the disk, so the prescribed-triangle clause of
Lemma~\ref{lem:balance} gives \(S_i^T\ge S_i>0\), even if a
horizontal direction has no atom. Thus
\(\mathcal J_B>0\) on this triangle and \(q>q_0\), as required
for \eqref{eq:roof-affine}. At each pin we now have
\begin{align}
 S_i+\int_{D_{q_i}}(L_i-1)\,\dd\mu_{q_i}
 &\le S_i^T\le .01932-.035e_i,\label{eq:end-local}\\
 \Sigma_i&\ge\frac{\pi q}{18}\ge .1745(.4489+28.5 S_i^T).
 \label{eq:end-height}
\end{align}
Indeed \eqref{eq:roof-affine} gives
\(S_i^T\le S_*-(S_*/.5511)(1-q)\).
For the first line use \(S_*/.5511>.035\) and \(e_i\le1-q\).
For the second, solve the same inequality for \(q\) and use
\(.5511/.01932>28.5\) in \eqref{eq:vector-bound}.

\subsection{Two estimates on each arm}
Consider the arm backed by \(q_i,q_j\). Denote its angle by
\(\beta\), its endpoint by \(Y\), and put
\[
 z=R\sin\beta,\qquad p=\sqrt2\tan(\beta/2)\in(0,1),\qquad
 e=(e_i+e_j)/2 .
\]
These letters are local to one arm. At angle \(\phi\) its direction
from \(q_i\) satisfies
\[
 L_i-1=\tfrac12(\cos\phi-1)+(1-e_i)\sin\phi/\sqrt8 .
\]
At the endpoint this equals \(z(1-p-e_i)/\sqrt6\). In particular
\(0\le e_i,e_j\le1-p\). On the open arm the loss is strictly
positive, since \(\sqrt2\tan(\phi/2)<p\).
Each backer receives \(h_*R\,\dd\phi\) on
the open arm. Its total pressure and height moment are
\(M=2h_*R\beta\) and \(M_z=2h_*R^2(1-\cos\beta)\).

At \(Y\) write \(w=\Omega_Y\), \(\ell=Bw-\eta_Y\),
\(l_i=\lambda_{Yq_i}\), \(l_j=\lambda_{Yq_j}\), \(\lambda_{\min}=\min(l_i,l_j)\).
All vanish at a nonsolid endpoint. Integrate \(L_i-1\) and \(L_j-1\)
against the returns on the open arm. At \(Y\), both losses are
nonnegative, so replacing each atom by the smaller one gives a
lower bound. The resulting contributions to the two integrals
in \eqref{eq:end-local}, added over the backers, are bounded below by
\begin{align*}
 P_{\rm arc}(e)&=h_*R\left(\sin\beta-\beta+
                \frac{1-e}{\sqrt2}(1-\cos\beta)\right)
       &&\text{on the open arm},\\
 P_{\rm end}(e)&=2z\lambda_{\min}(1-p-e)/\sqrt6 &&\text{at its endpoint}.
\end{align*}
Set \(W=\ell+.0041M+P_{\rm arc}(e)+P_{\rm end}(e)\ge0\).
The exterior deficit in \eqref{eq:total-surplus} counts the endpoint
and the open arm separately. The last two terms in \(W\) come from the
different comparison of pressure with triangle surplus at the pins.
Summing first over the pins, then over the arms, gives
\begin{equation}\label{eq:end-surplus}
 \sum_i S_i^T\ge s+\sum_{\rm arms}(P_{\rm arc}(e)+P_{\rm end}(e))
       \ge G+\sum_{\rm arms}W,\qquad G=.03880 .
\end{equation}

For the opposite estimate compare twice the return to the pins with
the full pressure, both weighted by absolute height. An exterior vertex \(y\)
with at most one pin mate sends at most \(C_1\Omega_y\le\eta_y/2\)
to the pins, since \(\eta_y\ge\Omega_y\) by
\eqref{eq:stress-vertex} with the norm.
A crease with one pin mate also sends at most half by
\eqref{eq:stress-fixed}, and smooth sites send nothing. The only
remaining sites are on the three arms. Each open arm returns all its
pressure, so doubling its return adds exactly \(M_z\) beyond its
own moment. At \(Y\) only the two backers can receive a return,
since the issuing pin is closer than one. By symmetry and
\eqref{eq:end-total},
\begin{equation}\label{eq:end-return}
 2\sum_i\Sigma_i\le A_\circ+\sum_{\rm arms}(M_z+E_Y),
 \qquad E_Y=z[2(l_i+l_j)-\eta_Y]_+ .
\end{equation}
We need two bounds on the endpoint error, one in terms of the
area used in \eqref{eq:triangle-deficit}, the other in terms of
the smaller atom used in \(P_{\rm end}\).
\begin{equation}\label{eq:end-error}
 E_Y\le .443zw,\qquad E_Y\le1.23z\lambda_{\min} .
\end{equation}
Both hold trivially for \(w=0\). Otherwise Lemma~\ref{lem:marks}
gives \(l_i+l_j\le .775491w\) and \(l_i+l_j\le\eta_Y-w/3\).
Adding gives the first bound. For the second put \(a=\lambda_{\min}/w\).
Since the larger atom is at most \(c_1w\) and \(\eta_Y\ge w\),
\[
 \frac{2(l_i+l_j)-\eta_Y}{w}
 \le \min(2a+2c_1-1,a+c_1-1/3).
\]
At \(a=0\) the first term is negative, so \(E_Y=0\).
After division by \(a>0\) the first term increases and the second
decreases. Their minimum is largest at \(a=2/3-c_1\), where it is
\(1/(2-3c_1)<1.23\).

\subsection{The contradiction}
Use \eqref{eq:end-height} in the total return estimate
\eqref{eq:end-return} and sum the upper bounds in \eqref{eq:end-local}.
Each pin backs two arms, so \(\sum_{\rm arms} e=\sum_i e_i\).
The lower bound on
\(\sum_i S_i^T\) in \eqref{eq:end-surplus} gives two inequalities,
with both sums taken over arms,
\begin{align*}
 0&\ge .349[3(.4489)+28.5G]-A_\circ
       +\sum[.349(28.5)W-M_z-E_Y],\\
 0&\ge G-3(.01932)+\sum[W+.035e].
\end{align*}
We want coefficients at least \(17\) on \(W\) and \(1/4\) on \(e\)
while keeping a positive constant. Multiply the second inequality
by \(7.2\) and add it to the first. The constant exceeds
\(.01319\). The coefficients of \(W\) and \(e\) are \(17.1465\)
and \(.252\). Since \(W,e\ge0\), we can round both coefficients
down. It suffices to prove, on each arm,
\begin{equation}\label{eq:end-arm}
 .25 e +17[\ell+.0041M+P_{\rm arc}(e)+P_{\rm end}(e)]\ge M_z+E_Y.
\end{equation}

With the other data fixed, the difference of the two sides is
affine in \(e\in[0,1-p]\). We can test the two ends algebraically,
whether or not both values arise geometrically. In particular,
\eqref{eq:triangle-deficit} and \eqref{eq:end-error} are independent
of \(e\). They give \(17\ell-E_Y\ge17m(w)-.443zw\), where \(m(w)\)
is the deficit bound of Corollary~\ref{lem:deficit}. Its two
branches meet at \(w_*\), and \(17(.02359)>.443\sqrt{2/3}\)
makes the last expression increasing beyond \(w_*\). Hence
\begin{equation}\label{eq:end-corner}
 17\ell-E_Y\ge\min\{0,w_*[17(.00879)-.443z]\},
 \qquad w_*=.005872/.01480.
\end{equation}

At \(e=0\), the second bound in \eqref{eq:end-error} gives
\(17P_{\rm end}(0)\ge11(1-p)E_Y\), since
\(34/(\sqrt6\cdot1.23)>11\). Also
\[
 17P_{\rm arc}(0)-M_z
 \ge h_*R(1-\cos\beta)[17(1/\sqrt2-.433)-2R]\ge0 .
\]
Here \((\beta-\sin\beta)/(1-\cos\beta)\) increases to a value below
\(.433\) at \(\theta_0\), since the ratio of derivatives is
\(\tan(\beta/2)\). For \(p\le10/11\) the endpoint term thus covers
all of \(E_Y\). For \(p>10/11\) the open-arm bound exceeds \(.089\)
by \(1-\cos\beta=2p^2/(2+p^2)\). Here the endpoint height satisfies
\(z=R\sin\beta<R\sin\theta_0=\sqrt{2/3}\), so
\eqref{eq:end-corner} gives \(17\ell-E_Y>-.085\).
This proves \eqref{eq:end-arm} at the first end.

At \(e=1-p\) we have \(P_{\rm end}(e)=0\) and \(P_{\rm arc}(e)=h_*R(2x-\beta)\)
with \(x=\tan(\beta/2)\), since
\(\sin\beta+x(1-\cos\beta)=2x\). Substituting
\(\beta=2\arctan x\) and using the two alternatives in
\eqref{eq:end-corner}, it suffices to check
\(F(x)\ge0\) and \(F_*(x)\ge0\) for \(0\le x\le1/\sqrt2\), where
\begin{align*}
 F(x)&=.25(1-\sqrt2x)+34h_*R(x-.9918\arctan x)
           -\frac{4h_*R^2x^2}{1+x^2},\\
 F_*(x)&=F(x)+w_*\left[17(.00879)-\frac{.443\sqrt3x}{1+x^2}\right].
\end{align*}
Integration gives \(x-\arctan x\ge x^3/[3(1+x^2)]\).
Writing \(J=34h_*R\), \(c=.25+17(.00879)w_*\), we get
\begin{align*}
 (1+x^2)F_*(x)
 &\ge c+(.0082J-.25\sqrt2-.443\sqrt3w_*)x+(c-4h_*R^2)x^2\\
 &\hspace{12mm}+[J(.0082+.9918/3)-.25\sqrt2]x^3\\
 &\ge .309-.644x+.128x^2+.248x^3 .
\end{align*}
The last cubic has increasing derivative, still negative at
\(.708>1/\sqrt2\), and its value there exceeds \(.0052\).
For \(x\ge.25\), the bracket
in \(F_*-F\) is nonpositive since \(x/(1+x^2)\) increases on this
interval. For \(x\le.25\) we have
\(F(x)\ge.25(1-\sqrt2/4)-4h_*R^2/16>0\) directly.
This proves \eqref{eq:end-arm} at the other end. Every arm thus
contributes a nonnegative term to the combined inequality, whose
constant already exceeds \(.01319\). This rules out the last
configuration.

\begin{proof}[Proof of Theorem~\ref{thm:pins}]
Fix any global minimizer. Global minimality allows the paired
replacements of Lemma~\ref{lem:arc}. If it contains no regular unit tetrahedron,
Lemma~\ref{lem:graph} leaves the configurations of
Figure~\ref{fig:graphs}. Propositions~\ref{prop:diamond}
and~\ref{prop:pendant} exclude the first two.
Proposition~\ref{prop:arms} forces three arms in the last case,
which we have just ruled out. Thus every such minimizer contains
the four required points.
\end{proof}

% sections/clamp.tex
\section{The rectangular comparison}\label{sec:clamp}

The two ordinary fillings in Proposition~\ref{prop:rectangle} bound
every admissible \(F\) pointwise. The difficulty is that the paired
area \eqref{eq:paired} depends on second derivatives. We shall pass
to parallel planar sections. Their support functions give the
arclength in each section, while convexity of the opposite patch
restricts how the sections can change from one to the next.

Keep the notation \(d,e,h,g,F,G,U,L\) of the proposition. In particular,
\(F\) and \(G=g-F\) are convex and belong to \(C^{1,1}(\overline{\mathcal R})\)
by Section~\ref{sec:geometry}. The other symbols are local to
the comparison. In particular, \(A(x,z)\) below denotes a
section support before normalization. The integrals \(H_0\) and
\(\Delta\) are unrelated to the height and deficit in
Sections~\ref{sec:diamond}--\ref{sec:end}.

The supporting planes on the horizontal sides give \(G\ge e|Y|\), hence
\(F\le g-e|Y|\). For a fixed \(X\), the two transition points
\(Y=\pm e\sqrt{1+X^2}/R\), where \(R=\sqrt{1-e^2}\), belong to the
rectangle. At both points the last upper bound is
\(R\sqrt{1+X^2}\). Convexity of \(F\) on the segment between them gives
\(F\le U\). The exchange
\[
 (d,e,X,Y,F)\longmapsto(e,d,Y,X,g+h-F)
\]
replaces the pair \((F,G)\) by \((G+h,F-h)\) in the new coordinates.
It preserves \eqref{eq:jets} and interchanges the ordinary fillings,
so \(L\le F\) as well.

Write
\[
 \begin{aligned}
 J&=\mathscr A(F)-\mathscr A(U),
 &\mathcal D&=\mathscr A(L)-\mathscr A(U),\\
 D&=\int g^{-4}(U-F)\,dX\,dY,
 &D_{\rm tot}&=\int g^{-4}(U-L)\,dX\,dY .
 \end{aligned}
\]
The difference of the two support functions on one patch is
\((U-F)/g\), and \(\dd\sigma=g^{-3}\,dX\,dY\). Thus \(D\)
measures the integrated support difference on that patch.

Suppose that a third filling \(F\) does at least as well in area as
both \(U\) and \(L\). By continuity, \(0<D<D_{\rm tot}\). The exchange
preserves area and \(g^{-4}\,dX\,dY\), and replaces \(D\) by
\(D_{\rm tot}-D\). Choosing \(U\) to be the nearer filling in integrated
support, we have
\begin{equation}\label{eq:clamp-1}
 J\le\min(0,\mathcal D),\qquad 0<D\le\tfrac12D_{\rm tot}.
\end{equation}
Either ordering of \(d,e\) is possible. We must allow for the nearer
filling to have the larger area.

In suitable coordinates the section support lies between a reference
curve and its horizontal chord. The gaps \(P\) above the curve and \(Z\) below the chord have
a fixed sum and are concave in perpendicular directions. Crossing
their tangents bounds the area change \(J\) from below in terms of
the weighted integral \(Q\) of \(P\). The first four steps of
Table~\ref{tab:comparison} apply to every admissible \(F\ne U\).
Only then do we use \eqref{eq:clamp-1} to bound \(Q\) from above.
The resulting lower bound for \(J\) contradicts \eqref{eq:clamp-1}.

\begin{center}
\small
\begin{minipage}{\linewidth}\centering\refstepcounter{table}\label{tab:comparison}%
\textbf{Table \thetable.} Bounds for the two gaps in the section supports.\par\smallskip
\begin{tabular}{@{}p{.21\linewidth}p{.58\linewidth}r@{}}
\toprule
Step & Estimate & Formula\\
\midrule
Sections & Express \(D\) and \(J\) in terms of the section supports. & \eqref{eq:clamp-3}\\[2pt]
Vertical loss & Use vertical concavity of \(P\) and its endpoint slope bounds. & \eqref{eq:clamp-5}\\[2pt]
Tangent bounds & Bound \(J\) below using \(Q\) and two nonnegative integrals. & \eqref{eq:clamp-8}\\[2pt]
Crossed tangents & Average the estimate in Figure~\ref{fig:tangents} to bound \(J/Q\) using \(P\)'s share of the total weighted gap. & \eqref{eq:clamp-10}--\eqref{eq:clamp-11}\\
\midrule
Nearer filling & Bound \(Q\) above and compare the areas of \(U\) and \(L\). & \eqref{eq:clampbounds-support}--\eqref{eq:clampbounds-orientationkernel}\\[2pt]
Contradiction & Use Lemma~\ref{lem:scalar} to rule out a third filling doing as well as both ordinary fillings. & \eqref{eq:clampbounds-impossible}\\
\bottomrule
\end{tabular}\end{minipage}
\end{center}

\subsection{Planar sections and the area identity}

Put \(x=X=\tan\theta\), \(k=\sqrt{1+x^2}\), and write
\[
 q=d/R,\quad S=\sqrt{1-q^2}=h/R,\quad
 a=d/h=q/S,\quad b=e/R,\quad
 \beta=\arcsin q,\quad\omega=\arcsin e .
\]
Thus \(q^2\le1/3\), \(a^2\le1/2\) and \(b^2\le1/3\).
We replace the normal coordinate \(Y\) by \(z=G_Y(x,Y)\).
For fixed \(x\) this is a continuous nondecreasing map onto
\([-e,e]\) by \eqref{eq:jets}. An entire interval of \(Y\)'s can
give the same \(z\). To retain the support value, put
\(r=\sqrt{1-z^2}\) and define
\[
 A(x,z)=\min_{|Y|\le e/h}\{G(x,Y)-zY\},\qquad
 H(\theta,z)=\frac{A(x,z)}k .
\]
Unless otherwise indicated, integrals in \((\theta,z)\) extend over
\([-\beta,\beta]\times[-e,e]\).

By convexity and the endpoint slopes \(\pm e\), the minimizers are
exactly the solutions of \(G_Y(x,Y)=z\), even at \(z=\pm e\).
Conversely, for every \((x,Y)\in\mathcal R\),
\[
 G(x,Y)=\max_{|z|\le e}\{A(x,z)+zY\}.
\]
Indeed, \(A(x,z)+zY\le G(x,Y)\) with equality at \(z=G_Y(x,Y)\).

For a filling coming from a body \(K\), \(G\) is the support of
\(-K\) in direction \((x,Y,1)\). On its section at second coordinate
\(z\), the support in direction \((\sin\theta,0,\cos\theta)\) is
at most \((G-zY)/k\). At a minimizing \(Y\) the supporting point has
second coordinate \(G_Y=z\), so the section has support exactly \(H\).
The proof below uses only the two formulas on the rectangle.

The two ordinary fillings \(U,L\) give, respectively,
\[
 H_U=r-R,\qquad
 H_L=
 \begin{cases}
 (\sqrt{1-d^2-z^2}-h)\cos\theta,
       &|\theta|\le\arcsin(d/r),\\
 r-h\cos\theta-d|\sin\theta|,
       &|\theta|\ge\arcsin(d/r).
 \end{cases}
\]
For \(U\), \(Y=kz/r\) solves the slope equation in the central band.
For \(L\), put \(T=\sqrt{1-d^2-z^2}\). In \(g-L=U_{e,d}(Y,x)-h\)
the two branches give \(Y=z/T\) for \(|x|\le d/T\) and \(Y=kz/r\)
for \(|x|\ge d/T\). Both candidates lie in the rectangle since
\(T\ge h\), \(k\le R/h\) and \(r\ge R\). At the interface
\(|\sin\theta|=d/r\), \(\cos\theta=T/r\), so the values and first
derivatives agree. Since \(g-U\le G\le g-L\), we obtain
\[
 0\le\alpha:=H-H_U\le H_L-H_U.
\]
At \(z=\pm e\) we have \(T=h\). At the angular ends,
\(h\cos\beta+d\sin\beta=R\) and \(h\sin\beta-d\cos\beta=0\).
Thus \(H_L-H_U\) vanishes on all four sides and has zero angular
derivative at \(\theta=\pm\beta\).

\paragraph{Curvature in a section.}
For fixed \(z\), joint convexity in \((x,Y)\) gives convexity of
\(A\) in \(x\) by partial minimization. For each \(Y\), the function
\(G(x,Y)-x^2/2-zY\) is concave in \(x\), since \(g_{xx}\le1\)
and \(g-G\) is convex. Its infimum over \(Y\) is also concave.
Hence \(A_x\) is \(1\)-Lipschitz in \(x\), and differentiating
\(H=A\cos\theta\) gives
\[
 0\le A_{xx}\le1,\qquad
 \rho:=H+H_{\theta\theta}=k^3A_{xx}.
\]
The bounded density \(\rho\) gives arclength per unit normal angle.
Indeed, for \(u_\theta=(\sin\theta,\cos\theta)\) the section support
point \(H u_\theta+H_\theta u_\theta'\) has derivative \(\rho u_\theta'\).
For \(U\) the radius is \(r-R\). On the first branch of \(H_L\) the
support point stays fixed and \(\rho=0\).

The minimum over a fixed compact interval makes \(A\) jointly continuous.
One-sided difference quotients of step \(\delta>0\) approximate \(A_x\)
to within \(\delta/2\), uniformly in \(z\). Using the inward quotient
near each end gives joint continuity of \(A_x\), hence of
\(\alpha_\theta\), up to the boundary. The bound on \(\alpha\) now
gives \(\alpha_\theta=0\) at the angular ends. At \(z=\pm e\) this
follows by differentiating the identically zero trace.

\paragraph{Slope across the sections.}
For fixed \(x\), \(H\) is the infimum of affine functions of \(z\)
with uniformly bounded slopes, hence concave and Lipschitz. For
\(-e<z<e\), take the least minimizing \(Y\) and put \(s=-Y/k\).
This choice is measurable since \(Y>c\) exactly when \(z>G_Y(x,c)\)
for \(|c|\le e/h\).
Each minimizing \(Y\) gives a supporting line of slope \(-Y/k\). The largest slope
is the left derivative of \(H\). Indeed, comparing minima at \(z\)
and at \(z-\delta\) bounds the difference quotient between the
two chosen slopes. As \(\delta\downarrow0\), compactness and
monotonicity give the least minimizer at \(z\) as the limit from
the left. Thus \(s=H_z\) wherever the derivative exists. As \(z\) increases, \(Y\)
increases and \(s\) decreases.

At an interior height \(z_*\) with an interval \([Y_-,Y_+]\)
of minimizers, the horizontal segment on the left becomes a
corner on the right. The two extreme supporting lines have slopes
\(-Y_-/k\) and \(-Y_+/k\), the left and right derivatives of
\(H\) at \(z_*\). The sketch illustrates the case \(Y_-<0<Y_+\).
\begin{center}
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  axis/.style={black!65,thin,-{Latex[length=3pt]}}]
 \begin{scope}[x=1.23cm,y=.92cm]
  \draw[axis] (-1.98,-1.38)--(2,-1.38) node[right] {\(Y\)};
  \draw[thin] (0,-1.32)--(0,-1.44) node[below] {\(0\)};
  \draw[axis] (-1.98,-1.38)--(-1.98,1.32) node[left] {\(G_Y(x,Y)\)};
  \draw[black!50,densely dashed] (-1.98,0) node[left,black] {\(z_*\)}--(-.62,0);
  \foreach \u/\sign in {-.62/-,.62/+}{
    \draw[black!50,densely dashed] (\u,0)--(\u,-1.38) node[below,black] {\(Y_{\sign}\)};}
  \draw[navy,very thick] (-1.72,-1.1)--(-.62,0) (.62,0)--(1.72,1.1);
  \draw[rust,very thick] (-.62,0)--(.62,0);
  \fill[rust] (-.62,0) circle(1.55pt) (.62,0) circle(1.55pt);
 \end{scope}
 \begin{scope}[shift={(7.03,-1.27)},x=2.08cm,y=1.54cm]
  \draw[axis] (-1.24,0)--(1.27,0) node[right] {\(z\)};
  \draw[axis] (-1.24,0)--(-1.24,1.61) node[left] {\(H(\theta,z)\)};
  \draw[black!50,densely dashed] (0,1.46)--(0,0) node[below,black] {\(z_*\)};
  \draw[rust,semithick,dashed] (-1.09,.7842)--(0,1.46)--(1.09,.7842);
  \draw[teal,very thick] plot[domain=-1.1:1.1,samples=81]
    (\x,{1.46-.62*abs(\x)-.5*\x*\x});
  \fill[rust] (0,1.46) circle(1.65pt);
  \node[rust!90!black] at (-.80,1.27) {\(-Y_-/k\)};
  \node[rust!90!black] at (.80,1.27) {\(-Y_+/k\)};
 \end{scope}
\end{tikzpicture}
\end{center}
At the corner the slope drops by \((Y_+-Y_-)/k\). The derivative
\(s'\) alone misses this drop, so we work with the measure \(-d_zs\).

Put \(\lambda(s)=\sqrt{1+s^2}\). Convexity of \(F\) makes
\[
 F_Y(x,Y)=g_Y(x,Y)-z=-\lambda'(s)-z
\]
nondecreasing in \(z\). At almost every \(z\) the monotone function
\(s\) is differentiable, so \(-\lambda''(s)s'\ge1\). As
\(\lambda''(s)=(1+s^2)^{-3/2}\) and the singular part of
\(-d_zs\), including any singular continuous part, is nonnegative, we have the measure inequality
\begin{equation}\label{eq:clamp-2}
 -d_zs\ge(1+s^2)^{3/2}\,dz
\end{equation}
on the open interval \((-e,e)\).

\paragraph{Area and integrated support.}
Set
\[
 f(s)=s\arctan s,\qquad s_0=\partial_z H_U=-z/r,
\]
and, for \(j=f,\lambda\), write
\[
 D_j=j(s)-j(s_0)-j'(s_0)(s-s_0).
\]
Both remainders are nonnegative, since \(f''(s)=2/(1+s^2)^2\)
and \(\lambda''(s)>0\). We claim that
\begin{equation}\label{eq:clamp-3}
 \begin{aligned}
 D&=\int\left(r\alpha+\tfrac12D_f\right)\,d\theta\,dz,\\
 J&=\int\bigl[(H_U+\rho)\alpha-D_f+2\rho D_\lambda\bigr]\,d\theta\,dz.
 \end{aligned}
\end{equation}
The only negative term in the formula for \(J\) cancels in \(J+2D\).
We compute this combination first.

Put \(G_0=g-U\) and \(W=G-G_0=U-F\). Expanding the determinant of
\(D^2g-D^2G\) in \eqref{eq:paired} and subtracting the formula for
\(G_0\) gives
\[
 J=-\int g\,\operatorname{cof}(D^2g):D^2W
       +2\int g(\det D^2G-\det D^2G_0).
\]
Both rows and columns of \(C=\operatorname{cof}(D^2g)\) are divergence-free,
so \(\sum_{i,j}\partial_i\partial_j(gC_{ij})=C:D^2g\). Since \(W,\nabla W\)
vanish on the boundary by \eqref{eq:jets}, two integrations by parts give
\[
 -\int g\,\operatorname{cof}(D^2g):D^2W
 =-\int W\,\operatorname{cof}(D^2g):D^2g=-2\int g^{-4}W=-2D .
\]
Consequently
\begin{equation}\label{eq:clamp-4}
 J+2D=2\int g(\det D^2G-\det D^2G_0)\,dx\,dY .
\end{equation}

The change of variables \((x,Y)\mapsto(x,G_Y)\) is Lipschitz, onto,
and has Jacobian \(G_{YY}\) almost everywhere. By convexity and
\(G_{xx}\le1\),
\[
 0\le\det D^2G\le G_{xx}G_{YY}\le G_{YY}\quad\text{a.e.}
\]
Thus the inverse image of any null set has zero determinant integral,
by the area formula \cite[3.2.3]{Federer}. In the target discard the
boundary. Almost everywhere \(\nabla G\) is differentiable with
symmetric derivative, and the exceptional set has null image by
Lipschitz continuity. The image of
\(\{G_{YY}=0\}\) is null by the area formula. We may also
discard the null set where \(A_{xx}\) fails to exist, by the Lipschitz
bound on \(A_x\) in \(x\) and Fubini's theorem.

At every preimage of a remaining \((x,z)\), the gradient
\(\nabla G\) is differentiable and \(G_{YY}>0\).
Thus there is only one preimage \((x,Y)\), since two would
force \(G_Y(x,\cdot)\) to be constant between them. Keep \(z\) fixed and
choose \emph{any} minimizer \(Y_\delta\) at \(x+\delta\).
Compactness and uniqueness at \(x\) give \(Y_\delta\to Y\). Expanding
\(G_Y(x+\delta,Y_\delta)=z\) gives
\[
 0=G_{Yx}\delta+G_{YY}(Y_\delta-Y)
       +o(|\delta|+|Y_\delta-Y|).
\]
Since \(G_{YY}>0\), we can absorb the error in \(|Y_\delta-Y|\).
It follows that \(Y_\delta-Y=O(|\delta|)\) and then that
\((Y_\delta-Y)/\delta\to-G_{Yx}/G_{YY}\).

At \(x+\delta\), the differentiable function
\(G(\cdot,Y_\delta)-zY_\delta\) touches \(A(\cdot,z)\) from above.
Hence \(A_x(x+\delta,z)=G_x(x+\delta,Y_\delta)\) for every such
choice, even if the nearby minimizer is not unique. Taking the
difference quotient at \(x\) now gives
\[
 A_{xx}=G_{xx}-\frac{G_{xY}^2}{G_{YY}}
       =\frac{\det D^2G}{G_{YY}}.
\]
The area formula therefore replaces \(\det D^2G\,dx\,dY\) by
\(A_{xx}\,dx\,dz\) with multiplicity one. Since \(g=k\lambda(s)\)
and \(dx=k^2d\theta\), we obtain
\begin{equation}\label{eq:clamp-area-transform}
 \int g\det D^2G\,dx\,dY
    =\int\rho\lambda(s)\,d\theta\,dz.
\end{equation}
Here \(\rho\) measures length in a section and \(\lambda(s)\) accounts
for the inclination of the surface. A jump in \(s\) contributes no
extra area.

To recover \(D\) we need the support even on intervals collapsed by
the change of variables. Put \(t=Y/k\). The inverse maximum formula
and concavity in \(z\) give
\[
 \frac Gk=\max_{|z|\le e}(H+tz)
   =H(\theta,-e)-et+\int_{-e}^e(s+t)_+\,dz.
\]
For the second equality, integrate the decreasing slope \(s+t\) up
to a maximizer. Continue the maximum to all \(t\in\R\). For
\(|t|\ge e/(hk)\) its value for both fields is \(e|t|\).
Indeed the original boundary data \(G(x,\pm e/h)=e^2/h\),
\(G_Y(x,\pm e/h)=\pm e\) make \(z=\pm e\) optimal at
\(t=\pm e/(hk)\), and the same endpoint stays optimal beyond it.
The endpoint slopes of \(H,H_U\) may differ. Since \(dx\,dY=k^3d\theta\,dt\),
\[
 g^{-4}(G-G_0)\,dx\,dY
 =(1+t^2)^{-2}
 \bigl[\max(H+tz)-\max(H_U+tz)\bigr]\,d\theta\,dt.
\]
The difference of maxima vanishes outside the original interval, so
we can integrate in \(t\) over the whole real line. This is where
\(f\) enters, since
\[
 \int_\R \frac{(s+t)_+}{(1+t^2)^2}\,dt
   =\frac12+\frac{\pi s}4+\frac12 f(s).
\]
The affine terms cancel after integration in \(z\), since
\(\int_{-e}^e(s-s_0)\,dz=[\alpha]_{-e}^e=0\). Thus
\(2D=\int(f(s)-f(s_0))\,d\theta\,dz\). Integrating
\(f'(s_0)\alpha_z\) by parts and using \((f'(s_0))_z=-2r\)
gives the first identity in \eqref{eq:clamp-3}.

For the second identity expand \eqref{eq:clamp-area-transform} at
\(s_0\), using
\[
 \lambda(s_0)=1/r,\qquad \lambda'(s_0)=-z,\qquad
 \rho-H_U=\alpha+\alpha_{\theta\theta}.
\]
The integral of \(\alpha_{\theta\theta}/r\) vanishes by the angular
traces of \(\alpha_\theta\). In the linear term
\(-zH_U\alpha_z\), integration by parts gives
\((H_U-z^2/r)\alpha\) under the integral. Since \(1/r-r=z^2/r\),
subtracting \(2D\) in \eqref{eq:clamp-4} leaves
\[
 J=2\int H_U\alpha-\int D_f
       -2\int z(\alpha+\alpha_{\theta\theta})\alpha_z
       +2\int\rho D_\lambda.
\]
Integrating the mixed term directly in \(\theta\) would require
control of \(\alpha_{\theta z}\). We use a centered difference in
\(z\) first. The following identity will also apply to the energies
in Section~\ref{sec:weights}. For compactly supported \(v\in L^2(\R)\), a \(C^1\) weight
\(b_0\), and
\(\delta_\varepsilon v(t)=[v(t+\varepsilon)-v(t-\varepsilon)]/(2\varepsilon)\),
translation gives
\begin{equation}\label{eq:clamp-differences}
 \begin{aligned}
 \int b_0v\delta_\varepsilon v
 &=-\frac12\int
  \frac{b_0(t+\varepsilon)-b_0(t)}{\varepsilon}
       v(t+\varepsilon)v(t)\,dt\\
 &\longrightarrow-\frac12\int b_0'v^2 .
 \end{aligned}
\end{equation}
The same formula holds on a product domain by \(L^2\) translation
continuity. We extend weights as \(C^1\) functions past the ends of
their intervals whenever using this identity.

Extend \(\alpha\) by zero in \(z\). Its zero traces preserve the
vertical Lipschitz bound, so
\(\delta_\varepsilon^z\alpha\to\alpha_z\) in \(L^2\).
Integrate
\(\int z\alpha_{\theta\theta}\delta_\varepsilon^z\alpha\) once in
\(\theta\), using the zero boundary values of the difference. The result
is \(-\int z\alpha_\theta\delta_\varepsilon^z\alpha_\theta\), whose
limit is \(\tfrac12\int\alpha_\theta^2\) by
\eqref{eq:clamp-differences}. The other term is an ordinary integration
in \(z\). Thus
\[
 -2\int z(\alpha+\alpha_{\theta\theta})\alpha_z
  =\int(\alpha^2-\alpha_\theta^2)
  =\int(\rho-H_U)\alpha,
\]
which completes \eqref{eq:clamp-3}.

\subsection{Two concave functions and the vertical loss}

The reference slope \(s_0\) attains equality in \eqref{eq:clamp-2}.
Use its negative as the new vertical coordinate,
\[
 y=-s_0=z/r,\qquad r=(1+y^2)^{-1/2},\qquad dz=r^3dy,
 \qquad \Omega=[-a,a]\times[-b,b].
\]
For each \(y\), the convex graph of \(A\) in \(x\) lies between
the reference graph \(kH_U\) and the horizontal chord joining their
common endpoints. The two gaps add to a product. Write
\[
 \begin{array}{ll}
 M=1/S-k,&m=-M''=k^{-3},\\
 N=r-R,&n=-N''=(1-2y^2)r^5,\\
 P=A-kN=k\alpha,&Z=N/S-A=MN-P .
 \end{array}
\]
Both \(m\) and \(n\) are positive, since \(y^2\le b^2\le1/3\).
Thus \(M,N\) are strictly concave. They vanish at the endpoints
and are positive in the interior. Both \(P\) and \(Z\) vanish
on every side of \(\Omega\).

The upper gap \(Z\) is concave in \(x\) since \(-Z_{xx}=A_{xx}\ge0\).
The lower gap \(P\) is concave in \(y\). Indeed, its slope
\(P_y=kr^3(s-s_0)\) contains exactly the factor \(r^3\) needed to
cancel the linear term in the tangent bound for \(\lambda^3\).
At \(s_0\) this convex function has value \(r^{-3}\) and derivative
\(-3z/r^2\). By \eqref{eq:clamp-2}, as measures,
\[
 \begin{aligned}
 -d_z[r^3(s-s_0)]
 &=-r^3d_zs-dz+3zr(s-s_0)\,dz\\
 &\ge\{r^3(1+s^2)^{3/2}-1+3zr(s-s_0)\}\,dz\ge0.
 \end{aligned}
\]
This proves vertical concavity even across jumps of \(s\).
In \(0\le P\le MN\), the product is only an upper bound. Even for
\(F=L\), we have \(-Z_{xx}=r/k^3>0\) on the outer branch of \(H_L\).

Write \(l=s-s_0=\alpha_z\) almost everywhere and take interior
one-sided limits at the endpoints. At \(z=e\) the left derivative of
\(H_L-H_U\) is
\[
 \frac eR-\frac{e\cos\theta}{h}\in[-D_0,0],
 \qquad D_0=b(1/S-1),
\]
and at \(-e\) the sign reverses. Since \(0\le\alpha\le H_L-H_U\)
with equality at both ends, \(0\le l(-e+)\le D_0\) and
\(-D_0\le l(e-)\le0\). Monotonicity of \(r^3l\) and \(r\ge R\) give
\[
 |r^3l|\le R^3D_0,\qquad |l|\le D_0.
\]
Thus on every vertical line \(P_y\) is bounded and nonincreasing,
with uniformly bounded variation and mean zero.

We shall use the positive measures
\[
 \mu^P(dx,dy)=dx\,\mu^P_x(dy),\qquad \mu^P_x=-D_y^2P(x,\cdot),
 \qquad
 \mu^Z=-D_x^2Z=(mN+P_{xx})\,dx\,dy=\frac{\rho}{k^3}\,dx\,dy.
\]
Here \(\mu^P_x\) is the slope measure on \((-b,b)\), with no endpoint
atoms. Its mass is uniformly bounded and its integrals against smooth
compactly supported tests depend continuously on \(x\) by the definition
of the distributional derivative. Increasing smooth approximations
of indicators of open sets, followed by a monotone class argument,
give measurability for all Borel sets. The measure \(\mu^Z\) has bounded
density. The angular traces of
\(\alpha,\alpha_\theta\) give \(P_x(\pm a,y)=0\), and \(P_x\) is jointly
continuous. At \(y=\pm b\), \(P_x=Z_x=0\) because the traces of \(P,Z\)
vanish identically.

\paragraph{The loss from the vertical slope.}
To bound the negative term in \eqref{eq:clamp-3} we need
\begin{equation}\label{eq:clamp-5}
 \int D_f\,d\theta\,dz
 \le c\int_\Omega k^{-4}P_y^2\,dx\,dy,\qquad
 c=\frac{\operatorname{asinh}b}{b}
   =R\frac{\operatorname{atanh}e}{e}\le1.
\end{equation}
The quadratic term of \(D_f\) gives a weight \(r(y)\) whose mean
is \(c\). The first inequality below lets us use this mean in place
of the maximum. The second shows that the cubic term absorbs the
Taylor remainder.

\begin{lemma}\label{lem:clamp-covariance}
If \(w\) is bounded, nonincreasing, and of mean zero on \([-b,b]\),
and \(r_0\) is even, nonnegative, and nonincreasing on \([0,b]\), then
\[
 \int r_0w^2\le
   \left(\frac1{2b}\int r_0\right)\int w^2,
 \qquad
 \int yw^3\,dy\le-\frac b2\int|w|^3\,dy .
\]
\end{lemma}

\begin{proof}
The centered falling steps
\(\psi_t(y)=1_{\{y<t\}}-(b+t)/(2b)\) give the Stieltjes representation
\(w=\int_{(-b,b)}\psi_t\,(-dw)(t)\) almost everywhere. Both sides
have derivative \(dw\) and mean zero. For \(-b<t\le t'<b\),
\(\int\psi_t\psi_{t'}=(b+t)(b-t')/(2b)>0\).
Splitting at \(t,t'\), the ratio of the \(r_0\)-weighted integral
to this integral is
\[
 \operatorname{mean}_{[-b,t]}r_0+
 \operatorname{mean}_{[t',b]}r_0-
 \operatorname{mean}_{[-b,b]}r_0.
\]
If \(t\le0\le t'\), each tail mean is no greater than the full mean.
If \(0\le t\le t'\), decreasing \(t'\) to \(t\) can only increase the
right tail mean. At that split the left interval is at least as long
as the right and its mean is at least as large. Thus the full mean is
at least half the sum of the two means. Reflection gives the remaining
case. Integrating this bound against the finite positive product
measure \((-dw)\otimes(-dw)\) proves the first assertion.

For the second, let \(Y_1,Y_2\) be independent uniform points of
\([-b,b]\) and \(W_i=w(Y_i)\). By monotonicity, the absolute
difference of the cubes is
\((W_1^3-W_2^3)\operatorname{sgn}(Y_2-Y_1)\). Conditioning on
\(Y_1\) gives mean sign \(-Y_1/b\), so by symmetry
\[
 \mathbb E|W_1^3-W_2^3|
     =-\frac2b\mathbb E[Y_1W_1^3].
\]
For real \(u,v\),
\[
 |u^3-v^3|\ge\tfrac12(u-v)(u|u|-v|v|).
\]
For opposite signs the difference is
\((|u|+|v|)(|u|-|v|)^2/2\). For equal signs the inequality follows by
factoring the difference of cubes. Taking expectations and using
\(\mathbb EW_i=0\) bounds the left side of the preceding expectation
identity below by \(\mathbb E|W_1|^3\), as required.
\end{proof}

To prove \eqref{eq:clamp-5}, let \(j(t)=(1+t^2)^{-2}\), so \(f''=2j\).
Taylor's integral formula gives
\[
 \frac{D_f}{l^2}=\int_0^1 2(1-\xi)j(s_0+\xi l)\,d\xi.
\]
Here \(j'(s_0)=4zr^5\) and
\[
 j''(t)=\frac{4(5t^2-1)}{(1+t^2)^4}
          \le\frac{625}{512}<1.23.
\]
The maximum follows by differentiating in \(t^2\), and occurs at
\(t^2=3/5\). As \(R\ge\sqrt3/2\), we have
\(1.23/(12R^3)<.16\). Consequently
\[
 \frac{D_f}{r^3l^2}\le r+\tfrac43zr^2l+.16l^2,
\]
with the limiting interpretation when \(l=0\).
Put \(w=P_y=kr^3l\). Since \(d\theta\,dz=k^{-2}r^3\,dx\,dy\), we
integrate this bound against \(k^{-4}w^2\,dx\,dy\). Using
\(|l|\le D_0\) in one factor of \(l^2\), the last two terms contribute
at most
\[
 \int_{-a}^a k^{-5}
  \left\{\frac43\int_{-b}^b yw^3\,dy+
    \frac{.16D_0}{R^3}\int_{-b}^b|w|^3\,dy\right\}dx .
\]
By Lemma~\ref{lem:clamp-covariance}, the expression in braces is at most
\[
 b\left[-\frac23+\frac{.16(1/S-1)}{R^3}\right]\int|w|^3\,dy\le0.
\]
For the last sign, \(S\ge\sqrt{2/3}\) gives \(1/S-1<1/4\), and
\(R^{-3}<8/5\), so the positive term is less than \(8/125<2/3\).
Apply the first part of the lemma to the remaining term
\(\int k^{-4}rw^2\). The mean of \(r(y)=(1+y^2)^{-1/2}\) is \(c\),
and \(r\le1\), proving \eqref{eq:clamp-5}.

\subsection{Multipliers for the two tangents}\label{sec:weights}

In \eqref{eq:clamp-3} drop \(2\rho D_\lambda\ge0\)
and use \eqref{eq:clamp-5} for the vertical loss. Since
\(\rho=N+k^3P_{xx}\) and \(d\theta\,dz=k^{-2}r^3\,dx\,dy\),
the term \((H_U+\rho)\alpha\) contributes
\(2r^3mNP+r^3PP_{xx}\) in the new coordinates. Integrating in \(x\)
and using \(P(\pm a,y)=0\) gives
\[
 J\ge\int_\Omega\{2r^3mNP-r^3P_x^2-ck^{-4}P_y^2\}\,dx\,dy .
\]
Both squares have negative signs. To control the losses we use
the two concavities together.

Take two points \((x_1,y_1),(x_2,y_2)\) in \(\Omega\)
(Figure~\ref{fig:tangents}). The vertical line through the first
and the horizontal line through the second meet at \((x_1,y_2)\).
There the tangent to \(P(x_1,\cdot)\) at \(y_1\) bounds \(P\) from
above, and the tangent to \(Z(\cdot,y_2)\) at \(x_2\) bounds \(Z\)
from above. Adding and using \(P+Z=MN\) gives
\begin{equation}\label{eq:crossed}
 M(x_1)N(y_2)\le
 \underbrace{P_1-y_1P_{y,1}}_{\text{value at }y=0}+
 \underbrace{Z_2-x_2Z_{x,2}}_{\text{value at }x=0}+
 y_2P_{y,1}+x_1Z_{x,2},
\end{equation}
where the subscripts specify the points of tangency. We assume
the indicated derivatives exist there. The mixed point enters
only through the values of \(P,Z\).
We shall average over the two points independently. If \(x_1\) and
\(y_2\) each have mean zero, the last two terms disappear, leaving
a product on the left and two tangent intercepts on the right.

\begin{figure}[htb]
\centering
% figures/tangents.tex
% Section 11. Profiles for d=e=1/2, F=(U+L)/2, generated by tangents.py.
% Normalized coordinates (x1/a,y1/b)=(-1/3,-2/5), (x2/a,y2/b)=(2/5,1/2).
% The heights of both profiles and their tangents use the same scale.
\begin{tikzpicture}[font=\small,line join=round,line cap=round,>=Latex]
 \begin{scope}[x=1.59217cm,y=1.30cm,shift={(0,.83)}]
  \path[fill=navy!3,draw=navy!75] (-1,-1) rectangle (1,1);
  \node[navy!75,font=\small] at (.72,-.66) {$\Omega$};
  \coordinate (recta) at (-0.3333333,-0.4000000);
  \coordinate (rectb) at (0.4000000,0.5000000);
  \coordinate (rectc) at (-0.3333333,0.5000000);
  \draw[teal,very thick,->,shorten >=3pt] (recta)--(rectc);
  \draw[navy,very thick,->,shorten >=3pt] (rectb)--(rectc);
  \fill[teal] (recta) circle(1.55pt) node[below=1.2pt] {$(x_1,y_1)$};
  \fill[navy] (rectb) circle(1.55pt) node[below=1.2pt] {$(x_2,y_2)$};
  \fill (rectc) circle(1.6pt) node[above=.9pt] {$(x_1,y_2)$};
 \end{scope}
 \begin{scope}[shift={(4.55,0)},x=1.77cm,y=1.16cm]
  \draw[thin] (-1,0)--(1,0);
  \draw[thin] (-1.0000000,0.0000000)--(-1.0000000,-0.0550000) node[below,inner sep=1.3pt] {$-b$};
  \draw[thin] (0.0000000,0.0000000)--(0.0000000,-0.0550000) node[below,inner sep=1.3pt] {$0$};
  \draw[thin] (1.0000000,0.0000000)--(1.0000000,-0.0550000) node[below,inner sep=1.3pt] {$b$};
  \draw[thin,gray] (-0.4000000,0.0000000) node[below,black] {$y_1$}--(-0.4000000,0.7686644);
  \draw[thin,gray] (0.5000000,0.0000000) node[below,black] {$y_2$}--(0.5000000,0.6930142);
  \draw[teal,very thick] plot coordinates {
   (-1.0000000,0.0000000) (-0.9833333,0.0565036) (-0.9666667,0.1050556) (-0.9500000,0.1457684)
   (-0.9333333,0.1787411) (-0.9166667,0.2048681) (-0.9000000,0.2295807) (-0.8833333,0.2538729)
   (-0.8666667,0.2777432) (-0.8500000,0.3011899) (-0.8333333,0.3242114) (-0.8166667,0.3468061)
   (-0.8000000,0.3689725) (-0.7833333,0.3907090) (-0.7666667,0.4120139) (-0.7500000,0.4328858)
   (-0.7333333,0.4533232) (-0.7166667,0.4733245) (-0.7000000,0.4928883) (-0.6833333,0.5120130)
   (-0.6666667,0.5306973) (-0.6500000,0.5489396) (-0.6333333,0.5667387) (-0.6166667,0.5840931)
   (-0.6000000,0.6010016) (-0.5833333,0.6174627) (-0.5666667,0.6334752) (-0.5500000,0.6490378)
   (-0.5333333,0.6641493) (-0.5166667,0.6788085) (-0.5000000,0.6930142) (-0.4833333,0.7067653)
   (-0.4666667,0.7200607) (-0.4500000,0.7328994) (-0.4333333,0.7452802) (-0.4166667,0.7572022)
   (-0.4000000,0.7686644) (-0.3833333,0.7796660) (-0.3666667,0.7902059) (-0.3500000,0.8002835)
   (-0.3333333,0.8098977) (-0.3166667,0.8190479) (-0.3000000,0.8277334) (-0.2833333,0.8359533)
   (-0.2666667,0.8437071) (-0.2500000,0.8509942) (-0.2333333,0.8578138) (-0.2166667,0.8641656)
   (-0.2000000,0.8700489) (-0.1833333,0.8754633) (-0.1666667,0.8804083) (-0.1500000,0.8848836)
   (-0.1333333,0.8888887) (-0.1166667,0.8924235) (-0.1000000,0.8954875) (-0.0833333,0.8980805)
   (-0.0666667,0.9002024) (-0.0500000,0.9018529) (-0.0333333,0.9030320) (-0.0166667,0.9037394)
   (0.0000000,0.9039753) (0.0166667,0.9037394) (0.0333333,0.9030320) (0.0500000,0.9018529)
   (0.0666667,0.9002024) (0.0833333,0.8980805) (0.1000000,0.8954875) (0.1166667,0.8924235)
   (0.1333333,0.8888887) (0.1500000,0.8848836) (0.1666667,0.8804083) (0.1833333,0.8754633)
   (0.2000000,0.8700489) (0.2166667,0.8641656) (0.2333333,0.8578138) (0.2500000,0.8509942)
   (0.2666667,0.8437071) (0.2833333,0.8359533) (0.3000000,0.8277334) (0.3166667,0.8190479)
   (0.3333333,0.8098977) (0.3500000,0.8002835) (0.3666667,0.7902059) (0.3833333,0.7796660)
   (0.4000000,0.7686644) (0.4166667,0.7572022) (0.4333333,0.7452802) (0.4500000,0.7328994)
   (0.4666667,0.7200607) (0.4833333,0.7067653) (0.5000000,0.6930142) (0.5166667,0.6788085)
   (0.5333333,0.6641493) (0.5500000,0.6490378) (0.5666667,0.6334752) (0.5833333,0.6174627)
   (0.6000000,0.6010016) (0.6166667,0.5840931) (0.6333333,0.5667387) (0.6500000,0.5489396)
   (0.6666667,0.5306973) (0.6833333,0.5120130) (0.7000000,0.4928883) (0.7166667,0.4733245)
   (0.7333333,0.4533232) (0.7500000,0.4328858) (0.7666667,0.4120139) (0.7833333,0.3907090)
   (0.8000000,0.3689725) (0.8166667,0.3468061) (0.8333333,0.3242114) (0.8500000,0.3011899)
   (0.8666667,0.2777432) (0.8833333,0.2538729) (0.9000000,0.2295807) (0.9166667,0.2048681)
   (0.9333333,0.1787411) (0.9500000,0.1457684) (0.9666667,0.1050556) (0.9833333,0.0565036)
   (1.0000000,0.0000000)
  };
  \draw[teal,densely dashed,thick] (-0.8000000,0.4990953)--(0.7250000,1.5268276);
  \draw[rust,thick] (0.5000000,0.6930142)--(0.5000000,1.3751949);
  \fill[teal] (-0.4000000,0.7686644) circle(1.7pt);
  \fill[white,draw=rust,line width=.72pt] (0.5000000,1.3751949) circle(1.95pt);
  \node[teal!80!black] at (-0.4000000,1.6400000) {$P(x_1,y)$};
 \end{scope}
 \begin{scope}[shift={(9.02,0)},x=1.77cm,y=1.16cm]
  \draw[thin] (-1,0)--(1,0);
  \draw[thin] (-1.0000000,0.0000000)--(-1.0000000,-0.0550000) node[below,inner sep=1.3pt] {$-a$};
  \draw[thin] (0.0000000,0.0000000)--(0.0000000,-0.0550000) node[below,inner sep=1.3pt] {$0$};
  \draw[thin] (1.0000000,0.0000000)--(1.0000000,-0.0550000) node[below,inner sep=1.3pt] {$a$};
  \draw[thin,gray] (0.4000000,0.0000000) node[below,black] {$x_2$}--(0.4000000,0.8507560);
  \draw[thin,gray] (-0.3333333,0.0000000) node[below,black] {$x_1$}--(-0.3333333,0.8960151);
  \draw[navy,very thick] plot coordinates {
   (-1.0000000,0.0000000) (-0.9833333,0.0530829) (-0.9666667,0.1027180) (-0.9500000,0.1488477)
   (-0.9333333,0.1914142) (-0.9166667,0.2303587) (-0.9000000,0.2656222) (-0.8833333,0.2971450)
   (-0.8666667,0.3248669) (-0.8500000,0.3496169) (-0.8333333,0.3738237) (-0.8166667,0.3976262)
   (-0.8000000,0.4210206) (-0.7833333,0.4440032) (-0.7666667,0.4665703) (-0.7500000,0.4887182)
   (-0.7333333,0.5104432) (-0.7166667,0.5317417) (-0.7000000,0.5526100) (-0.6833333,0.5730445)
   (-0.6666667,0.5930417) (-0.6500000,0.6125980) (-0.6333333,0.6317098) (-0.6166667,0.6503738)
   (-0.6000000,0.6685865) (-0.5833333,0.6863445) (-0.5666667,0.7036444) (-0.5500000,0.7204830)
   (-0.5333333,0.7368571) (-0.5166667,0.7527634) (-0.5000000,0.7681988) (-0.4833333,0.7831603)
   (-0.4666667,0.7976448) (-0.4500000,0.8116495) (-0.4333333,0.8251714) (-0.4166667,0.8382078)
   (-0.4000000,0.8507560) (-0.3833333,0.8628133) (-0.3666667,0.8743773) (-0.3500000,0.8854453)
   (-0.3333333,0.8960151) (-0.3166667,0.9060844) (-0.3000000,0.9156509) (-0.2833333,0.9247126)
   (-0.2666667,0.9332675) (-0.2500000,0.9413136) (-0.2333333,0.9488493) (-0.2166667,0.9558727)
   (-0.2000000,0.9623824) (-0.1833333,0.9683768) (-0.1666667,0.9738545) (-0.1500000,0.9788144)
   (-0.1333333,0.9832553) (-0.1166667,0.9871761) (-0.1000000,0.9905760) (-0.0833333,0.9934541)
   (-0.0666667,0.9958099) (-0.0500000,0.9976428) (-0.0333333,0.9989522) (-0.0166667,0.9997380)
   (0.0000000,1.0000000) (0.0166667,0.9997380) (0.0333333,0.9989522) (0.0500000,0.9976428)
   (0.0666667,0.9958099) (0.0833333,0.9934541) (0.1000000,0.9905760) (0.1166667,0.9871761)
   (0.1333333,0.9832553) (0.1500000,0.9788144) (0.1666667,0.9738545) (0.1833333,0.9683768)
   (0.2000000,0.9623824) (0.2166667,0.9558727) (0.2333333,0.9488493) (0.2500000,0.9413136)
   (0.2666667,0.9332675) (0.2833333,0.9247126) (0.3000000,0.9156509) (0.3166667,0.9060844)
   (0.3333333,0.8960151) (0.3500000,0.8854453) (0.3666667,0.8743773) (0.3833333,0.8628133)
   (0.4000000,0.8507560) (0.4166667,0.8382078) (0.4333333,0.8251714) (0.4500000,0.8116495)
   (0.4666667,0.7976448) (0.4833333,0.7831603) (0.5000000,0.7681988) (0.5166667,0.7527634)
   (0.5333333,0.7368571) (0.5500000,0.7204830) (0.5666667,0.7036444) (0.5833333,0.6863445)
   (0.6000000,0.6685865) (0.6166667,0.6503738) (0.6333333,0.6317098) (0.6500000,0.6125980)
   (0.6666667,0.5930417) (0.6833333,0.5730445) (0.7000000,0.5526100) (0.7166667,0.5317417)
   (0.7333333,0.5104432) (0.7500000,0.4887182) (0.7666667,0.4665703) (0.7833333,0.4440032)
   (0.8000000,0.4210206) (0.8166667,0.3976262) (0.8333333,0.3738237) (0.8500000,0.3496169)
   (0.8666667,0.3248669) (0.8833333,0.2971450) (0.9000000,0.2656222) (0.9166667,0.2303587)
   (0.9333333,0.1914142) (0.9500000,0.1488477) (0.9666667,0.1027180) (0.9833333,0.0530829)
   (1.0000000,0.0000000)
  };
  \draw[navy,densely dashed,thick] (-0.5650000,1.5631106)--(0.8000000,0.5554795);
  \draw[rust,thick] (-0.3333333,0.8960151)--(-0.3333333,1.3920963);
  \fill[navy] (0.4000000,0.8507560) circle(1.7pt);
  \fill[white,draw=rust,line width=.72pt] (-0.3333333,1.3920963) circle(1.95pt);
  \node[navy!80!black] at (0.4000000,1.6400000) {$Z(x,y_2)$};
 \end{scope}
\end{tikzpicture}\par

\caption{The arrows meet at \((x_1,y_2)\). The two profiles for
\(d=e=1/2\), \(F=(U+L)/2\), share a vertical scale. The filled dots
on the curves mark tangency at \(y_1\) and \(x_2\). At \(y_2\) and
\(x_1\), respectively, the curve heights add to \(M(x_1)N(y_2)\)
and the tangent heights (open circles) add to the upper bound
in \eqref{eq:crossed}.}
\label{fig:tangents}
\end{figure}

Alongside the change \(D\) in integrated support and the change
\(J\) in paired area, put \(Q=\int_\Omega mnP\,dx\,dy\), the
weighted change in section supports relative to \(U\). We seek
\(J\ge I_N+cI_M-\Delta Q\), where \(\Delta\) depends only on
the rectangle and \(I_N,I_M\) control the two intercepts.
Since \(P+Z=MN\), the complementary gap \(Z\) has weighted
integral \(H_0-Q\), where \(H_0=\int_\Omega mnMN\,dx\,dy\).
Averaging the two tangent inequalities independently gives a
weighted version of \(Q(H_0-Q)\). We control each factor by
bounding the variation of its weight.

\paragraph{Choice of multipliers.}
Integrating \(P\) against \(d\mu^Z=(mN+P_{xx})\,dx\,dy\) produces
\(-P_x^2\) by parts. Similarly, integrating \(Z=MN-P\) against
\(\mu^P\) produces \(-P_y^2\). To control the intercepts we must
also include the slopes \(P_y,Z_x\).

Consider either triple
\[
 (W,A_0,\ell)=(M,k^{-4},a)\quad\hbox{or}\quad(N,r^3,b),
\]
and let \(t\in[-\ell,\ell]\) be its coordinate. Put
\(j=-W''\), \(d_W=-W'(\ell)\), so \(d_M=q\) and \(d_N=eR^2\).
We seek an odd \(B\), an even \(C\) and a constant \(L_W\) satisfying
\[
 C-\tfrac12B'=A_0,\qquad CW+BW'=L_Wj .
\]
The first equation gives the weight of the square in
\eqref{eq:clamp-8} below. The second makes the linear correction
a multiple of \(Q\). Eliminating \(C\) gives
\((W^2B)'=2W(L_Wj-A_0W)\). Since \(W^2B\) must vanish at both
ends, integration determines \(L_W\). Thus we set
\[
 \begin{gathered}
 \tau_W=\int_{-\ell}^{\ell}jW
        =\int_{-\ell}^{\ell}(W')^2,\qquad
 L_W=\frac{\int_{-\ell}^{\ell}A_0W^2}{\tau_W},\\
 B(t)=\frac2{W(t)^2}\int_0^t W(s)\{L_Wj(s)-A_0(s)W(s)\}\,ds,
 \qquad C=A_0+\tfrac12B'\quad (|t|<\ell).
 \end{gathered}
\]
Subscripts distinguish the two choices of \(B,C\). The denominators
are positive on the open interval. The numerator of \(B\) vanishes
at \(\ell\) by evenness of the integrand and the choice of \(L_W\).
For \(\delta=\ell-t\downarrow0\) this numerator equals
\(-L_Wj(\ell)d_W\delta^2+O(\delta^3)\), since
\(W(t)=d_W\delta+O(\delta^2)\). Both numerator and denominator
have double zeros, so \(B\) extends smoothly with
\[
 B(\ell)=-\frac{L_Wj(\ell)}{d_W},\qquad
 B(-\ell)=\frac{L_Wj(\ell)}{d_W}.
\]
The identity holds on the whole interval. We need two signs on
the positive half,
\begin{equation}\label{eq:clamp-6}
 \begin{aligned}
 CW+BW'&=L_Wj &&(-\ell\le t\le\ell),\\
 B&\le0,\qquad tC+B\ge0 &&(0\le t\le\ell).
 \end{aligned}
\end{equation}

Writing a profile as \(P_0=I+tP_0'\), with tangent intercept \(I\),
gives \(CP_0+BP_0'=CI+(tC+B)P_0'\). The signs let us bound this
expression from below by evaluating the two tangents drawn at \(t\)
to \(P_0\) and \(W\) at the right endpoint.

The ratio \(A_0W/j\) decreases on the positive
half interval. For \(M\) it is \(M/k\). For \(N\), putting \(s=t^2\),
it is
\[
 \frac{(r-R)(1+s)}{1-2s},\qquad
 \frac{d}{ds}\frac{(r-R)(1+s)}{1-2s}
   =\frac{r(5/2+s)-3R}{(1-2s)^2}.
\]
The numerator is negative at zero, since \(R\ge\sqrt3/2>5/6\).
Its derivative is \((s/2-1/4)r^3<0\) for \(s\le1/3\).
As \(L_W\) is the mean of \(A_0W/j\) under the weight \(jW\),
the integrand defining \(B\) changes sign once, from negative to
positive. Its cumulative integral is nonpositive, proving \(B\le0\).

For the other sign put
\[
 D_1=W-tW'>0,\qquad T_1=\frac{tL_Wj}{D_1}.
\]
The identity in \eqref{eq:clamp-6} gives
\(tC+B=(D_1/W)(T_1+B)\) in the interior. Multiplying \(T_1+B\)
by \(W^2\) gives a function vanishing at \(0\) and \(\ell\).
Differentiating and using \(D_1'=tj\) gives
\[
 [W^2(T_1+B)]'=W^2A_0(L_W\mathcal F-2),\qquad
 \mathcal F=\frac{j}{A_0D_1}
       \left(3+\frac{tj'}j-\frac{t^2j}{D_1}\right).
\]
It suffices to show that \(\mathcal F\) decreases. Then the derivative
can change sign only from positive to negative, so the function with
zero endpoint values is nonnegative. For \(M\), writing
\(K_0=\sqrt{1+a^2}=1/S\), we have \(D_1=K_0-1/k\) and
\[
 \mathcal F=\frac3{K_0k-1}-\frac{k^2-1}{(K_0k-1)^2},\qquad
 \frac{d\mathcal F}{dk}
   =\frac{K_0-(3K_0^2-2)k}{(K_0k-1)^3}<0.
\]
Indeed \(k\ge1\), \(K_0>1\), and \(3K_0^2-2>K_0\).
For \(N\), set \(s=t^2\) and \(w=D_1/r^3\). Then
\[
 D_1=N+sr^3,\qquad w\ge s,\qquad
 \mathcal F=\frac{3(1-4s)r^4}{D_1}
             -\frac{s(1-2s)^2r^7}{D_1^2}.
\]
Using \(dD_1/ds=j/2\) gives
\[
 \frac{D_1^3}{r^{12}}\frac{d\mathcal F}{ds}
 =-6(3-2s)w^2
   -(1-2s)\left(\frac52-\frac{29}2s+s^2\right)w
   +s(1-2s)^3.
\]
For \(s>0\), the right side is a downward quadratic in \(w\) with
positive constant term, so it has exactly one positive root. Its value
at \(w=s\) is
\[
 -\tfrac32s(2s+1)(2s^2+s+1)<0.
\]
Its positive root is therefore less than \(s\), and it is negative for
all \(w\ge s\). At \(s=0\) it is
\(-18w^2-(5/2)w<0\). Thus \(\mathcal F\) decreases in both cases.
We obtain \(W^2(T_1+B)\ge0\), which proves the last sign
in \eqref{eq:clamp-6}, including the endpoint by continuity.

\paragraph{A lower bound in terms of the intercept.}
Use the even positive weights
\[
 w_N(t)=\frac{L_N(1-|t|/b)}{N(t)}\quad (|t|<b),\qquad
 w_M(t)=\frac{L_M}{aq}
              \left(1+\frac{1-|t|/a}{3}\right).
\]
They extend continuously to the endpoints, with value
\(L_W/(\ell d_W)\), and decrease with \(|t|\). For \(w_N\), the
last assertion follows from
\[
 \frac{d}{dt}\frac{b-t}{N(t)}
    =-\frac{N(t)+(b-t)N'(t)}{N(t)^2}\le0,
\]
because the numerator is the tangent value of the concave \(N\) at \(b\).

If \(P_0\) is any nonnegative concave function vanishing at
\(\pm\ell\), then at every differentiability point
\begin{equation}\label{eq:clamp-7}
 CP_0+BP_0'\ge w_Wj(P_0-tP_0')\ge0.
\end{equation}
To see this for \(0\le t<\ell\), let \(I=P_0-tP_0'\). The tangent
inequality at \(0,\ell\) gives \(I\ge P_0(0)\ge0\) and
\(P_0'\ge-I/\ell\). Equation~\eqref{eq:clamp-6} therefore yields
\[
 CP_0+BP_0'=CI+(tC+B)P_0'
       \ge\frac{C(\ell-t)-B}{\ell}I.
\]
Moreover,
\[
 W\{C(\ell-t)-B\}
 =(\ell-t)L_Wj-B\{W+(\ell-t)W'\}\ge(\ell-t)L_Wj.
\]
Here \(W+(\ell-t)W'\) is the value at \(\ell\) of the tangent
drawn at \(t\), hence nonnegative.
Thus \(CP_0+BP_0'\ge [L_W(\ell-t)/(\ell W)]jI\), which gives
\eqref{eq:clamp-7} directly for \(N\). For \(M\) we use a simpler
linear lower bound for the factor in brackets. Put \(\xi=t/a\) and
\(v=q^2\). Dividing \(L_M(a-t)/(aM(t))\) by \(L_M/(aq)\) gives
\[
 \frac{q(a-t)}{M(t)}
 =\frac{1+\sqrt{1-v+v\xi^2}}{1+\xi}
 \ge1+\frac{(1-v)(1-\xi)}{1+\xi}
 \ge1+\frac{1-\xi}{3}.
\]
The first inequality follows by squaring
\(\sqrt{1-v+v\xi^2}\ge1-v+v\xi\), whose squared difference is
\(v(1-v)(1-\xi)^2\). The second uses \(v\le1/3\).
Reflection proves the assertion for negative \(t\).
The same inequality holds at endpoints with finite one-sided slopes
by taking limits.

\paragraph{Recovering the area bound.}
All unmarked two-dimensional integrals from now on are over \(\Omega\)
with measure \(dx\,dy\). Set
\[
 H_0=\tau_M\tau_N,\qquad
 u=\frac Q{H_0},\qquad \Delta=cL_M-L_N .
\]
Since \(H_0=\int mnMN\) and \(P+Z=MN\), we have \(0\le u\le1\).
If \(Q=0\), positivity of \(m,n\) and continuity give \(P=0\).
Then \(H=H_U\), so the inverse maximum formula gives \(G=G_0\).
Thus \(Q>0\) whenever \(F\ne U\).

Define the nonnegative energies
\[
 I_N=\int(C_N(y)P+B_N(y)P_y)\,d\mu^Z,\qquad
 I_M=\int(C_M(x)Z+B_M(x)Z_x)\,d\mu^P .
\]
Their nonnegativity follows from \eqref{eq:clamp-7}, applied to the
vertical sections of \(P\) and the horizontal sections of \(Z\).
The slope \(P_y\) exists \(\mu^Z\)-almost everywhere since \(\mu^Z\)
has a density. The second integrand is continuous, so it can be
integrated even against the singular part of \(\mu^P\).
We now rewrite the area bound at the start of this subsection as
\begin{equation}\label{eq:clamp-8}
 \begin{aligned}
 J&\ge\int\{2r^3mNP-r^3P_x^2-ck^{-4}P_y^2\}\\
  &=I_N+cI_M-\Delta Q.
 \end{aligned}
\end{equation}
The two energies satisfy
\[
 \begin{aligned}
 I_N&=\int(2r^3mN-L_Nmn)P-\int r^3P_x^2,\\
 I_M&=L_MQ-\int k^{-4}P_y^2.
 \end{aligned}
\]
In \(I_N\), integrate the term \(mNB_NP_y\) in \(y\). In
\(I_M\), insert \(Z=MN-P\)
and use \(\int N\,d\mu^P_x=\int_{-b}^b nP\,dy\), obtained by two
integrations by parts since \(P,N\) vanish at both ends. These give
the linear terms above by the identities
\[
 (C_N-B_N')N-B_NN'=2r^3N-L_Nn,\qquad
 C_MM+B_MM'=L_Mm.
\]
For the quadratic terms involving \(C\), ordinary and Stieltjes
integration by parts, respectively, give
\[
 \int C_NPP_{xx}=-\int C_NP_x^2,\qquad
 -\int C_MP\,d\mu^P=-\int C_MP_y^2 .
\]
In the two remaining terms, moving a derivative directly onto a
slope would require a mixed derivative \(P_{xy}\). We use centered
differences as in \eqref{eq:clamp-differences}. The mode of
convergence matters because \(\mu^P\) may charge a Lebesgue null set.

For the first term, extend \(P\) by zero in \(y\). Its zero traces
and bounded vertical slope give \(\delta_\varepsilon^yP\to P_y\)
in \(L^2\), sufficient since \(P_{xx}\) is bounded. The differences
vanish at \(x=\pm a\). Integrating in \(x\) and applying
\eqref{eq:clamp-differences} to the zero extension of \(P_x\) gives
\[
 \int B_NP_yP_{xx}
 =-\lim_{\varepsilon\to0}
     \int B_NP_x\delta_\varepsilon^yP_x
 =\tfrac12\int B_N'P_x^2.
\]
For the second term, extend \(P\) and \(P_y\) by zero in \(x\).
Now \(P=P_x=0\)
at \(x=\pm a\), so the extended horizontal derivative is continuous
and \(\delta_\varepsilon^xP\to P_x\) uniformly. This convergence
holds in \(L^1(\mu^P)\) since the vertical slope bound gives
\(\sup_x\mu^P_x((-b,b))<\infty\). On each vertical line the test
function \(\delta_\varepsilon^xP\) is Lipschitz and vanishes at
\(y=\pm b\). Its derivative in \(y\) is
\(\delta_\varepsilon^xP_y\) almost everywhere. Stieltjes integration
by parts followed by \eqref{eq:clamp-differences} therefore gives
\[
 -\int B_MP_x\,d\mu^P
 =-\lim_{\varepsilon\to0}
     \int B_MP_y\delta_\varepsilon^xP_y
 =\tfrac12\int B_M'P_y^2.
\]
Thus each square has coefficient \(-C+B'/2=-A_0\) in its energy.
This proves \eqref{eq:clamp-8}. The zero extensions were used only
in the difference quotients. The measure \(\mu^P_x\) still records
only the changes in slope on \((-b,b)\).

\subsection{Crossing the tangents}

We shall average \eqref{eq:crossed} with the weights in
\eqref{eq:clamp-7}. To compare the resulting product with
\(Q(H_0-Q)\), we need to know how much the mean of \(w_W\)
can change when a concave profile replaces \(W\). The largest
mean occurs for the tent \(\ell-|t|\). Write
\[
 \bar w_W=\frac{\int jWw_W}{\tau_W},\qquad
 \widehat w_W=
   \frac{\int j(t)(\ell-|t|)w_W(t)\,dt}{\int j(t)(\ell-|t|)\,dt},\qquad
 \sigma_W=\frac{\widehat w_W}{\bar w_W}-1.
\]
For every nonnegative concave \(P_0\) with zero endpoint values,
\begin{equation}\label{eq:clamp-9}
 \int jw_WP_0\le\widehat w_W\int jP_0.
\end{equation}
To prove it, symmetrize \(P_0\), which changes neither integral.
For \(0\le t<s<\ell\), concavity on \([t,\ell]\) gives
\(P_0(s)\ge P_0(t)(\ell-s)/(\ell-t)\). Hence
\(f_1(t)=P_0(t)/(\ell-t)\) is nondecreasing on \([0,\ell)\),
whereas \(w_W\) is nonincreasing.
Their covariance under the probability measure proportional to
\(j(t)(\ell-t)\,dt\) is therefore nonpositive, as follows by integrating
\((f_1(t)-f_1(s))(w_W(t)-w_W(s))\le0\) against the product measure.
The factor \(\ell-t\) in the measure cancels the denominator of
\(f_1\), so this proves \eqref{eq:clamp-9} even for infinite endpoint
slopes. Taking \(P_0=W\) gives \(\sigma_W\ge0\).
The same product identity gives nonnegative covariance when both
functions are increasing.

The linear terms in \eqref{eq:crossed} will vanish if the first
moment of each line measure is zero. On horizontal lines the
prescribed first derivatives ensure this. On vertical lines the
endpoint slopes may vary, but we can add mass at \(y=\pm b\)
without changing \(I_M\), since \(Z=Z_x=0\) there. Write
\[
 p_-(x)=P_y(x,-b+),\qquad p_+(x)=P_y(x,b-).
\]
These slopes are finite and measurable, and \(0\le P\le MN\) gives
\[
 0\le p_-\le d_NM,\qquad -d_NM\le p_+\le0.
\]
We add the differences between these slopes and those of \(MN\)
at the two ends. On each vertical line define
\[
 \widehat\mu^P_x
 =\mu^P_x+(d_NM-p_-)\delta_{-b}+(d_NM+p_+)\delta_b,
 \qquad \widehat\mu^P(dx,dy)=dx\,\widehat\mu^P_x(dy).
\]
The added masses are nonnegative. Stieltjes integration gives
\[
 \mu^P_x((-b,b))=p_--p_+,\qquad
 \int_{(-b,b)}y\,d\mu^P_x=-b(p_-+p_+).
\]
The added atoms have first moment \(b(p_-+p_+)\), precisely
canceling the interior moment. Thus
\begin{equation}\label{eq:clamp-moments}
 \int d\widehat\mu^P_x=2d_NM(x),\qquad
 \int y\,d\widehat\mu^P_x=0,\qquad
 \int N\,d\widehat\mu^P_x=\int_{-b}^b nP\,dy.
\end{equation}
The last identity was used for \(I_M\) above and persists because
\(N(\pm b)=0\).

On each horizontal line, let \(\mu^Z_y=-Z_{xx}(x,y)\,dx\).
Because \(P_x(\pm a,y)=0\),
\[
 Z_x(-a,y)=d_MN(y),\qquad Z_x(a,y)=-d_MN(y).
\]
Consequently
\begin{equation}\label{eq:clamp-horizontal-moments}
 \int d\mu^Z_y=2d_MN(y),\qquad
 \int x\,d\mu^Z_y=0,\qquad
 \int M\,d\mu^Z_y=\int_{-a}^a mZ\,dx .
\end{equation}
For example, the first moment is
\(-[xZ_x]_{-a}^a+[Z]_{-a}^a=0\).

Integrate \eqref{eq:crossed} against the product of the finite measures
\[
 d\xi_1=n(y_1)w_N(y_1)\,d\mu^Z(x_1,y_1),\qquad
 d\xi_2=m(x_2)w_M(x_2)\,d\widehat\mu^P(x_2,y_2).
\]
This product uses two copies of \(\Omega\), so no pointwise product of
singular measures is involved. The first tangent exists at a set of full
\(\xi_1\)-measure, since \(\mu^Z\) has bounded density. The second exists
everywhere, including the added endpoints, where \(Z=Z_x=0\).
All integrands are bounded, so Fubini's theorem applies.

Equations~\eqref{eq:clamp-moments} and
\eqref{eq:clamp-horizontal-moments} give
\[
 \begin{gathered}
 \xi_1(\Omega)=2d_M\tau_N\bar w_N,\qquad
 \xi_2(\Omega)=2d_N\tau_M\bar w_M,\\
 \int x_1\,d\xi_1=0,\qquad \int y_2\,d\xi_2=0 .
 \end{gathered}
\]
For example, the integral of \(y_2P_{y,1}\) is
\((\int P_y\,d\xi_1)(\int y\,d\xi_2)=0\), and the other crossed
term vanishes in the same way. The integral of the left side factors as
\[
 \left[\int M\,d\xi_1\right]\left[\int N\,d\xi_2\right]
 =\left[\int mnw_NZ\right]\left[\int mnw_MP\right],
\]
by the last identity on each family of lines. By \eqref{eq:clamp-7},
the first intercept integrates against \(\xi_1\) to at most \(I_N\)
and the second against \(\xi_2\) to at most \(I_M\). Each is
multiplied by the mass of the other measure, giving
\begin{equation}\label{eq:clamp-10}
 \left[\int mnw_MP\right]\left[\int mnw_NZ\right]
 \le2d_N\tau_M\bar w_M I_N+2d_M\tau_N\bar w_N I_M .
\end{equation}

For lower bounds on the two factors we apply \eqref{eq:clamp-9}
to the complementary profiles. Horizontally,
\(\int mnw_MZ\le\widehat w_M(H_0-Q)\). Subtracting from
\(\int mnw_M\,MN=\bar w_MH_0\) and arguing vertically with \(P\)
in the same way, gives
\[
 \begin{aligned}
 \int mnw_MP&\ge\bar w_MH_0\{u-\sigma_M(1-u)\},\\
 \int mnw_NZ&\ge\bar w_NH_0\{1-(1+\sigma_N)u\}.
 \end{aligned}
\]
The minimum of \(w_M\) is \(L_M/(aq)\) and its maximum is
\(4L_M/(3aq)\), so the first factor is also at least
\((3/4)\bar w_MQ\). When \(1-(1+\sigma_N)u>0\), these lower bounds
can be multiplied. Nonnegativity of \(I_N,I_M\), followed by
\eqref{eq:clamp-8} and \eqref{eq:clamp-10}, yields
\begin{equation}\label{eq:clamp-11}
 \begin{aligned}
 \frac JQ&\ge
 \Lambda\max\left\{\frac34,\,
          1-\sigma_M\frac{1-u}{u}\right\}
       [1-(1+\sigma_N)u]-\Delta,\\
 \Lambda&=\min\{\Lambda_N,\Lambda_M\}
   =\min\left\{\frac{\bar w_N\tau_N}{2d_N},
               \frac{c\bar w_M\tau_M}{2d_M}\right\}>0.
 \end{aligned}
\end{equation}
Explicitly, multiply \eqref{eq:clamp-10} by the smaller of
\((2d_N\tau_M\bar w_M)^{-1}\) and
\(c(2d_M\tau_N\bar w_N)^{-1}\). The right side is then at most
\(I_N+cI_M\). Division by \(Q>0\) gives the displayed estimate.
If the bracket is nonpositive, \eqref{eq:clamp-11} follows
directly from \(J/Q\ge-\Delta\). It therefore holds for every
\(F\ne U\), independently of \eqref{eq:clamp-1}.

% sections/clampbounds.tex
\subsection{Choosing the nearer filling}\label{sec:clampbounds-budget}

We now use \eqref{eq:clamp-1}. Choosing \(U\) nearer in integrated
support gives \(2D\le D_{\rm tot}\). To keep the bracket
\(1-(1+\sigma_N)u\) in \eqref{eq:clamp-11} positive, we need a bound on
\(u=Q/H_0\). We shall obtain it from \(2D+J\). The same calculation
will tell us when \(L\) has smaller area, in which case we can also
use the stronger bound \(J\le\mathcal D<0\).

In \(D+J/2\) the two terms in \(D_f\) in \eqref{eq:clamp-3} cancel.
Dropping the nonnegative term \(\rho(\alpha/2+D_\lambda)\) gives
\[
 D+\frac J2\ge
 \int\frac{3r-R}{2}\alpha\dd\theta\dd z,
 \qquad
 Q=\int(1-3z^2)\alpha\dd\theta\dd z .
\]
The expression for \(Q\) follows from \(Q=\int mnP\) by
\(dx=k^2\,d\theta\) and \(dy=r^{-3}\,dz\).
Since \(e\le1/2\), the weight \(1-3z^2\) is positive. The ratio
\((3r-R)/(2(1-3z^2))\) increases with \(|z|\), as its derivative
in \(z^2\) has the sign of \(5-3z^2-2rR>0\).
For fixed \(\theta\) the even part of \(\alpha\) is concave in \(y=z/r\)
and vanishes at the endpoints. Its ratio to the tent \(b-|y|\) is
therefore nondecreasing in \(|y|\). The two increasing ratios have
nonnegative covariance under the weight \((1-3z^2)(b-z/r)\dd z\)
on \([0,e]\). Integrating the covariance inequality in \(\theta\)
gives \(D+J/2\ge B_\circ Q\), where \(B_\circ\) is the ratio
obtained by replacing \(\alpha\) by the tent. Indeed,
\[
 \begin{aligned}
 \int_0^e(1-3z^2)(b-z/r)\dd z&=\int_0^e z/r\dd z=1-R,\\
 \int_0^e\frac{3r-R}{2}(b-z/r)\dd z
 &=\frac34b\omega-\frac12e^2+\frac12R(1-R).
 \end{aligned}
\]
For the first, integrate by parts with \((z-z^3)'=1-3z^2\) and
\((z/r)'=r^{-3}\). Thus
\[
 B_\circ
 =\frac{3b\omega/4-e^2/2+R(1-R)/2}{1-R}
 =\frac34\left(\frac{\arcsin e}{e}
       +\frac{\arcsin e}{e\sqrt{1-e^2}}\right)-\frac12 .
\]
The first bound holds for every filling. Only the second uses both
bounds in \eqref{eq:clamp-1}.
\begin{equation}
 2B_\circ Q
 \le 2D+J
 \le D_{\rm tot}+\min(0,\mathcal D)
 \le D_{\rm tot}+\frac{\mathcal D}{2}
 =:\Phi(d,e).
\label{eq:clampbounds-support}
\end{equation}

Thus \(0<Q\le Q_*:=\Phi(d,e)/(2B_\circ)\). The last inequality
uses \(\min(0,\mathcal D)\le\mathcal D/2\).
This choice of upper bound lets us evaluate \(2\Phi\) by setting
\(F=L\) in \eqref{eq:clamp-4}. Let
\[
\begin{gathered}
 R'=\sqrt{1-d^2},\qquad
 \gamma=\arcsin(e/R'),\qquad
 \zeta=\arcsin(de/(RR')),\\
 f_0(s)=\frac{\arcsin s}{s\sqrt{1-s^2}},\quad f_0(0)=1.
\end{gathered}
\]
We claim
\begin{equation}
\begin{aligned}
 \Phi(d,e)
 &=4(\zeta-e\beta-d\gamma+R\omega\beta)\\
 &=4\int_0^d\int_0^e
 \frac{t^2s^2f_0(s)}{(1-t^2-s^2)^{3/2}}\dd s\dd t .
\end{aligned}
\label{eq:clampbounds-kernel}
\end{equation}
Indeed, at \(U\) the integrand \(\rho\lambda(s)\) in
\eqref{eq:clamp-area-transform} is \(1-R/r\), so
\(\int g\det D^2G=4\beta(e-R\omega)\).
At \(L\), the product \(\rho\lambda(s)\) vanishes on the first
branch of \(H_L\) and equals \(1\) on the second, so
the corresponding integral is
\[
 4\left(e\beta-\int_0^e
       \arcsin\frac{d}{\sqrt{1-z^2}}\dd z\right)
 =4(\zeta-d\gamma).
\]
For the last equality integrate by parts and put \(z=R'\sin t\).
The expression in parentheses becomes
\[
 d\int_0^\gamma\left(\frac1{1-(R')^2\sin^2t}-1\right)\dd t
 =\arctan(d\tan\gamma)-d\gamma=\zeta-d\gamma .
\]
Subtracting the value at \(U\) proves the first line of
\eqref{eq:clampbounds-kernel}. To compare this expression with
the one obtained by exchanging \(d,e\), take its mixed derivative.
We have
\(\tan\beta=d/h\), \(\tan\gamma=e/h\) and \(\tan\zeta=de/h\).
Thus \(\partial_d\beta=\partial_e\gamma=1/h\) and
\(\partial_d\zeta=e\partial_d\beta+d\partial_d\gamma=e/((1-d^2)h)\).
It follows that
\[
 \partial_d(\Phi/4)=R\omega/h-\gamma,\qquad
 \partial_e\partial_d(\Phi/4)=
 \frac{d^2e^2f_0(e)}{(1-d^2-e^2)^{3/2}},
\]
which gives the integral formula since \(\Phi\) vanishes on both axes.
Exchanging the two fields preserves \(D_{\rm tot}\) and reverses the sign of
\(\mathcal D\), so
\begin{equation}
 -\mathcal D=\Phi(e,d)-\Phi(d,e)
 =4\int_0^d\int_0^e
 \frac{t^2s^2[f_0(t)-f_0(s)]}{(1-t^2-s^2)^{3/2}}\dd s\dd t .
\label{eq:clampbounds-orientationkernel}
\end{equation}

This orders the two ordinary fillings. For \(d>e\) the
integral over \([0,e]^2\) vanishes by antisymmetry. The integrand
is positive inside the remaining strip, since \(f_0\) increases.
Thus \(\mathcal D=\mathscr A(L)-\mathscr A(U)<0\) for \(d>e\).
Exchanging \(d,e\) gives \(\mathcal D>0\) for \(d<e\), and the
two areas agree when \(d=e\).

\subsection{Completion of the comparison}\label{sec:clampbounds-strict}

All the remaining estimates concern the rectangle alone. Put
\(p=e^2\) and \(v=q^2=d^2/(1-p)\). Two thresholds
enter the comparison. Up to \(v=p\) the term \(-\Delta Q\) alone
gives a strict gain. The ordinary areas exchange order only at
\(v=p/(1-p)\), where \(d=e\). The next lemma, proved in
Appendix~\ref{app:estimates}, takes account of both thresholds.

\begin{lemma}[Scalar estimates]\label{lem:scalar}
For \(0<d,e\le1/2\) we have
\(\sigma_M\le1/80\) and \(\sigma_N\le .031\).
If \(v\le p\), then \(\Delta<0\). If \(v>p\), then
\begin{equation}\label{eq:clampbounds-target}
 \frac{Q_*}{H_0}\le U_0(p):=\frac12-.26p-.22p^2,
 \qquad \Delta+\frac{\min(0,\mathcal D)}{Q_*}\le 2.22p\Lambda .
\end{equation}
\end{lemma}

The two bounds in \eqref{eq:clampbounds-target} are chosen together.
The first limits \(u\), while the second must stay below the
resulting lower bound in \eqref{eq:clamp-11} after division by
\(\Lambda\) and cancellation of \(\Delta\).
When \(d>e\), the negative term \(\mathcal D/Q_*\) in the last
bound compensates for the increase of \(\Delta\). This is where
we need the assumption that the competitor does as well as \(L\)
even when \(U\) is nearer.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:rectangle}]
If \(v\le p\), then \(J\ge-\Delta Q>0\) by \eqref{eq:clamp-8},
a contradiction. Otherwise \(u=Q/H_0\le U_0(p)\le1/2\), so
\(1-(1+\sigma_N)u>0\). By \eqref{eq:clamp-1}, \(J\le\min(0,\mathcal D)\le0\).
Since the numerator is nonpositive, replacing \(Q\) by \(Q_*\)
can only increase the quotient. Lemma~\ref{lem:scalar} gives
\[
 \frac{J}{Q}+\Delta
 \le\frac{\min(0,\mathcal D)}{Q_*}+\Delta
 \le 2.22p\Lambda .
\]
Comparing with \eqref{eq:clamp-11} and dividing by \(\Lambda>0\)
would give
\begin{equation}
 \max\left\{\frac34,\,1-\frac{1-u}{80u}\right\}
       (1-1.031u)\le2.22p .
\label{eq:clampbounds-impossible}
\end{equation}
If \(u\le.15\), the left side is at least
\(.75(1-1.031\cdot.15)>.63>.555\ge2.22p\).
For \(.15\le u\le U_0(p)\), it is bounded below by
\[
 F_0(u)=\left(1-\frac{1-u}{80u}\right)(1-1.031u)
       =\frac{82031}{80000}-\frac{83511}{80000}u-\frac1{80u}.
\]
On \([.15,.5]\) we have
\(-1.05<F_0'(u)=-83511/80000+1/(80u^2)<0\).
Thus \(F_0(u)\ge F_0(U_0(p))\). Since \(|U_0'|\le.37\), the derivative
of \(F_0(U_0(p))-2.22p\) is at most \(1.05(.37)-2.22<0\).
Its minimum is consequently attained at \(p=1/4\), where
\[
 U_0(1/4)=\frac{337}{800},\qquad
 F_0(337/800)-\frac{111}{200}
 =\frac{21056841}{21568000000}>0.
\]
This contradicts \eqref{eq:clampbounds-impossible}.

Every nonordinary competitor doing as well as both ordinary fillings
would satisfy \eqref{eq:clamp-1} in one of the two orientations.
We have excluded both possibilities. In the original coordinates the
sign of \(\mathcal D\) in \eqref{eq:clampbounds-orientationkernel}
therefore gives \(U\) as the unique minimizer for \(d<e\) and
\(L\) for \(e<d\). When \(d=e\) precisely \(U,L\) minimize.
\end{proof}

% sections/remarks.tex
\section{Concluding remarks}\label{sec:remarks}

Proposition~\ref{prop:stress} uses only local minimality, whereas
the replacement in Lemma~\ref{lem:arc} can change the boundary by a
fixed amount. The following consequence of the rectangular comparison
shows why this distinction matters.

\begin{proposition}
Fix \(0<r\le1/2\). For \((d,e)\) sufficiently close to \((r,r)\)
with \(0<e<d\le1/2\), the ordinary filling \(U\) is a strict local minimum of
\(\mathscr A\) in the uniform norm among admissible fillings, although
\(\mathscr A(U)>\mathscr A(L)\).
\end{proposition}

\begin{proof}
The comparison with \(L\) follows from Proposition~\ref{prop:rectangle}.
Fix \(d,e\) and let \(F\to U\) uniformly, with \(F\ne U\).
Taking minima in \(Y\) gives
\(0\le P=k(H-H_U)\le\|F-U\|_\infty\). Thus
\(0<Q\le\|F-U\|_\infty\int_\Omega mn\), so \(u\to0\).
Applying \eqref{eq:clamp-11} without changing orientation gives
\[
 \liminf_{F\to U,\ F\ne U}\frac{\mathscr A(F)-\mathscr A(U)}{Q}
 \ge \tfrac34\Lambda-\Delta.
\]
On the diagonal \(d=e=r\) we have \(v>p=r^2\) and
\(\mathcal D=0\). Thus Lemma~\ref{lem:scalar} gives
\(\Delta\le2.22r^2\Lambda\le .555\Lambda\), independently of the
competitor. Continuity of the two coefficients and \(\Lambda>0\)
keep the lower bound positive in a neighborhood of \((r,r)\).
\end{proof}

What if the chords are equal? Even for \(d=e=1/2\), \emph{are
\(U\) and \(L\) the only local minima of \(\mathscr A\) in the
uniform norm among admissible fillings?} An affirmative answer would
make every local volume minimizer containing a regular unit tetrahedron
a global minimizer. Indeed, its three pairs of squares can be varied
independently. A uniformly small change on one square gives a uniformly
small change of support on the sphere, hence a small Hausdorff
perturbation of the body.

Bogosel \cite[\S6]{BogVol} suggested that among Meissner polyhedra
only the tetrahedra can be local minimizers. Allow the contacts to
move and consider all bodies of width one in \(\R^3\).
\emph{Are the two Meissner tetrahedra, up to congruence, the only
Hausdorff local minima of volume?} By Hynd's density theorem
\cite{Hynd} and continuity of volume, this is equivalent to asking
whether every other such body can be approximated arbitrarily closely
by Meissner polyhedra of strictly smaller volume.

% sections/appendix.tex
\appendix
\section{Scalar estimates for the rectangular comparison}\label{app:estimates}

We prove Lemma~\ref{lem:scalar}. Recall that \(p=e^2\),
\(v=d^2/(1-p)\), and \(H_0=\tau_M\tau_N\). Thus
\[
 0<p\le\tfrac14,\qquad 0<v\le\tfrac13,\qquad
 a^2=\frac{v}{1-v}\le\tfrac12,\qquad
 b^2=\frac{p}{1-p}\le\tfrac13.
\]
At zero we use continuous extensions. The first estimates on
\(L_M,L_N,c\) settle the case \(v\le p\).
For \(v>p\) we bound the available support, then the cost of
reversing the orientation. The orientation changes at the second
threshold \(v=p/(1-p)\). The last step bounds the distortion of the
two tangent weights.

\subsection{The one-variable integrals}\label{sec:clampbounds-series}

We first record the one-variable integrals needed for the estimates.
For \(0\le w<1\), put
\[
 B_*(w)=\int_0^1\frac{t^2}{1-w(1-t^2)}\dd t
 =\frac{1-\sqrt{1-w}\arcsin(\sqrt w)/\sqrt w}{w},
 \qquad
 C_*(w)=3\int_0^1t^2\sqrt{1-wt^2}\dd t .
\]
The substitutions \(x=\tan\theta\) and \(z=y/\sqrt{1+y^2}\) give
\begin{equation}
\begin{aligned}
 \tau_M&=2(a-\beta)
       =2\int_0^d\frac{t^2}{(1-p-t^2)^{3/2}}\dd t,&
 \tau_N&=\frac23 e^3C_*(p),\\
 L_M(v)&=\frac{1/B_*(v)-3+2v}{2(1-v)},&
 L_N(p)&=\frac{3[B_*(p)-1/3]}{C_*(p)} .
\end{aligned}
\label{eq:clampbounds-integrals}
\end{equation}
For example, the corresponding numerators are
\[
 L_M\tau_M
 =\frac{(3-2v)\beta-3\sqrt{v(1-v)}}{1-v},
 \qquad
 L_N\tau_N=2(e-e^3/3-R\omega).
\]
On the full parameter intervals we claim
\begin{equation}
\begin{aligned}
 L_M(v)&\le .4v+.29715v^2+.3502v^3,
 &0\le L_M'(v)&\le .735,\\
 L_N(p)&\ge p(.4+.3485p+.2783p^2+.2213p^3+.178p^4),\\
 c&\le 1-p/6-.0916p^2-.0613p^3 .
\end{aligned}
\label{eq:clampbounds-seriesbounds}
\end{equation}
To prove these bounds write \(B_j=[w^j]B_*(w)\) and
\(1-\sqrt{1-w}=\sum_{j\ge1}g_jw^j\).  Integration by parts gives
\[
 B_0=\frac13,\qquad
 \frac{B_j}{B_{j-1}}=\frac{2j}{2j+3},\qquad
 [w^j]C_*=-\frac{3g_j}{2j+3},\qquad
 g_1=\frac12,\quad \frac{g_j}{g_{j-1}}=\frac{2j-3}{2j}.
\]
The last recurrence applies for \(j\ge2\).  To see that \(L_M\) has
nonnegative coefficients, write \(1/B_*=3-\sum_{j\ge1}b_jw^j\).
Comparing coefficients gives \(3B_j=\sum_{i=1}^j b_iB_{j-i}\)
for \(j\ge1\). Thus \(b_1=9B_1\). For \(j\ge2\), subtract
the identity at \(j-1\) multiplied by \(B_j/B_{j-1}\) to obtain
\[
 b_jB_0
 =\sum_{i=1}^{j-1}b_iB_{j-1-i}
 \left(\frac{B_j}{B_{j-1}}
       -\frac{B_{j-i}}{B_{j-1-i}}\right).
\]
The ratios \(B_j/B_{j-1}\) increase, so induction gives \(b_j\ge0\).
The term \(b_jB_0\) alone gives \(b_j\le9B_j\).  The series therefore converges for \(|w|<1\),
and \(B_*(1)=1\) gives \(\sum b_j=2\) by monotone convergence.
Consequently
\[
 [v^j]L_M=1-\frac12\sum_{i=1}^jb_i\ge0
 \quad(j\ge1).
\]
In particular \(L_M\) is increasing and convex, and
\((L_M(v)-2v/5)/v^2\) is increasing and convex with value \(52/175\)
at zero.

For the endpoint, put \(r_0=1/3\) and \(a_j=B_j r_0^j\).
For \(j\ge7\), the ratios \(a_{j+1}/a_j\) lie between \(16/57\)
and \(1/3\). Comparing the tail with two geometric series gives,
with \(S_6=\sum_{j=0}^6a_j\),
\[
 .3887407<S_6+\frac{57}{41}a_7
 \le B_*(r_0)\le S_6+\frac32a_7<.388742 .
\]
The recurrence for \(B_j\) also gives
\(2v(1-v)B_*'(v)=1-(3-2v)B_*(v)\). Thus \eqref{eq:clampbounds-integrals}
and its derivative at \(r_0\) yield
\[
 \lambda_0:=L_M(r_0)=\frac{3/B_*(r_0)-7}{4},\qquad
 4L_M'(r_0)=6-15\lambda_0-12\lambda_0^2.
\]
In particular \(.1793<\lambda_0<.179307\) and \(L_M'(r_0)<.732\).
The chord bound for
\((L_M-2v/5)/v^2\) now proves the first line of
\eqref{eq:clampbounds-seriesbounds}, since its initial value is
\(52/175<.29715\), and its chord slope is at most
\[
 3\{9(.179307-2/15)-52/175\}<.3502 .
\]
Convexity bounds \(L_M'\) by its value at \(1/3\).
The numerator of \(L_N\) in \eqref{eq:clampbounds-integrals}
has positive coefficients from degree one on, as does \(1/C_*\).
The coefficients of \(p,\ldots,p^5\) in \(L_N(p)\) are
\[
 \frac25,\quad\frac{61}{175},\quad\frac{2923}{10500},\quad
 \frac{596521}{2695000},\quad\frac{249572101}{1401400000},
\]
which give the asserted lower bound.  Finally,
\(2p(1-p)c'=\sqrt{1-p}-c\).  If \(c=\sum c_jp^j\), then
\[
 (2j+1)c_j=2(j-1)c_{j-1}-g_j,
 \qquad
 c_1=-\frac16,\quad c_2=-\frac{11}{120},\quad
 c_3=-\frac{103}{1680}.
\]
Every nonconstant coefficient is negative, proving the last bound.

In particular, if \(v\le p\), monotonicity and \(c\le1\) give
\[
 \Delta=cL_M(v)-L_N(p)\le p^2(-.05135+.0719p)<0.
\]

\subsection{The available support}

Suppose \(v>p\). To bound \(Q_*/H_0=\Phi/(2B_\circ H_0)\) we use
the integral in \eqref{eq:clampbounds-kernel}. Define
\[
 T(w)=3\int_0^1t^2(1-wt^2)^{-3/2}\dd t,\qquad
 \chi=\frac{1-p}{1-s^2}.
\]
Leaving the factor \(s^2 f_0(s)\) outside the inner integral
in \eqref{eq:clampbounds-kernel} gives
\[
 \frac{2}{\tau_M}\int_0^d\frac{t^2}{(1-t^2-s^2)^{3/2}}\,\dd t
 =\chi^{3/2}\frac{T(v\chi)}{T(v)} .
\]
The positive coefficients of \(T\) have consecutive ratios
\((2j+1)^2/[2j(2j+3)]\ge7/8\), since the latter comparison is
equivalent to
\(4(j-5/4)^2+7/4>0\).
Thus \(T(v)\ge(1-7v/8)^{-1}\).
As \(1-p\le\chi\le1\), convexity and \(v>p\) give
\[
 \frac{T(v\chi)}{T(v)}
 \le1-[1-1/T(v)](1-\chi)
 \le1-\tfrac78v(1-\chi)
 \le1-\tfrac78p(1-\chi).
\]
The weaker estimate \(T(v\chi)/T(v)\le1\) holds for all \(v\),
even when \(v\le p\). Replacing the ratio by \(1\) bounds
\(\Phi/H_0\) by
\[
 \frac{R(\omega-eR)}{\tau_N}
 =\frac{3[1-B_*(p)]}{2C_*(p)}
 \le1+\frac p{10}.
\]
The equality follows by integrating
\(s\arcsin s/(1-s^2)^2\).
For the inequality, the constant and linear coefficients in
\((1+p/10)C_*-3(1-B_*)/2\) vanish.  For \(j\ge2\), the recurrences
above give
\[
 \frac{B_j}{|[w^j]C_*|}\ge\frac{64}{45},
 \qquad
 \frac{|[w^{j-1}]C_*|}{|[w^j]C_*|}\le\frac{28}{5}.
\]
The first ratio increases, its consecutive ratio being
\(4j^2/[(2j-3)(2j+1)]>1\). The second bound reduces to
\(2(j-2)(46j+21)\ge0\).
All remaining coefficients are therefore positive, since
\((3/2)(64/45)-1-(1/10)(28/5)>0\).

For \(v>p\) we can keep the improvement above. In this integral,
the substitution
\(\xi=s/\sqrt{1-s^2}\) gives density proportional to
\(\xi\arctan\xi\) on \([0,b]\), and
\(1-\chi=p[1-(\xi/b)^2]\).
The quotient of that density by \(\xi^2\) decreases, so
\(\mathbb E\xi^2\le3b^2/5\) and therefore
\(\mathbb E(1-\chi)\ge2p/5\). It follows that
\[
 \frac{\Phi}{H_0}
 \le(1+.1p)(1-.35p^2).
\]
On the other hand, the positive series of the two terms defining
\(B_\circ\) gives
\[
 B_\circ\ge B_{\rm low}(p)
 :=1+.625p+.45625p^2+.376p^3+.326p^4.
\]
For completeness, expansion gives
\[
\begin{aligned}
 2U_0 B_{\rm low}-(1+.1p)(1-.35p^2)
 ={}&.005p+.04125p^2-.10125p^3-.07027p^4\\
    &-.33496p^5-.14344p^6 .
\end{aligned}
\]
Replacing \(p^{j-2}\) by \(4^{2-j}\) in the negative terms leaves
the positive coefficient \(3681/640000\) of \(p^2\).
This proves the first inequality in \eqref{eq:clampbounds-target}.

\subsection{The cost of the opposite orientation}
\label{sec:clampbounds-orientation}

The coefficients in \eqref{eq:clamp-11} satisfy
\begin{equation}
 \Lambda_N=\frac{L_N}{R(1+R)},\qquad
 \Lambda_M\ge
 cL_M(v)\frac{29}{24}B_2^*(v),\qquad
 B_2^*(v)=\frac13+\frac{2v}{15}+\frac{8v^2}{105}.
\label{eq:clampbounds-lambda}
\end{equation}
For the first identity use
\(\bar w_N=2L_N(1-R)/(b\tau_N)\).
For the second let \(E_M\) be the mean of \(\xi=|x|/a\) under
the density \(mM\).  Its quotient by \(1-\xi^2\), apart from a
constant factor, is
\[
 \frac{1}{
 (\sqrt{1+a^2}+\sqrt{1+a^2\xi^2})(1+a^2\xi^2)^{3/2}},
\]
which decreases.  Hence \(E_M\le3/8\), and the formula for \(w_M\)
gives \(\bar w_M\ge(29/24)L_M/(aq)\).
Finally \(\tau_M/(2aq^2)=B_*(v)\ge B_2^*(v)\), proving
\eqref{eq:clampbounds-lambda}.

Put \(v_0=p/(1-p)\), the value of \(v\) at \(d=e\). First suppose
\(p<v\le v_0\). In this range the two
coefficient bounds below are independent of the competitor. We prove
\(\Delta\le2.22p\Lambda\) using the lower bounds in
\eqref{eq:clampbounds-lambda}.
For fixed \(p\), both \(L_M(v)\) and
\[
 [1-KpB_2^*(v)]L_M(v),\qquad
 K=2.22(29/24)=1073/400,
\]
increase with \(v\).
For the second claim, \(L_M(v)/v\) is nonnegative and increasing,
whereas
\[
 \frac{\dd}{\dd v}\{v[1-KpB_2^*(v)]\}
 \ge1-\frac K4\left(\frac13+\frac4{45}+\frac8{315}\right)>0.
\]
The bracket itself is positive.  Thus it suffices to prove both
comparisons at \(v_0\).
Set \(z_0=1-p\), and introduce the explicit polynomials
\[
\begin{aligned}
 A_1&=(1-p/6-.0916p^2-.0613p^3)
        (.4z_0^2+.29715pz_0+.3502p^2),\\
 D_*&=z_0^3(.4+.3485p+.2783p^2+.2213p^3+.178p^4),
 &E_*&=(A_1-D_*)/p.
\end{aligned}
\]
The last expression is a polynomial because \(A_1(0)=D_*(0)\).
By \eqref{eq:clampbounds-seriesbounds},
\(cL_M(v_0)/L_N(p)\le A_1/D_*\).
Also \(R(1+R)\le2-1.5p-.125p^2\), by the series for
\(\sqrt{1-p}\).
The two required comparisons consequently follow from
\[
\begin{aligned}
 P_1&=2.22D_*-(2-1.5p-.125p^2)E_*>0,\\
 P_2&=K A_1(z_0^2/3+2pz_0/15+8p^2/105)-z_0^2E_*>0.
\end{aligned}
\]
For \(P_1\), if \(E_*<0\), the comparison is immediate. Otherwise
the upper bound on \(R(1+R)\) can be multiplied by \(E_*\).
For \(P_2\), multiply the positive factor \(1-KpB_2^*(v_0)\)
by the upper bound \(A_1/D_*\).
To check both signs, differentiate the polynomials and use
\[
\begin{aligned}
 P_1'&\le-1.60+2.54p+2.38p^4+.18p^7<0,\\
 P_2'&\le-.584+3p-4.24p^2+1.53p^3+2.58p^4+4.54p^6<0,\\
 P_1(1/4)&=\frac{11461821387}{6553600000000}>.0017,\\
 P_2(1/4)&=\frac{225820257791833}{82575360000000000}>.0027.
\end{aligned}
\]
In each derivative bound the upper polynomial dominates coefficient
by coefficient.  The first upper polynomial increases to a negative
endpoint value. The second does too, since the only mixed-sign pair,
\(3p-4.24p^2\), has derivative at least \(.88\).
This proves the desired comparison throughout the favorable
orientation.

Now suppose \(v>v_0\), or equivalently \(d>e\).
The increase of \(\Delta\) from \(v_0\) is at most
\(.735(v-v_0)\), by \eqref{eq:clampbounds-seriesbounds} and \(c\le1\),
while both lower bounds in \eqref{eq:clampbounds-lambda} are
nondecreasing.  We will show that
\begin{equation}
 -\mathcal D\ge .735(v-v_0)Q_* .
\label{eq:clampbounds-penalty}
\end{equation}
Put \(x_0=d^2>p\) and rescale the kernel
\eqref{eq:clampbounds-orientationkernel} by \(t=d\xi\), \(s=e\eta\).
Split its difference into
\[
 f_0(d\xi)-f_0(e\eta)
 =[f_0(e\xi)-f_0(e\eta)]+[f_0(d\xi)-f_0(e\xi)].
\]
The first term has nonnegative integral.  Indeed, pair
\((\xi,\eta)\) with \((\eta,\xi)\).  When \(\xi\ge\eta\), both
\(f_0(e\xi)-f_0(e\eta)\) and the difference between the kernel
\((1-x_0\xi^2-p\eta^2)^{-3/2}\) and its transpose are nonnegative.
For the remaining term the positive series of \(f_0\), whose first
three nonconstant coefficients in its squared argument are
\(2/3,8/15,16/35\), gives
\[
 f_0(d\xi)-f_0(e\xi)
 \ge(x_0-p)\left(\frac23\xi^2
               +\frac{16}{15}p\xi^4+\frac{48}{35}p^2\xi^6\right).
\]
Here \(x_0^j-p^j\ge jp^{j-1}(x_0-p)\).
Since \(x_0\le1/4\),
\[
 (1-x_0\xi^2-p\eta^2)^{-3/2}
 \ge(1-x_0\xi^2-p)^{-3/2}
 \left(1+\frac{p(1-\eta^2)}{.75-p}\right)^{-3/2}.
\]
Meanwhile \eqref{eq:clampbounds-integrals} gives
\[
 H_0=4d^3e^3
 \left(\int_0^1\frac{\xi^2}{(1-x_0\xi^2-p)^{3/2}}\dd\xi\right)
 \left(\int_0^1\eta^2\sqrt{1-p\eta^2}\dd\eta\right).
\]
Under the first weight the means of \(\xi^2,\xi^4,\xi^6\) are at
least \(3/5,3/7,1/3\), respectively, because its quotient by
\(\xi^2\) increases.  Under the weight \(\eta^2\), Jensen's
inequality bounds the inverse power below and the square root above.
It follows that
\[
 \frac{-\mathcal D}{(x_0-p)H_0}
 \ge
 \frac{.4+(16/35)p+(16/35)p^2}
 {\sqrt{1-.6p}\,[1+.4p/(.75-p)]^{3/2}}
 >
 \frac{.735(.5-.25p)}{1-p}.
\]
To check the strict scalar inequality, use, on \(0\le p\le1/4\),
\[
 \frac{.5-.25p}{1-p}\le .5+p/3,\qquad
 \sqrt{1-.6p}\le1-.3p,\qquad
 [1+.4p/(.75-p)]^{3/2}\le1+1.26p.
\]
The last bound follows from
\(.4/(\,.75-p\,)\le.8\) and the convex endpoint chord of
\((1+.8p)^{3/2}\). Its endpoint coefficient is at most \(1.26\)
because \(1.315^2>1.2^3\).
After multiplication, the difference of the two sides is bounded
below by
\[
 .0325-.141p+.36p^2
 \ge\frac{2991}{160000}>0.
\]
Since \(Q_*/H_0\le U_0(p)\le.5-.25p\) and
\(v-v_0=(x_0-p)/(1-p)\), this proves
\eqref{eq:clampbounds-penalty}.  Combining it with the favorable
case proves the second bound in \eqref{eq:clampbounds-target}.
\subsection{Distortion of the tangent weights}
\label{sec:clampbounds-distortion}

We finally estimate how much the two means of each tangent weight
can differ.  For \(M\), retain \(E_M\) from the preceding subsection,
and let \(E_T\) be the mean of \(\xi=|x|/a\) under
\(m(a-|x|)\).  The definition of \(w_M\) gives
\[
 \sigma_M=\frac{E_M-E_T}{4-E_M}.
\]
On \([0,1]\) the second probability density is proportional to
\((1-\xi)(1+a^2\xi^2)^{-3/2}\). The first is obtained from it by
tilting with
\[
 \frac{1+\xi}{\sqrt{1+a^2}+\sqrt{1+a^2\xi^2}}.
\]
Removing the increasing denominator can only increase the mean.
Tilting by \(1+\xi\) alone increases the mean by
\(\operatorname{Var}_T(\xi)/(1+E_T)\).
Thus
\[
 E_M-E_T\le\frac{\operatorname{Var}_T(\xi)}{1+E_T}.
\]

The required moments can be bounded against the elementary
probability density \(2(1-\xi)\dd\xi\), for which
\(\mathbb E\xi^j=2/[(j+1)(j+2)]\).
The tangent lower bound for \((1+t)^{-3/2}\) gives
\[
 E_T\ge\frac13-\frac3{20}a^2\ge\frac{31}{120}.
\]
For this estimate the numerator is bounded below by
\(\mathbb E[\xi(1-\tfrac32a^2\xi^2)]\), and its denominator
is at most \(1\).  To bound the variance, use the second moment
about \(1/3\) and the upper Taylor polynomial
\(1-\tfrac32t+\tfrac{15}{8}t^2\).
The three base moments are
\[
 \mathbb E(\xi-1/3)^2=\frac1{18},\quad
 \mathbb E[\xi^2(\xi-1/3)^2]=\frac1{54},\quad
 \mathbb E[\xi^4(\xi-1/3)^2]=\frac{43}{3780}.
\]
The denominator is at least \(1-a^2/4\).  The numerator is at most
\[
 \frac1{18}-\frac{a^2}{36}
       +\frac{15}{8}\frac{43}{3780}a^4
 \le\frac1{18}(1-a^2/4),
\]
because \(a^2\le1/2\) and
\((15/8)(43/3780)(1/2)<1/72\).
Thus \(\operatorname{Var}_T(\xi)\le1/18\).
Using \(E_M\le3/8\) now yields
\[
 \sigma_M\le
 \frac{1/18}{(1+31/120)(4-3/8)}
 =\frac{160}{13137}<\frac1{80}.
\]

For \(N\), put \(w=b^2\le1/3\).
Rationalizing \(N(bt)\) in the definitions of the two means gives
\[
\begin{aligned}
 \bar w_N&=\frac{2L_N(1-R)}{b\tau_N},\\
 \widehat w_N
 &=\frac{L_N}{(1-R)R^2}
 \int_0^1\frac{1-t}{1+t}(1-2wt^2)
 \bigl[(1+wt^2)^{-2}
       +R(1+wt^2)^{-3/2}\bigr]\dd t .
\end{aligned}
\]
The factor \(1-2wt^2\) is nonnegative.  Apply the upper Taylor
polynomials \(1-2z+3z^2\) and
\(1-\tfrac32z+\tfrac{15}{8}z^2\), and omit the resulting
negative cubic terms.  The integral is then at most
\(\mathsf A_0+R\mathsf A_1\), where
\[
\begin{aligned}
 \mathsf A_0&=.386295-4(.05296)w+7(.01963)w^2,\\
 \mathsf A_1&=.386295-3.5(.05296)w+4.875(.01963)w^2.
\end{aligned}
\]
Indeed, for \(j=0,1,2\),
\[
 I_j:=\int_0^1t^{2j}\frac{1-t}{1+t}\dd t
 =2\left(\log2+\sum_{i=1}^{2j}\frac{(-1)^i}{i}\right)
       -\frac1{2j+1}.
\]
Since the coefficients of \(I_1\) are negative, we use the bounds
\[
 I_0<.386295,\qquad I_1>.05296,\qquad I_2<.01963.
\]
They follow from
\[
 \log2=2\sum_{j=0}^{9}\frac{3^{-(2j+1)}}{2j+1}
       +\mathcal R,\qquad
 0<\mathcal R<\frac{2\,3^{-21}}{21(1-1/9)},
\]
which gives \(.69314718<\log2<.69314719\).

We have \(C_*(p)\le1-.3p\), and
\[
 \frac1R=\sqrt{1+w}\le \mathsf D:=1+w/2-.1w^2.
\]
The latter follows by squaring, since
\(\mathsf D^2-(1+w)=w^2(.05-.1w+.01w^2)\ge0\).
All substituted factors are positive on \(0\le w\le1/3\).
Using \eqref{eq:clampbounds-integrals} and
\(p=w/(1+w)\) therefore gives
\[
 1+\sigma_N
 \le
 \frac{(2+w+2\mathsf D)(\mathsf D\mathsf A_0+\mathsf A_1)(1+.7w)}
      {3(1+w)}.
\]
For clarity, before the substitutions the right side is
\((1+1/R)^2 C_*(p)(\mathsf A_0/R+\mathsf A_1)/3\).
Subtracting the numerator of the last display from \(3.093(1+w)\)
and expanding gives the lower bound
\[
 .0026+
 w(.20-.302w-.432w^2-.512w^3-.03w^4-.002w^6).
\]
The exact expansion minus this polynomial has nonnegative coefficients.  Its bracket decreases to
\(11663/364500>0\) at \(w=1/3\).  Hence \(\sigma_N<.031\),
completing the proof of Lemma~\ref{lem:scalar}.\hfill\(\square\)

\section{Rounding in the containment argument}\label{app:rounding}

We return to the notation of Sections~\ref{sec:stress}--\ref{sec:diamond}.
In particular \(\Phi\) here is the three-variable bound for facing mates
in Section~\ref{sec:diamond}. The first row gives the
endpoint value of \(R_{\mathrm s}\) in \eqref{eq:stress-ratios}.
\[
\begin{array}{clrr}
\toprule
\text{Section}&\text{Quantity}&\text{Lower bound}&\text{Upper bound}\\
\midrule
\ref{sec:stress}&(2\pi-3\sqrt3)/(3(2\sqrt3-\pi))&1.1235169810&1.1235169811\\
\ref{sec:roof}&S_*=U_*-BO_*&.0193152947&.0193152948\\
\ref{sec:high}&T_M-BA_M&.0388055649&.0388055650\\
\ref{sec:diamond}&\Phi(.4489,.2916,.53)&1.0345203797&1.0345203798\\
\ref{sec:diamond}&\mathcal J_{B_1}(1,1,.2916)&.0102801316&.0102801317\\
\bottomrule
\end{array}
\]
Here is one way to reproduce the bounds. Enclose each square root
between consecutive multiples of \(10^{-24}\) by squaring. Write
\(\theta_0=2\arctan(1/\sqrt2)\) in \eqref{eq:benchmark} and
\(O_*=3\theta_0-\pi\) in the second row. For the last row use
\eqref{eq:roof-trial} and \eqref{eq:roof-u} with
\(\arcsin(a/2)=\arctan(a/\sqrt{4-a^2})\).
Including the two terms in Machin's formula for \(\pi\), every
arctangent argument lies in \([0, .71]\).
For each argument use the first \(50\) terms of the alternating
series at its lower endpoint and the first \(51\) at its upper
endpoint. All other operations on interval endpoints are rational.

In Section~\ref{sec:pendant} direct substitution of \(b=8.81\) and
\(B_-=1.12819\) gives
\[
 .310-.0041(1+8.81\cdot1.12819)=.26514864901<.26515.
\]

\section{Stability for completions of a fixed extremal set}\label{app:fixed}

If the paired area is nearly minimal, how close is the filling to
an ordinary one? A geometric exposition of the first version of this
paper gives quantitative comparisons on squares and rectangles
\cite[Proposition~3.6 and (4.1)]{Exposition} and a quadratic Hausdorff
bound for completions of a fixed regular unit tetrahedron
\cite[Proposition~5.2]{Exposition}. Section~15 of the same work
treats approximate containment of the tetrahedron. Here we keep
the extremal set fixed in position. For unequal chords the
nearer filling can be the more expensive one. We estimate the cost
of this choice separately on each rectangle. We use the notation
of Section~\ref{sec:clamp} and Appendix~\ref{app:estimates}.

\begin{proposition}\label{prop:fixed}
For an admissible \(F\) in Proposition~\ref{prop:rectangle}, use the
exchange in Section~\ref{sec:clamp} to make \(U\) the nearer ordinary
filling in integrated support, so \(D\le D_{\rm tot}/2\). Either choice
is allowed in a tie. All parameters, including \(p,v,\Lambda,\Delta\),
refer to the rectangle in this orientation. Put
\[
 \mathscr A_*=\min\{\mathscr A(U),\mathscr A(L)\},\qquad
 E=\mathscr A(U)-\mathscr A_*=(-\mathcal D)_+,\qquad
 m_0=\max\{d^2,e^2\}.
\]
Then
\begin{equation}\label{eq:fixed-cell}
 \mathscr A(F)-\mathscr A_*=J+E
 \ \ge\ 10^{-4}m_0D+\frac{E}{50},
\end{equation}
with equality precisely for the minimizing ordinary fillings.
For \(d=e=1/2\) we have the stronger bound \(J\ge(.00085/1.4)D\).
\end{proposition}

\begin{proof}
For ordinary \(F\) we have \(F=U\) in the chosen orientation and
\(J=D=0\). Otherwise \(Q>0\). We first compare \(D\) with \(Q\)
without any sign condition on \(J\). By \eqref{eq:clamp-5}, the
identity for \(I_M\) in the proof of \eqref{eq:clamp-8}, and
Section~\ref{sec:clampbounds-series},
\[
 \int D_f\dd\theta\dd z\le c(L_MQ-I_M)\le L_M(1/3)Q<.18Q .
\]
At fixed \(\theta\) the even part of \(\alpha\) is concave in \(y=z/r\),
so it decreases with \(|z|\), as does \(1-3z^2\). Their nonnegative
covariance gives \(Q\ge(1-p)\int\alpha\dd\theta\dd z\), since
\(1-p\) is the mean of \(1-3z^2\) on \([-e,e]\).
Using \(r\le1-z^2/2\) in \eqref{eq:clamp-3} gives
\begin{equation}\label{eq:fixed-support}
 D\le\left(\frac5{6(1-p)}+\frac16+.09\right)Q<1.4Q,
 \qquad 2B_\circ Q\le 2D+J\le D_{\rm tot}+J .
\end{equation}
Here only the first inequality of \eqref{eq:clampbounds-support}
was used, which follows from the tent comparison for every \(F\).

For \(u=Q/H_0\le .514\), \eqref{eq:clamp-11} and
Lemma~\ref{lem:scalar} give
\[
 J/Q\ge\Lambda\Psi(u)-\Delta,\qquad
 \Psi(u)=\max\left\{\frac34,1-\frac{1-u}{80u}\right\}(1-1.031u).
\]
In particular \(\Psi>.63\) up to \(.15\). On \([.15,.514]\) the second
choice gives the function \(F_0\) of Section~\ref{sec:clampbounds-strict},
with \(-1.05<F_0'<0\) by the same derivative formula.

\smallskip\noindent\emph{The square with unit chords.}
Here \(p=1/4,\ v=1/3,\ \mathcal D=0\).
By \eqref{eq:clampbounds-kernel} and \eqref{eq:clampbounds-integrals},
\[
 D_{\rm tot}=4[\arcsin(1/3)+\beta(R\omega-1)]<.01379,\qquad
 H_0=2(a-\beta)\frac{\omega-eR(1-2e^2)}4>.01406 .
\]
Also \(B_\circ>1.192\). For these bounds one can use
\(\beta=\arcsin(1/\sqrt3)\), \(\omega=\pi/6\) and the first 24
terms of the arcsine series, with tail at most \(x^{49}/(1-x^2)\).
By \eqref{eq:clampbounds-seriesbounds} and the endpoint estimate
in Section~\ref{sec:clampbounds-series},
\[
 L_N>.1271679,\qquad .1793<L_M<.179307,\qquad
 .948<R(1+p/3+p^2/5)\le c<.951651 .
\]
Thus \(\Delta<.04347\) and \eqref{eq:clampbounds-lambda} gives
\(\Lambda>.0785\). If \(J\le .00085Q\), \eqref{eq:fixed-support}
would give \(u<.01379/[(2\cdot1.192-.00085)\cdot.01406]<.412\).
For \(u\le .15\) we have \(\Psi(u)>.63\), and for
\(.15\le u<.412\) we have \(\Psi(u)\ge F_0(.412)>.5649\). Hence
\(J/Q>.0785\cdot.5649-.04347>.00085\). This proves the square bound.

\smallskip\noindent\emph{All rectangles.}
Suppose \(J+E\le10^{-4}m_0D+E/50\), and set \(\eps=.00014\).
Since \(-.98E\le\mathcal D/2\), the definition of \(\Phi\) in
\eqref{eq:clampbounds-support} and \eqref{eq:fixed-support} give
\begin{equation}\label{eq:fixed-budget}
 J+.98E\le\eps m_0Q,\qquad
 (2B_\circ-\eps m_0)Q\le D_{\rm tot}-.98E\le\Phi(d,e).
\end{equation}
We use \(\Lambda\ge.15\min(p,v)\). Indeed the positive series in
Section~\ref{sec:clampbounds-series} give \(L_M\ge.4v,\ L_N\ge.4p\),
and \(c\ge\sqrt{1-p}(1+p/3)>.937\) by monotonicity. Apply
\eqref{eq:clampbounds-lambda} with \(B_2^*\ge1/3\).

If \(v\le p\), then \(m_0=p\) and \(\Delta<0\). The estimate
\(\Phi/H_0\le1+.1p\) in Appendix~\ref{app:estimates} holds here as
well, since it uses only \(T(v\chi)\le T(v)\) for the ratio of integrals.
Thus \(u\le1.025/(2-\eps/4)<.514\), as \(B_\circ\ge1\).
For \(v\le p/2\), \eqref{eq:clampbounds-seriesbounds} gives
\(\Delta/p\le .2+.29715p/4+.3502p^2/8-.4<-.14\).
For \(p/2<v\le p\), we have \(\Lambda\ge.075p\) and \(\Psi(u)>.35\).
Both cases give \(J/Q>\eps p\), contrary to \eqref{eq:fixed-budget}.

Now let \(v>p\). By \eqref{eq:fixed-budget} and
\eqref{eq:clampbounds-target},
\[
 u\le \frac{U_0(p)}{1-\eps m_0/(2B_\circ)}<U_0(p)+.00001,\qquad
 \Psi(u)>2.22p+.00095.
\]
For the second bound it suffices to consider \(u\ge.15\).
As \(|U_0'|\le.37\), the difference \(F_0(U_0(p)+.00001)-2.22p\)
decreases with \(p\). At \(p=1/4\) it is
\(F_0(.42126)-.555>.00095\).
Writing \(v_0=p/(1-p)\), the proof in
Section~\ref{sec:clampbounds-orientation} gives
\[
 \Delta\le 2.22p\Lambda+.735(v-v_0)_+,\qquad
 J/Q>.0001425p-.735(v-v_0)_+ .
\]
Indeed the comparison up to \(v_0\) uses the two lower bounds in
\eqref{eq:clampbounds-lambda}, both nondecreasing in \(v\), and
\(cL_M'\le.735\) thereafter. The second inequality uses
\(\Lambda\ge.15p\). If \(d\le e\), then \(E=0\), \(m_0=p\) and \(v\le v_0\).
Since \(.0001425>\eps\), this contradicts \eqref{eq:fixed-budget}.

For \(d>e\), put \(a_0=.735(.5-.25p)/(1-p)\le.429\).
The lower bound on \(E/[(d^2-p)H_0]\) in
Section~\ref{sec:clampbounds-orientation} is \(\mathsf N_p/\mathsf D_p\), with
\[
 \mathsf N_p=.4+\tfrac{16}{35}(p+p^2),\qquad
 \mathsf D_p=\sqrt{1-.6p}\,[1+.4p/(.75-p)]^{3/2}.
\]
There we proved \(\mathsf N_p-a_0\mathsf D_p\ge2991/160000\).
Since \(\mathsf D_p\le1.2^{3/2}<1.315\), it follows that
\[
 \frac{.98E}{(d^2-p)H_0}>.98(a_0+.013)>a_0+.004
 >\left(\frac{.735}{1-p}+\eps\right)u ,
\]
where \(u<.5-.25p+.00001\). Since \(v-v_0=(d^2-p)/(1-p)\),
we obtain \(J+.98E>\eps d^2Q\), the final contradiction.
\end{proof}

\begin{corollary}\label{cor:fixed}
Let \(K\) be a completion of a finite extremal set \(X\).
On each antipodal pair \(C_i\) of rectangles let \(s_i\) be the longer
chord length. Let \(M\) use the nearer ordinary filling on each pair
in integrated support as in Proposition~\ref{prop:fixed}.
Let \(M_*\) use the filling of least area, breaking ties arbitrarily
in both choices. Then
\[
 V(K)-V(M_*)\ge\frac{10^{-4}}{16}
 \sum_i s_i^2\int_{C_i}|h_K-h_M|\dd\sigma
 +\frac{V(M)-V(M_*)}{50}.
\]
If \(X\) consists of the vertices of a regular tetrahedron of side one,
\begin{equation}\label{eq:fixed-tetrahedron}
 V(K)-V_M\ge\frac{.00085}{5.6}\int_{\Sph}|h_K-h_M|\dd\sigma
 \ge\frac{.00085\pi}{5.6}\,d_H(K,M)^2 .
\end{equation}
\end{corollary}

\begin{proof}
By the replacement argument in the proof of Corollary~\ref{cor:finite},
the pairs have disjoint interiors and either set of replacements in
\(K\) gives the corresponding Meissner polyhedron, preserving support
off the pairs. On one rectangle the support difference in absolute
value is \((U-F)/g\) and \(\dd\sigma=g^{-3}\dd X\dd Y\).
The antipode contributes equally, giving \(2D\) on \(C_i\).
Since \(s_i^2=4m_0\), summing Proposition~\ref{prop:fixed} and using
\eqref{eq:width} gives the volume bounds, with three pairs of squares
and \(V(M)=V_M\) in the tetrahedral case.

For the last inequality we give the cap argument of
\cite[Lemma~2.7]{Exposition}. The function \(f=h_K-h_M\) is odd and
\(\delta=\|f\|_\infty=d_H(K,M)\le1\), taking a common point as origin.
By oddness \(f(n_0)=\delta\) at a maximum \(n_0\). The two
support functions are differentiable by Lemma~\ref{lem:width}, so
equality of tangential derivatives gives
\(x_K(n_0)-x_M(n_0)=\delta n_0\). Moreover \(M\)
lies in the unit ball centered at \(x_M(-n_0)=x_M(n_0)-n_0\).
Testing \(h_K\) at \(x_K(n_0)\) therefore gives
\(f(n)\ge(1+\delta)n\cdot n_0-1\). Integrating the positive part
of this bound and using oddness yields
\[
 \int_{\Sph}|f|\dd\sigma
 \ge 4\pi\int_{1/(1+\delta)}^1((1+\delta)t-1)\dd t
 =\frac{2\pi\delta^2}{1+\delta}\ge\pi\delta^2 .\qedhere
\]
\end{proof}
% sections/disclosure.tex
\paragraph{Distance to the set of minimizers.}
For the fixed tetrahedron, \(M\) is one of the eight minimizing
completions. Thus \eqref{eq:fixed-tetrahedron} holds also with
the least Hausdorff distance to those eight bodies.

More generally, fix an extremal set \(X\) in its given position.
Let \(\mathcal M_X\) be its family of minimizing completions.
For each completion \(K\) take \(M=M(K)\) and \(M_*\) as in
Corollary~\ref{cor:fixed}. Let \(\gamma_X\)
be the smallest positive volume excess among the finitely many
Meissner polyhedra based on \(X\), with \(\gamma_X=+\infty\)
if all minimize. Then
\[
 V(K)-V(M_*)\ge
 \min\left\{\frac{10^{-4}\pi}{16}\min_i s_i^2,\,
                 \frac{\gamma_X}{50}\right\}
 \min_{M'\in\mathcal M_X} d_H(K,M')^2 .
\]
Indeed, if \(M\) minimizes, use the cap estimate and the agreement
of the supports outside the patches. Otherwise the second term in
Corollary~\ref{cor:fixed} gives at least \(\gamma_X/50\), and any
two completions of the same \(X\) are at Hausdorff distance at
most one. The constant depends on \(X\).

\clearpage
\renewcommand{\sectionheading}{Formal verification and acknowledgments}
\markboth{Formal verification and acknowledgments}{Formal verification and acknowledgments}
\section*{Formal verification}
With the help of Claude Code, I formalized Theorems~\ref{thm:main}
and~\ref{thm:pins} in Lean~4.32.1 as \texttt{thm\_main} and
\texttt{thm\_pins}. The formalization also proves that the two
Meissner tetrahedra are not congruent. It does not cover Appendix~C.

\section*{Acknowledgment}
I thank Bruce J. Swihart for comments on the manuscript and for a Lean 4 formalization of Theorems 1.1 and 1.2 built on Yimin Zhong's library, both prepared with the help of AI agents.

\section*{AI statement}
AI models, including GPT-6.2 Astra, Gemini 4 Carbon and Claude Fable 5.2,
assisted throughout this work. They helped develop and review the proofs,
check calculations and refine the exposition.
The author has independently checked the proofs and takes full
responsibility for all mathematical results and the contents of this
manuscript.

\renewcommand{\sectionheading}{References}
\markright{References}
% sections/references.tex

\end{document}